\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Mixed periods, quaternion orders and series for 1/pi in genus two},
pdfauthor={Vedran Menđušić and Santiago Pineda Montoya},
pdfsubject={Research manuscript}}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\qq}{\overline{\mathbb Q}}
\newcommand{\dd}{\mathrm d}\newcommand{\ii}{\mathrm i}
\newcommand{\LL}{\mathcal L}\newcommand{\F}{{}_2F_1}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\Vdm}{Men{\dj}u\v{s}i\'c}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[1]
\title[Mixed periods and quaternion orders]{Mixed periods, quaternion orders and series for
\texorpdfstring{\(1/\pi\)}{1/pi} in genus two}
\author[V. \Vdm]{Vedran \Vdm}
\address{Vedran Men{\dj}u\v{s}i\'c, Croatia}
\email{vedranmendusic@gmail.com}
\urladdr{https://orcid.org/0009-0003-9760-0933}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Medell\'in}
\email{sapinedamoscience@gmail.com}
\urladdr{https://orcid.org/0000-0001-5736-6634}
\date{3 January 2027}
\thanks{Verification programs, data and computational certificates for Papers I--III are available at \url{https://doi.org/10.5281/zenodo.25935984}.}
\begin{document}
\begin{abstract}
For the real arc of a family of genus-two Jacobians with multiplication by
\(\Q(\sqrt5)\), we determine the rational endomorphism algebra from two
Gauss period ratios. At algebraic arguments a single algebraic quotient
of periods from opposite eigenlines detects a rational product of the two ratios. The analytic
subgroup theorem also determines every linear relation among the four
normalized periods. Each rational product greater than one gives an
algebraic parameter and a mixed series for \(1/\pi\). For every rational product the
full endomorphism ring is an explicit quaternion order. To rule out
CM exceptions, we combine real conjugates from CM reciprocity, a
polynomial bound using the Igusa form, a two-logarithm estimate and
a rigorous finite separation test.
An exact correspondence gives a series at product eight. Small finite-field
counts separate its Jacobian from the product-two example up to geometric
isogeny. We give fourteen further certified arguments, including four
pairs of conjugate arguments with different rational products. We prove
that each individual rational input admits an effective endomorphism
test. A second construction recovers the golden-ratio evaluations at
\(1/243\) and identifies the full quartic order.
This is the only CM fibre on the open real arc. In the
remaining dihedral case we track the five marked Weierstrass
differences at two. Varying the real and imaginary planes at
split primes gives incompatible upper and lower bounds for the
separation of two period quotients. On the full interval
$-1<t<1$ there are precisely three CM parameters, including
a split Jacobian at zero.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{intro}
For a complex abelian variety write \(\End_{\C}\) for the ring of
geometric endomorphisms and \(\End^0\) for its rationalization.
The real multiplication in the family of Tautz, Top and Verberkmoes
\cite{TTV} separates two holomorphic differentials. A distinguished
endomorphism can interchange their lines while reversing the action of
complex conjugation on cycles. We detect such an exchange by a rational
product of period ratios. The evaluation at product two and
the two golden-ratio formulas at a CM fibre are starting points
for a classification. Here CM means complex multiplication, so a geometric
endomorphism algebra in dimension two contains a commutative semisimple
subalgebra of dimension four in the CM case. We ask which other endomorphisms can occur, which exchanges
are visible from a single pair of periods, and how much of the series
calculation persists as the rational product varies.

For \(0<t<1\), let \(J_t\) be the Jacobian of the smooth completion of
\[
 C_t\colon v^2=u^5-5u^3+5u-2t.
\]
Put \(E_t=\End_{\C}(J_t)\otimes_{\Z}\Q\),
\(K=\Q(\sqrt5)\), \(\varphi=(1+\sqrt5)/2\), \(\OK=\Z[\varphi]\).
Write \(\sigma\) for the nontrivial automorphism of \(K\). Set
\[
 a_-=\tfrac1{10},\quad a_+=\tfrac3{10},\quad z=1-t^2,\quad
 F_a=\F\left(a,1-a;1;\tfrac{1-t}{2}\right),\quad G_a=F_a(-t).
\]
Here \(F_a\) without an argument denotes \(F_a(t)\). Signs in subscripts
specify \(a\). Define
\[
 g_\pm=G_\pm/F_\pm,\qquad m=g_-g_+,\qquad \rho=g_+/g_-.
\]
For a rational number \(r>1\) we write \(r=P_0/Q_0\) in lowest positive terms.

\subsection{Main results}
The first result has no arithmetic hypothesis on \(t\) for the
endomorphism computation. The converse about algebraic period quotients
uses algebraicity of \(t\) essentially in the proof.

\begin{introtheorem}[Period relations]\label{A}
For each \(0<t<1\), let \(H\) contain the identity in the group
\(\{+,-\}^2\) with componentwise multiplication. Include the other three
elements according to the exact tests below.
\[
\begin{array}{ccl}
(-,-)\in H&\Longleftrightarrow&m\in\Q,\\
(-,+)\in H&\Longleftrightarrow&\rho\in K,\quad \rho^\sigma=\rho^{-1},\\
(+,-)\in H&\Longleftrightarrow&g_-^2\in K,\quad (g_-^2)^\sigma=g_+^2 .
\end{array}
\]
Then \(H\) is a subgroup, and
\[
 \dim_{\Q}E_t=2|H|,\qquad |H|>1\ \Longrightarrow\ t\in\qq .
\]
If \(t\in\qq\), label \(F_-,F_+,G_-,G_+\) respectively by
\((+,+),(-,+),(+,-),(-,-)\). Within every coset of \(H\) all quotients
are algebraic. One representative from each coset, together with
\(1\), gives a linearly independent set over \(\qq\). In particular
\[
 G_-/F_+\in\qq\quad\Longleftrightarrow\quad m\in\Q
 \quad\Longleftrightarrow\quad G_+/F_-\in\qq .
\]
\end{introtheorem}
The algebra structure for each test is described in
Section~\ref{algebra}. The proof of the period assertion concludes in
Section~\ref{periodsproof}.

For the next two results use the coefficients
\[
 c_j=\frac{(1/20)_j(9/20)_j}{(j!)^2},\qquad
 d_k=\frac{(3/20)_k(7/20)_k}{(k!)^2},
\]
where \((a)_j=\prod_{i=0}^{j-1}(a+i)\).

\begin{introtheorem}[A dense family]\label{infinite}
For each rational \(r>1\) there is a unique \(t=t_r\in(0,1)\) with \(m(t)=r\).
The parameters \(z_r=1-t_r^2\) are algebraic and dense in \((0,1)\).
At \(t=t_r\) the real numbers \(A=\varphi G_-/F_+\) and \(C=3r/A\)
are algebraic. There is a real algebraic \(D\) specified in
\eqref{secondaction} such that
\begin{equation}\label{family}
 \sum_{j,k\geq0}\left(\frac{t(A+C)+D}{10}+2tA j+\frac{2tC}{3}k\right)
 c_jd_k z_r^{j+k}=\frac1\pi .
\end{equation}
Moreover
\[
 z_r\sim 64\cdot 5^{5/2}\exp(-2\pi\sqrt r)\qquad(r\to\infty).
\]
\end{introtheorem}
Section~\ref{series} gives the proof. The coefficients are specified
through algebraic endomorphisms. Obtaining small defining polynomials for
them is a separate problem.

\begin{introtheorem}[Orders and isogeny classes]\label{orders}
For rational \(r=P_0/Q_0>1\), let \(j_r=Q_0T_r\) with \(T_r\) as in
\eqref{exchange}. Inside \(E_{t_r}\) the algebra \(B_r=K+T_rK\) satisfies
\[
 B_r\simeq(5,r)_{\Q},\quad
 B_r\cap\End_{\C}(J_{t_r})=\OK\oplus j_r\OK,\quad
 \operatorname{disc}_{\rm red}(\OK\oplus j_r\OK)=5P_0Q_0 .
\]
Call an endomorphism a marked exchange if on homology it anticommutes
with both conjugation and \(2U-I\), where \(U\) represents \(\varphi\)
in the marking of Section~\ref{algebra}.
The minimum degree of a nonzero integral marked exchange is
\((P_0Q_0)^2\). For all but finitely many \(r\) this order is the full
geometric endomorphism ring. Every open subinterval of \((0,1)\) in
the \(z\)-coordinate contains both split examples isogenous to elliptic
squares and infinitely many pairwise nonisogenous absolutely simple
examples from Theorem~\ref{infinite}. There is a set \(\mathcal S\) of
rational indices of pairwise nonisogenous simple examples with
\(\{z_r:r\in\mathcal S\}\) dense in \((0,1)\) for which
\[
 \{1\}\cup\{F_-(t_r),F_+(t_r):r\in\mathcal S\}
 \quad\text{is linearly independent over }\qq .
\]
\end{introtheorem}
The proof in Section~\ref{ordersproof} distinguishes the reduced
discriminant of the order from that of the algebra.

\begin{introtheorem}[A second explicit fibre]\label{eight}
With \(w=\sqrt{105}>0\), put
\[
 \begin{aligned}
 z_8&=\frac{8}{78133+7625w},&
 q_0&=\frac{393\sqrt{35}-1335\sqrt3}{40},\\
 q_1&=250\sqrt{35}-850\sqrt3,&
 q_2&=\frac{125\sqrt3-35\sqrt{35}}2 .
 \end{aligned}
\]
Then
\[
 m(\sqrt{1-z_8})=8,\qquad
 \sum_{j,k\ge0}(q_0+q_1j+q_2k)c_jd_k z_8^{j+k}=1/\pi .
\]
The Jacobian at \(t_8\) has full geometric endomorphism ring of reduced
discriminant \(40\). At \(t_2=\sqrt3/2\) the corresponding discriminant
is \(10\). The two Jacobians are absolutely simple and geometrically
nonisogenous.
\end{introtheorem}
Sections~\ref{eightproof} and \ref{red} prove the assertions. We include an
independent short certificate for the identification of \(t_2\).

\begin{introtheorem}[Golden-ratio fibre]\label{Golden}
Let \(t_0=11\sqrt6/27\), \(A_-=13,\ A_+=21\), and write
\[
 S_\pm=\sum_{n\ge0}
 \frac{(1/2)_n(a_\pm)_n(1-a_\pm)_n}{(n!)^3}
 \frac{A_\pm+220n}{243^n}.
\]
Then
\[
 g_\pm(t_0)=\sqrt{5\pm\sqrt5},\quad
 S_\pm=\frac9\pi\sqrt{\frac{15}{2}(5\pm\sqrt5)},\quad
 S_+/S_-=\varphi .
\]
The full geometric ring is the maximal order of the quartic CM field
\(\Q(\sqrt{\sqrt5-5})\), of absolute discriminant \(8000\).
\end{introtheorem}
Section~\ref{gold} gives an independent proof from the explicit correspondence. Proposition~\ref{pure} extends the construction
of the pure weights to every point of sign \((+,-)\).
Section~\ref{units} also treats the Shimura comparison and extends
the product-two unit calculation to every marked order.

\begin{introtheorem}[Further exact products]\label{morethm}
For the rational products
\[
 r\in\{3,4,5,6,7,9,10,11,12,14,3/2,5/2,4/3,7/2\},
\]
the roots specified in Section~\ref{more} equal \(z_r\), the weights
are given by \eqref{weightsmore}, and the ring of Theorem~\ref{orders}
is full. The following pairs of arguments are conjugate over \(\Q\).
\[
 (z_6,z_{3/2}),\quad (z_{10},z_{5/2}),\quad
 (z_{12},z_{4/3}),\quad(z_{14},z_{7/2}).
\]
\end{introtheorem}
The finite algebra and rigorous interval certificates are in
Section~\ref{more} and the accompanying data.

\begin{introtheorem}[An individual decision and a conjugate bound]\label{decision}
Given \(r=P_0/Q_0>1\) in lowest terms one can compute
\(z_r,A,C,D\) as algebraic numbers, determine the full endomorphism
ring and decide whether \(J_{t_r}\) is CM. When its geometric algebra
is a division quaternion algebra, the number of conjugates of \(z_r\)
in \((0,1)\) is bounded by
\[
 2^{\omega(P_0Q_0)-1},
\]
where \(\omega\) counts distinct prime divisors. Each of the four
double rows of Theorem~\ref{morethm} attains this bound.
\end{introtheorem}
Section~\ref{effective} proves termination. There is no estimate
here for the running time of the general procedure.

\begin{introtheorem}[All real conjugates]\label{realconj}
For an integer $n>1$ put $a(n)=2^{\omega(n)-1}$. Put $b(n)=0$
unless $n=5^\epsilon n_0$ with $\epsilon\in\{0,1\}$, $n_0>1$ and
every prime of $n_0$ split in $K$. In that case put $b(n)=a(n_0)$.
Let $n=P_0Q_0$ as in Theorem~\ref{decision}.
The number of conjugates of $z_r$ in $(0,1)$
is at most $a(n)+b(n)$. One can list the candidates by elementary
operations on integers and real quadratic numbers, and determine
the actual conjugates by finite algebraic tests.
\end{introtheorem}
The proof in Section~\ref{sec:polar} uses an integral lattice of symmetric
endomorphisms. The supplementary reduction of global CM enumeration
in Section~\ref{sec:global} uses an additional external hypothesis.
Theorem~\ref{density} counts the two types by primitive norm, with
an error of order $\sqrt X\log X$ up to norm $X$ on fixed ratio intervals.

\begin{introtheorem}[Exclusion of the full sign group]\label{noCM}
For $0<t<1$ at most one of the three nonidentity tests in
Theorem~\ref{A} holds. In particular for every rational product
$r>1$ one has
\[
 \End_\C(J_{t_r})=\OK\oplus j_r\OK .
\]
Every CM Jacobian on the open arc has a quartic CM field as its
rational endomorphism algebra. No such Jacobian is isogenous to
an elliptic square.
\end{introtheorem}
Section~\ref{sec:rigidCM} proves this result. The proof uses a
finite interval certificate. It determines the entire exceptional
set for rational products, which is empty. The separate problem
of listing all primitive quartic CM points on the arc includes the
golden-ratio fibre of Theorem~\ref{Golden}.

\begin{introtheorem}[A restriction on the quartic case]\label{boundedCM}
Assume \(0<t<1\) and \(J_t\) is CM. Put \(\alpha=g_-^2\in K\)
and let \(h\) be the least positive integer with \(h\alpha\in\OK\).
The valuation of \(\alpha\) at \((\sqrt5)\) is odd. In particular
five ramifies in \(\Q(m)\). Moreover either
\[
 t=11\sqrt6/27\qquad\text{or}\qquad h>\max(400,m).
\]
Thus the golden-ratio point is the unique CM point of the arc
with integral \(\alpha\).
\end{introtheorem}
The proof in Section~\ref{sec:rigidCM} combines a
denominator test with local CM reciprocity. The two restrictions
are proved separately.

\begin{introtheorem}[Cyclic quartic CM]\label{intro:cyclic}
On $0<t<1$ there is exactly one point at which
$E_t$ is a cyclic quartic CM field. It has
\[
         t=11\sqrt6/27,\qquad 1-t^2=1/243.
\]
\end{introtheorem}
Theorem~\ref{cycliccm} proves the assertion and shows that
any other CM point would have dihedral normal closure of
degree eight. The two real period quotients give a useful
constraint on such a point. Proposition~\ref{partnerD} would
pair it with another point of the arc, conjugate up to sign,
such that the two ratios $\rho,\rho'$ satisfy
$\rho\rho'=\varphi^2$ and the two products satisfy $mm'>20$.

\begin{introtheorem}[Classification on the open real arc]\label{intro:d6}
For every real $t$ with $0<t<1$ we have
\[
          J_t\ \text{has CM}\quad\Longleftrightarrow\quad
                       t=11\sqrt6/27 .
\]
In particular no quartic CM field with dihedral normal
closure occurs as $E_t$ on this arc.
\end{introtheorem}
The last step is Theorem~\ref{thm:fourcm}. We first use
the five individual differences of Weierstrass points based
at infinity to restrict the valuation of $g_-^2$ above two
to one or two. Theorem~\ref{thm:splitharden} gives a family
of admissible changes of plane at the split primes. In the
first case the change of a unit forces an impossible
permutation of valuations. In the second we compare an
analytic upper bound from the period equations with a
lower bound for the distance between two embedding ratios
of quadratic integers. The estimates are uniform in the
discriminant. They apply only after the real marking and
the complementary pairing have been established.

There is an extra CM fibre at the centre if we include
both signs of the parameter. The next statement uses $J_t$
also for the smooth fibres at $-1<t\le0$.
\begin{introcorollary}[Both signs and the centre]\label{intro:centre}
For $-1<t<1$ the complete set of CM parameters is
\[
                    \{0,\ \pm11\sqrt6/27\}.
\]
At zero the rational geometric endomorphism algebra is
$M_2(\Q(\sqrt{-5}))$.
\end{introcorollary}
Corollary~\ref{cor:centre} gives the two automorphisms accounting
for the change of endomorphism algebra at zero.

\subsection{Position relative to earlier work}
The discriminant-ten algebra and the moduli problem are classical. In
particular Baba and Granath \cite[\S4]{BG} give a genus-two model for this
quaternionic multiplication. The algebra \((5,8)_{\Q}\) is isomorphic to
\((5,2)_{\Q}\) by scaling a generator. The integral orders and the
isogeny classes distinguish the two examples. The reconstruction of an
endomorphism from periods has substantial algorithmic precedents,
including Costa, Mascot, Sijsling and Voight \cite{CM}. Our verification
uses the rational map directly.

The relation between Gauss values, period relations and special
points is classical. Edixhoven and Yafaev \cite[pp.~622--623]{EY}
explain the question of algebraicity of individual hypergeometric
values arising in work of Wolfart, Cohen and W\"ustholz. Here individual
values are transcendental at every algebraic argument in the real arc,
while particular quotients are algebraic on dense sets.

The series belong to the tradition of special-value identities such
as those studied by Yang \cite{Y}. Our variable is a product of ratios
for different Gauss equations. A shared quaternion algebra does not
identify these equations globally with the Heun equation studied by
Baba and Granath \cite{Heun}. Here we give the full calculation by signs,
an algebraicity converse, full-order statements, the comparison
by reduction, the further marked correspondences and the decision
procedure. No claim of historical priority for equivalent series is made.

\section{Proof strategy and dependencies}
A cut calculation gives two real blocks of periods. After dividing each
row by \(F_a\), the remaining analytic data are \(g_-,g_+\).
Two commuting involutions on \(E_t\) impose four separate rationality
tests on those blocks. The tests lead in two directions. For linear
relations we pass to a balanced tensor product of differentials and
cycles. For the series we retain the integral cycles and include two
differentials of the second kind.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.8cm,y=1.47cm,>=Stealth,font=\small,
box/.style={draw,rounded corners=2pt,text width=3.95cm,align=center,minimum height=9mm,inner sep=3pt},
ext/.style={box,draw=citeblue,dashed},
main/.style={box,fill=black!7,very thick}]
\node[ext] (gauss) at (1,0) {Cut integrals\\Gauss formulas \cite{D}};
\node[ext] (ast) at (0,-1) {Subgroup theorem \cite{HW}\\Abelian varieties \cite{Milne}};
\node[box] (cut) at (1,-1) {Periods and growth\\Section~\ref{cut}};
\node[ext] (ao) at (2,-1) {Special curves \cite{DO}\\Andr\'e--Oort \cite{AO}};
\node[box] (tensor) at (0,-2) {Balanced tensors\\Lemma~\ref{tensor}};
\node[box] (grade) at (1,-2) {Sign tests and descent\\Section~\ref{algebra}};
\node[box] (finite) at (2,-2) {CM finiteness\\Lemma~\ref{cmfinite}};
\node[main] (a) at (0,-3) {Theorem~\ref{A}\\Period relations};
\node[main] (b) at (1,-3) {Theorem~\ref{infinite}\\Second-kind action};
\node[main] (c) at (2,-3) {Theorem~\ref{orders}\\Orders and density};
\node[box] (cert) at (0,-4.2) {Maps and marking\\Section~\ref{eightproof}, App.~\ref{table}};
\node[main] (d) at (1,-4.2) {Theorem~\ref{eight}\\Explicit fibres};
\node[box] (red) at (2,-4.2) {Point counts \cite{Milne}\\Section~\ref{red}};
\foreach \a/\b in {gauss/cut,cut/grade,ast/tensor,ao/finite,tensor/a,grade/a,grade/b,grade/finite,finite/c,grade/c,b/d,cert/d,red/d,c/d} \draw[->] (\a)--(\b);
\draw[->,rounded corners=3pt] (a.west)--(-.506,-3)--(-.506,-4.82)--(2.506,-4.82)--(2.506,-3)--(c.east);
\end{tikzpicture}
\caption{Solid boxes give internal arguments, thick outlines mark the
main conclusions and dashed boxes identify external inputs. The
outer arrow records the independence assertion of
Theorem~\ref{orders}. The explicit orders use only its intersection formula.}
\end{figure}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.75cm,y=1.6cm,>=Stealth,font=\small,
box/.style={draw,rounded corners=2pt,text width=3.9cm,align=center,minimum height=10mm,inner sep=3pt},
ext/.style={box,draw=citeblue,dashed},
main/.style={box,fill=black!7,very thick}]
\node[ext] (cm) at (0,0) {CM map \cite{vanW}\\Clausen \cite{D}};
\node[ext] (ar) at (1,0) {Interval arithmetic\\Arb \cite{Arb}};
\node[ext] (fa) at (2,0) {Faltings\\\cite[Ch.~IV]{Milne}};
\node[box] (pure) at (0,-1) {Theorem~\ref{A}, Prop.~\ref{pure}\\Appendix~\ref{goldtable}};
\node[box] (exact) at (1,-1) {Maps, marks and counts\\Sections~\ref{eightproof}--\ref{red}, \ref{more}};
\node[box] (algorithm) at (2,-1) {Theorems~\ref{A}--\ref{orders}\\Torsion in Section~\ref{effective}};
\node[main] (e) at (0,-2) {Theorem~\ref{Golden}\\Golden ratio};
\node[main] (f) at (1,-2) {Theorem~\ref{morethm}\\Conjugate arguments};
\node[main] (g) at (2,-2) {Theorem~\ref{decision}\\Individual decisions};
\foreach \a/\b in {cm/pure,ar/exact,fa/algorithm,pure/e,exact/f,algorithm/g,f/g} \draw[->] (\a)--(\b);
\end{tikzpicture}
\caption{Further dependencies. The last horizontal arrow supplies only
the examples of sharpness. The unit theorem in Section~\ref{units}
uses the marked order and the cut pairing independently.}
\end{figure}
The analytic subgroup theorem enters the converse and independence
in Theorem~\ref{A} and the independence consequences below. The finiteness theorem for special points proves the
almost-everywhere statement of Theorem~\ref{orders} and also
applies to the quartic CM points on the entire arc.
Finite computations in Theorem~\ref{eight} are exact.

For the real-conjugate bound, the sign calculation in
Section~\ref{algebra} and the adjoint in Section~\ref{units} yield
Lemma~\ref{polar}. Its application with Lemma~\ref{windows} gives
the conjugate bound in the absence of CM. To remove the CM exception
we use a separate argument. Theorem~\ref{noCM} uses the two lattice
lemmas, the period calculation and the marked order. CM reciprocity
gives real conjugates and a lower bound for the orbit. The Igusa
form gives an upper bound. Together they control the denominator
of the squared period difference used in the final separation
argument. This proves Theorem~\ref{realconj} without a CM proviso.
The conditional Proposition~\ref{prop:globalCM}
uses the moduli argument of Lemma~\ref{cmfinite} and is not needed by
any of the main theorems.

\begin{center}
\begin{tikzpicture}[x=4.7cm,y=1.6cm,>=Stealth,font=\small,
 proofbox/.style={draw,rounded corners=2pt,align=center,text width=39mm,minimum height=11mm},
 goal/.style={proofbox,thick,fill=black!6}]
\node[proofbox,draw=citeblue,dashed] (cm) at (0,0) {CM reciprocity\\\cite[Theorem 9.17]{MilneCM}};
\node[proofbox] (angle) at (1,0) {Theta tangent\\Lemma~\ref{shearbound}};
\node[proofbox] (real) at (2,0) {Real changes\\Proposition~\ref{twistCM}};
\node[proofbox] (den) at (1,-1) {Denominator\\Theorem~\ref{sheardenom}};
\node[goal] (cyc) at (2,-1) {Cyclic case\\Theorem~\ref{cycliccm}};
\node[proofbox] (gen) at (0,-1) {Genus transport\\Lemma~\ref{d4transport}};
\node[proofbox] (exc) at (1,-2) {Local obstructions\\Theorem~\ref{d4obstruction}};
\node[goal] (out) at (2,-2) {Unequal valuations\\Corollary~\ref{unequalD}};
\draw[->](cm)--(den);\draw[->](angle)--(den);\draw[->](real)--(cyc);
\draw[->](cm)--(gen);\draw[->](den)--(cyc);\draw[->](gen)--(exc);
\draw[->](den)--(exc);\draw[->](cyc)--(exc);\draw[->](exc)--(out);
\draw[->](cyc)--(out);
\node[proofbox] (pr) at (1,-3) {Pairing\\Proposition~\ref{partnerD}};
\node[goal] (k) at (2,-3) {Classification\\Theorem~\ref{intro:cyclic}};
\draw[->](exc)--(pr);\draw[->](out)--(pr);
\node[proofbox] (mark) at (0,-3) {Five points\\Lemma~\ref{lem:F4mark}};
\node[proofbox] (dyad) at (0,-4) {At two\\Theorem~\ref{thm:dyadic6}};
\node[proofbox] (bits) at (1,-4) {Plane choices\\Theorem~\ref{thm:splitharden}};
\node[goal] (last) at (2,-4) {Dihedral case\\Theorem~\ref{intro:d6}};
\draw[->](mark)--(dyad);\draw[->](pr)--(dyad);\draw[->](dyad)--(bits);
\draw[->](bits)--(last);\draw[->](k)--(last);
\draw[->](out)--(k);\draw[->](pr)--(k);
\end{tikzpicture}
\end{center}
The cyclic classification uses Theorems~\ref{Golden},
\ref{noCM} and \ref{boundedCM}. The transport for the dihedral case
uses the Hasse norm theorem \cite[Ch.~VIII, Theorem 3.1]{MilneCFT}.
Theorem~\ref{thm:fourcm} combines the last two rows of the
diagram. Lemma~\ref{lem:F4mark} retains the individual classes
in the five-element set of Proposition~\ref{twoVal}.

\section{The marked periods}\label{cut}
We fix the normalizations. On \(C_t\colon v^2=u^5-5u^3+5u-2t\) set
\[
 \eta_+=\frac{\dd u}{v},\qquad \eta_-=u\eta_+,\qquad
 \xi_-=(1-u^2)\eta_+,\qquad \xi_+=(2u-u^3)\eta_+ .
\]
The last two forms have zero residue at infinity, as seen with
\(u=\zeta^{-2}\). Put \(\LL_aY=tY-(z/a)Y'\), where the prime is a
\(t\)-derivative. The Wronskian and quadratic transformation give
\begin{equation}\label{analytic}
 F_aG_a'-F_a'G_a=\frac{2\sin(\pi a)}{\pi z},\qquad
 F_a=\F\left(\frac a2,\frac{1-a}{2};1;z\right).
\end{equation}
Indeed the Legendre equation gives a constant times \(1/z\) for the
Wronskian, and the zero-balanced expansion of \(G_a\) at \(t=1\)
fixes the constant \cite[15.8.10, 15.10.1]{D}.
Explicitly, \(zY''-2tY'-a(1-a)Y=0\) and with \(x=(1-t)/2\),
\[
 G_a=\frac{\sin\pi a}{\pi}\left(-\log x+2\psi(1)-\psi(a)-\psi(1-a)
    +O(x|\log x|)\right)
\]
for the digamma function \(\psi\). The convergent logarithmic expansion
has derivative \(G_a'=(\sin\pi a)/(\pi(1-t))+O(|\log x|)\).
As \(F_a=1+O(x)\) and \(F_a'=O(1)\), the product of the
Wronskian with \(z\) tends to \(2\sin(\pi a)/\pi\).
To check the quadratic identity directly, the substitution \(Y(t)=V(z)\)
leads to
\[
 z(1-z)V''+(1-3z/2)V'-a(1-a)V/4=0 .
\]
Here the derivatives are in \(z\). The analytic solution with \(V(0)=1\)
is unique by the coefficient recurrence. The interval \(0<t<1\)
selects the inverse branch \(t=\sqrt{1-z}\).

Let \(u=2\cos q\), \(t=\cos\theta\). Over the four successive intervals
between the five roots, taken in increasing \(q\), use the lifted loops
\(\beta_1,\alpha_1,\beta_2,\alpha_2\). Choose the periods of \(\eta_+\)
positive real on \(\alpha\) and positive imaginary on \(\beta\). At a common branch point the parameter \(v\) takes the two arcs
to perpendicular real and imaginary axes. Thus consecutive
loops intersect once and the others are disjoint. The skew tridiagonal intersection
matrix has determinant one by expansion along its first row, giving an integral basis. Conjugation fixes
the \(\alpha\)'s and negates the \(\beta\)'s. In the order
\((\alpha_1,\alpha_2,\beta_1,\beta_2)\) the period rows of
\((\eta_-,\eta_+)\), divided by \(4\pi\sin(\pi/5)/5\), are
\begin{equation}\label{period}
 \Omega=[D_F P\mid \ii D_G Q],\quad
 P=\begin{pmatrix}1&-\varphi\\\varphi&1\end{pmatrix},\quad
 Q=\begin{pmatrix}\varphi&-1\\1&\varphi\end{pmatrix},\quad
 D_Y=\diag(Y_-,Y_+).
\end{equation}
To see the factors, \(v^2=2(\cos5q-\cos\theta)\) and the forms are
\(-2\sin(kq)\dd q/v\) for \(k=2,1\), respectively. On an interval of centre
\(q_c\), substitute \(5(q-q_c)=s\). Its odd part integrates to zero.
The Mehler--Dirichlet integral \cite[14.12.1]{D} gives
\((4\pi/5)\sin(kq_c)F_a\) at \(q_c=2j\pi/5\), and
\((4\pi\ii/5)\sin(kq_c)G_a\) at \(q_c=(2j-1)\pi/5\), with \(a=1/2-k/5\).

The five roots are simple since \(\cos 5q=\cos\theta\)
has five solutions in \((0,\pi)\) and \(\sin5q\ne0\) there.
On a positive interval the bounds of the integral in \(s\) are
\(\pm\theta\). On a negative interval they are \(\pm(\pi-\theta)\).
The loop doubles the one-sheet integral, and the even integrand
doubles the half-interval integral. The trigonometric entries follow
from \(\sin(2\pi/5)/\sin(\pi/5)=\varphi\).

Write \(\nabla_t\) for differentiation of the cohomology classes
with cycles transported locally, the Gauss--Manin connection.
The period rows for \(\xi_\pm\) are obtained by applying \(\LL_\pm\)
to \(F_\pm,G_\pm\). In fact \(\xi_a=t\eta_a-(z/a)\nabla_t\eta_a\)
in de Rham cohomology. For a direct check, let \(u^j\eta_+=\eta_a\)
and \(H_j=(t\eta_a-\xi_a)/\eta_+\). Then
\[
 \frac{u^j\dd u}{v^3}=\frac{aH_j\dd u}{zv}
   +\dd\left(\frac{D_j}{10(t^2-1)v}\right),\quad
 \begin{cases}
 D_1=2(-tu^2+2t+u^3-3u),\\
 D_0=2(-tu+u^4-4u^2+2).
 \end{cases}
\]
This differential identity follows by clearing \(v^3\) and using
\(2v\,\dd v=(5u^4-15u^2+5)\dd u\).
To differentiate a cut period locally, deform the loop off the branch
points and keep its projected path fixed. It then lifts continuously
to the neighbouring fibres and \(\partial_t(v^{-1})=v^{-3}\).
Integrating the exact term gives zero. The two rows for each sign span the plane with respective row directions
\(P_\pm,Q_\pm\) on the two blocks, by \eqref{analytic}. Together the four
forms are a de Rham basis.

A useful distinction in what follows is that we differentiate only the
periods of classes in the moving family. The extra endomorphism at a
special parameter need not extend to nearby fibres. No isolated
period identity is differentiated.

\begin{lemma}\label{mono}
The functions \(g_-,g_+\) and \(m\) increase strictly from \(1\) to
\(\infty\), and \(\rho\) increases strictly from \(1\) to \(\varphi^2\).
\end{lemma}
\begin{proof}
The Wronskian in \eqref{analytic} gives \(g_a'>0\). The values at zero
and the expansion at one give the endpoints. For the last assertion
let \(U_a(u)=\F(a,1-a;1;u)=\sum u_n(a)u^n\). Then
\[
 \frac{u_{n+1}(a)}{u_n(a)}
 =\frac{n}{n+1}+\frac{a(1-a)}{(n+1)^2}.
\]
Consequently \(u_n(a_+)/u_n(a_-)\) increases strictly with \(n\).
In \(U_+'U_--U_+U_-'\), pairing indices \(i>j\) gives the positive
terms \((i-j)(u_i(a_+)u_j(a_-)-u_j(a_+)u_i(a_-))u^{i+j-1}\).
These series converge absolutely for \(0<u<1\).
Thus \(G_+/G_-\) increases and \(F_+/F_-\) decreases. The logarithmic
leading terms give the limit
\(\sin(3\pi/10)/\sin(\pi/10)=\varphi^2\).
\end{proof}

\section{All rational endomorphisms on the real arc}\label{algebra}
Write \(c=\diag(I_2,-I_2)\) for conjugation on homology. We use
matrices acting on columns throughout. An element \(M\in M_4(\Q)\)
lies in \(E_t\) exactly when \(\Omega M=H_0\Omega\) for some complex
\(2\times2\) matrix \(H_0\). Indeed, clearing denominators gives a
complex-linear map preserving the period lattice. Its graph is algebraic
by Chow's theorem, since the complex torus here is a projective Jacobian
\cite[Ch.~I]{Milne}. The converse follows by lifting a homomorphism
to its tangent map.
Put
\[
 R_1=\begin{pmatrix}0&-1\\-1&1\end{pmatrix},\quad
 R_2=\begin{pmatrix}1&-1\\-1&0\end{pmatrix},\quad
 U=\diag(R_1,R_2),\quad V=2U-I .
\]
The equalities \(PR_1P^{-1}=QR_2Q^{-1}=\diag(\varphi,1-\varphi)\)
give an embedding of \(K\) by \(\varphi\mapsto U\), with \(V^2=5I\).
The two involutions on \(E_t\) given by conjugating by \(V\) and by
\(c\) commute. The second preserves endomorphisms since conjugation of
the variety takes a holomorphic group map to another such map.

\begin{proposition}\label{components}
The simultaneous sign spaces for these involutions have support \(H\)
as in Theorem~\ref{A}. Each nonzero space has dimension two over \(\Q\),
and every nonzero element of a single sign space is invertible in \(E_t\).
The identity space is \(K\).
\end{proposition}
\begin{proof}
Change real coordinates by \(S=\diag(P,Q)\) and divide the two
holomorphic rows by \(F_-,F_+\), respectively. In these coordinates the
period matrix is \([I_2\mid\ii L_0]\), with \(L_0=\diag(g_-,g_+)\).
For the second sign \(+\) the transformed matrix is block diagonal
\(\diag(X,Y)\), and for sign \(-\) the transformed matrix is
\(\left(\begin{smallmatrix}0&Y\\X&0\end{smallmatrix}\right)\).
Multiplying out the two period conditions gives, respectively,
\[
 Y=L_0^{-1}XL_0,\qquad Y=-L_0XL_0 .
\]
In particular \(X\) determines the entire action.
The first sign prescribes diagonal or antidiagonal \(2\times2\)
blocks because \(V\) has opposite eigenvalues in each block.

For \(J_0=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\)
one has \(P^\sigma=\varphi^{-1}J_0P\) and
\(Q^\sigma=-\varphi^{-1}J_0Q\). Thus rationality in the original
basis is equivalent to each transformed block \(Z\) having entries in
\(K\) and satisfying \(Z^\sigma=\epsilon J_0 Z J_0^{-1}\), where
\(\epsilon\) is the second sign. This follows by applying \(\sigma\)
to \(SMS^{-1}\) and also gives sufficiency by conjugating back.
Writing \(\operatorname{ad}(u,v)=
\left(\begin{smallmatrix}0&u\\v&0\end{smallmatrix}\right)\),
the four possibilities for \(X\) and the forced \(Y\) are
\[
\begin{array}{ccc}
\toprule
\text{signs}&X&Y\\
\midrule
(+,+)&\diag(u,u^\sigma)&X\\
(-,+)&\operatorname{ad}(u,-u^\sigma)&
 \operatorname{ad}(\rho u,-\rho^{-1}u^\sigma)\\
(+,-)&\diag(u,-u^\sigma)&\diag(-g_-^2u,g_+^2u^\sigma)\\
(-,-)&\operatorname{ad}(u,u^\sigma)&-mX\\
\bottomrule
\end{array}
\]
For every \(u\in K^\times\) rationality of the second block is
equivalent to the indicated test of Theorem~\ref{A}. Every displayed
nonzero action has invertible blocks, hence is invertible by its
characteristic polynomial. Products multiply signs, and the commuting
involutions give a direct sum via their rational projectors. This proves
the assertions.
\end{proof}

\subsection{Algebra structure}
For the last row choose the element
\begin{equation}\label{exchange}
 N=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\qquad
 T_r=\begin{pmatrix}0&rN^{-1}\\ N&0\end{pmatrix},\qquad r=m .
\end{equation}
The lower block satisfies \(QNP^{-1}=\operatorname{ad}(-\varphi,\varphi^{-1})\),
whose square is \(-I\). Thus \(T_r^2=rI\) and
\(T_r k=k^\sigma T_r\) for \(k\in K\). In the original rows
\[
 \Omega T_r=\ii\begin{pmatrix}0&-A\\B&0\end{pmatrix}\Omega,
 \qquad A=\frac{\varphi G_-}{F_+},\quad B=\frac{G_+}{\varphi F_-},
 \qquad AB=r .
\]
The rationality of \(r\) is precisely what makes this marked exchange
a rational endomorphism.

When \((-,+)\) occurs, choosing \(u=\varphi\) gives an involution
\(D_0\) acting on \(K\) by \(\sigma\). The algebra \(K+D_0K\)
is \(M_2(\Q)\), by its action on \(K\) through multiplication and
\(\sigma\). These four rational dimensions act faithfully, since
\(a x+b x^\sigma=0\) for \(x=1,\sqrt5\) forces \(a=b=0\).
If only \((+,-)\) accompanies the identity, \(u=1\) gives a generator
commuting with \(K\) and squaring to the element \(-g_-^2\in K\).
This gives the quartic CM field \(K(\sqrt{-g_-^2})\), since both
real embeddings of \(g_-^2\) are positive.
If only \((-,-)\) accompanies the identity, we have \(E_t=B_r\).

Finally, when all four tests hold, the normalized tangent matrices of
\(D_0,T_r\) are \(\operatorname{ad}(\varphi,\varphi^{-1})\) and
\(\ii L_0\operatorname{ad}(-\varphi,\varphi^{-1})\). Hence
\(D_0T_r+T_rD_0\) acts as \(\ii(g_+-g_-)I\). Its square is the negative
rational number \(-m(\rho+\rho^{-1}-2)\) by Lemma~\ref{mono}.
This central element generates an imaginary quadratic field \(L_1\).
The simple algebra \(M_2(L_1)=M_2(\Q)\otimes_{\Q}L_1\) maps unitally into
\(E_t\), hence injectively, and dimensions give equality.

\subsection{Algebraicity and descent}\label{descent}
Lemma~\ref{mono} makes each of the three exceptional sets countable.
Proposition~\ref{components} therefore gives at most countably many
real \(t\) with \(\dim E_t>2\). This dimension is invariant under any
automorphism of \(\C/\qq\) acting on \(t\), since conjugating algebraic
morphisms preserves composition and has an inverse. A real transcendental
\(t\) can be sent to any other real transcendental in this interval by
extending transcendence bases and passing to algebraic closures. Such
an orbit would contradict countability. This proves the algebraicity
assertion of Theorem~\ref{A} without transporting a cycle marking by
a field automorphism.

At an algebraic parameter all complex endomorphisms descend to \(\qq\).
Every automorphism fixing \(\qq\) fixes every torsion point and its image.
The original and conjugate morphisms agree on a dense set, since torsion
is dense in the analytic torus. Thus their graphs agree. In a projective
embedding over \(\qq\) the unique reduced row echelon bases of the graded
pieces of the graph ideal are invariant, hence have entries in the fixed
field \(\qq\). Projection to the source is an isomorphism after extension
to \(\C\) and therefore before extension by faithful flatness. This
argument also applies to homomorphisms between two algebraic fibres.

\section{Algebraic linear relations among periods}\label{periodsproof}
The following useful form of period independence follows from the
analytic subgroup theorem. We give the deduction to specify exactly
the strength of the transcendence input.

\begin{lemma}\label{tensor}
For an abelian variety \(A_0/\qq\), write \(E=\End^0_{\qq}(A_0)\),
\(W=H^0(A_0,\Omega^1)\) and \(L=H_1(A_0(\C),\Q)\).
Give \(W\) the right action by pullback and \(L\) the left action by
pushforward. The integration map
\[
 W\otimes_E L\longrightarrow\C,\qquad
 \omega\otimes\gamma\longmapsto\int_\gamma\omega
\]
is injective. Its image has zero intersection with \(2\pi\ii\,\qq\)
apart from zero.
\end{lemma}
\begin{proof}
A tensor in the kernel is a sum of \(n\) pure tensors. Clearing
denominators of the cycles, regard their tuple as a logarithm \(v_0\)
of zero on \(A_0^n\). The tuple of forms is an algebraic linear
functional \(\omega_0\) annihilating \(v_0\). By the refined analytic
subgroup theorem of W\"ustholz \cite[Theorem 6.2]{HW}, applied to
this connected commutative algebraic group over \(\qq\) and the algebraic
point \(\exp(v_0)=0\), there is a connected algebraic subgroup \(B_0\)
with
\[
 v_0\in\operatorname{Lie}(B_0)_{\C}
 \subseteq\ker\omega_0 .
\]
Here \(B_0\) is an abelian subvariety. For its inclusion \(i_0\)
and a polarization \(\lambda\) on \(A_0^n\) the restricted polarization
\(i_0^\vee\lambda i_0\) is an isogeny \cite[Ch.~I]{Milne}.
Thus \(e=i_0(i_0^\vee\lambda i_0)^{-1}i_0^\vee\lambda\) is a rational
projector onto \(B_0\), using zero if \(B_0=0\).
It fixes the tuple of cycles because it fixes their logarithm in
the universal covering, and \(e^*\omega_0=0\). Writing \(e=(e_{ij})\)
with entries in \(E\), the original tensor equals
\[
 \sum_{i,j}\omega_i\otimes(e_{ij})_*\gamma_j
 =\sum_j\left(\sum_i e_{ij}^*\omega_i\right)\otimes\gamma_j=0 .
\]

For the final assertion, a relation \(\omega_0(v_0)=a\,2\pi\ii\)
with \(a\in\qq^\times\) would give a logarithm \((v_0,2\pi\ii)\)
of the identity in \(A_0^n\times\mathbb G_m\). Apply the same theorem
to the algebraic functional \((\omega_0,-a)\). The resulting connected
subgroup projects nontrivially to \(\mathbb G_m\) by its tangent vector.
Its intersection with the multiplicative factor is finite because
the functional excludes the tangent line of that factor. Hence its
projection to the abelian factor has finite kernel and is an isogeny
onto a closed connected subgroup, an abelian variety. Such a morphism
is finite, so its source is proper. This contradicts the nonconstant
map from a connected proper variety to the affine torus.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{A}]
Let \(t\) be algebraic and apply Lemma~\ref{tensor} to \(J_t\).
By descent the balancing algebra is \(E_t\). Initially balance just
over \(K\). There is one line over \(\qq\) for each choice of
differential \(\eta_-,\eta_+\) and conjugation eigenspace of cycles.
Indeed each differential is a \(K\)-eigenvector for a different embedding,
and each of the two rational cycle spaces is one-dimensional over \(K\).
Take \(\alpha_1,\beta_1\) as their respective generators. By
\eqref{period} the integrals are nonzero algebraic multiples of the
four named values times a common constant \(4\pi\sin(\pi/5)/5\).

Balancing by an element of a single sign space identifies two such
lines. The first sign indicates whether pullback exchanges the two
differential eigenlines. The second indicates whether pushforward
exchanges the conjugation eigenspaces. Their labels therefore differ by
the sign of that element. For a nonzero element both coefficients are
nonzero by Proposition~\ref{components}, and are algebraic by descent.
All balancing relations are sums of these homogeneous relations by
linearity. Consequently no relation mixes the resulting cosets.
Each coset gives at most one dimension and at least one, since the
integrals are nonzero. Lemma~\ref{tensor} gives independence across
cosets. Its final assertion adds independence from \(1\) after division
by the common normalization, an algebraic multiple of \(2\pi\ii\).
The two cross quotients each compare labels differing by
\((-,-)\), proving Theorem~\ref{A}.
\end{proof}

\section{The second-kind coefficient and the dense family}\label{series}
\begin{proof}[Proof of Theorem~\ref{infinite}]
Lemma~\ref{mono} gives a continuous strictly increasing bijection
\(m:(0,1)\to(1,\infty)\). The inverse is continuous, as is the
bijection \(t\mapsto1-t^2\) with its inverse. Density and uniqueness
follow, and Section~\ref{descent} gives algebraicity of \(t_r\).
At this algebraic fibre, the descent argument over
\(\qq\) implies algebraicity of the action in the displayed de Rham basis.
Indeed pullback acts on algebraic de Rham cohomology over the field of
definition, and the Abel--Jacobi map based at infinity identifies
degree-one cohomology on the curve and its Jacobian.
In particular \(A,B\) are algebraic. The two row relations and their
inverses show that right multiplication by \(T_r\) exchanges the two
planes of periods described after \eqref{period}. Indeed \(QN\) has rows \(-\varphi P_+\)
and \(\varphi^{-1}P_-\), and \(PN^{-1}\) has rows
\(\varphi Q_+\) and \(-\varphi^{-1}Q_-\). Thus
\begin{equation}\label{secondaction}
 T_r^*\eta_-=-\ii A\eta_+,\qquad
 T_r^*\eta_+=\ii B\eta_-,\qquad
 T_r^*\xi_-=\ii(C\xi_+ +D\eta_+)
\end{equation}
for algebraic \(C,D\). They are real, since conjugation negates the
off-diagonal homology action and the basis forms are real. Evaluating the
last identity on the two blocks gives
\begin{align}
 -\varphi\LL_-G_-&=C\LL_+F_+ + D F_+,\label{block1}\\
 -r\varphi\LL_-F_-&=C\LL_+G_+ + D G_+.\label{block2}
\end{align}
Write \(W_a=F_a\LL_aG_a-G_a\LL_aF_a=-2\sin(\pi a)/(\pi a)\).
Subtract \eqref{block1} times \(G_+\) from \eqref{block2} times \(F_+\),
using \(F_+=\varphi G_-/A\), \(G_+=\varphi rF_-/A\). This gives
\[
 C W_+ = (r\varphi^2/A) W_- .
\]
Since \(W_-/W_+=3/\varphi^2\), one obtains \(C=3r/A\).
Now \eqref{block1} gives
\[
 \varphi zG_-'=\frac{(A+C)t+D}{10} F_+ - \frac C3 z F_+' .
\]
Using \(2\varphi\sin(\pi/10)=1\) in \eqref{analytic} yields
\[
 \frac1\pi=\frac{(A+C)t+D}{10} F_-F_+
     -Az F_-'F_+ -\frac C3 z F_- F_+' .
\]
As \(\partial_t=-2t\partial_z\), the quadratic transformation and absolute
convergence for \(0<z<1\) give \eqref{family}.

For the asymptotic take \(x=(1-t)/2\), \(L=-\log x\) and
\(k_a=2\psi(1)-\psi(a)-\psi(1-a)\), with \(\psi\) the digamma function.
The zero-balanced expansion gives
\[
 \frac{G_a}{F_a}=\frac{\sin\pi a}{\pi}\bigl(L+k_a+O(xL)\bigr).
\]
The sine product is \(1/4\). Multiplying and completing the square gives
\[
 \left(L+(k_-+k_+)/2\right)^2
  =4\pi^2 r+(k_--k_+)^2/4+O(x L^2).
\]
Taking the positive root gives
\(L=2\pi\sqrt r-(k_-+k_+)/2+O(r^{-1/2})\).
To evaluate the constant, use \(\sum_{j=1}^n\psi(j/n)=n(\psi(1)-\log n)\)
by \cite[5.5.9]{D}. Subtracting the sums for \(n=5,2\) from the sum
for \(10\) and adding back \(\psi(1)\) leaves
\(4\psi(1)-8\log2-5\log5\), the sum over residues \(1,3,7,9\) modulo \(10\).
Thus \(k_-+k_+=8\log2+5\log5\). Substituting in \(z=4x(1-x)\)
proves the asymptotic. This concludes Theorem~\ref{infinite}.
\end{proof}

\section{Integral orders and simple fibres}\label{ordersproof}
\subsection{Saturation inside the marked algebra}
Since \(K\) and \(T_rK\) occupy disjoint blocks on integral cycles, the
two summands can be tested for integrality separately. For rational
\(a,b\), the matrix \(aI+bR_i\) is integral exactly when \(a,b\in\Z\),
as seen from the off-diagonal entry and one diagonal entry.
For \(k\in K\), the two blocks of \(T_r k\) are therefore integral
precisely when \(k\in\OK\) and \(rk\in\OK\), using \(N\in\mathrm{GL}_2(\Z)\).
This is \(k\in Q_0\OK\). An integral transformation preserving the
complex structure gives a genuine endomorphism by the lattice criterion.
This proves the intersection formula in Theorem~\ref{orders}, including
at points with extra endomorphisms.

The relations \eqref{exchange} show that \(B_r\) is the quaternion algebra
generated by \(V^2=5\), \(T_r^2=r\), \(VT_r=-T_rV\).
Writing \(n=P_0Q_0\), one has \(j_r^2=n\). On the ordered basis
\(1,U,j_r,j_rU\), the reduced trace pairing \(\operatorname{trd}(xy)\)
has diagonal blocks
\[
 \begin{pmatrix}2&1\\1&3\end{pmatrix},
 \qquad n\begin{pmatrix}2&1\\1&-2\end{pmatrix}
\]
and zero cross blocks. Indeed, the reduced trace of \(k+j_r l\) is \(k+k^\sigma\)
and \(U(1-U)=-1\). The square root of the absolute determinant is \(5n\).
For \(k\in\OK\setminus\{0\}\), the integral exchange \(j_rk\) has degree
\[
 |\det(j_r k)|=n^2\Nm_{K/\Q}(k)^2 .
\]
This is the index of the image lattice. The minimum is attained exactly
at the units of \(\OK\). No denominators can be removed by adding a
diagonal action.

\begin{lemma}\label{cmfinite}
There are only finitely many \(t\in(0,1)\) with a CM Jacobian.
\end{lemma}
\begin{proof}
The smooth projective family over the complex line with \(\pm1\)
removed defines an algebraic morphism to the moduli space
\(\mathcal A_2\) of principally polarized abelian surfaces. Here the
odd-degree hyperelliptic model has a smooth section at infinity and the
five finite roots are distinct away from \(\pm1\), since the critical
values of \(u^5-5u^3+5u\) are \(\pm2\). The moduli map is nonconstant.
Indeed the endomorphism dimensions on the real arc take at least two
values by Proposition~\ref{components}, Lemma~\ref{mono} and countability.
Its image closure is an irreducible algebraic curve, with finite fibres
on the parameter line by nonconstancy. The geometric generic endomorphism
algebra has dimension two, by embedding the algebraic closure of
\(\qq(t)\) at a transcendental real \(t\) and using the same torsion
descent as in Section~\ref{descent}. This also computes the geometric
generic dimension on the image, since the geometric generic points are
related by a finite function field extension.

By the classification in \cite[\S2.F, Table 1]{DO}, a special curve
in \(\mathcal A_2\) has generic algebra an indefinite quaternion algebra,
\(M_2(\Q)\), or \(\Q\) times an imaginary quadratic field. Their dimensions
are four, four and three. Hence the closure is not special.
Andr\'e--Oort for \(\mathcal A_2\) \cite[Theorem 5.2]{AO}
gives finitely many special points on this curve, since a proper closed
subset of a curve is finite. These are the CM points. The finite fibres
give the assertion.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{orders}]
With \(m\) rational, any enlargement beyond \(B_r\) gives the full sign
group, hence \(M_2(L_1)\) by Section~\ref{algebra}. This is a CM case.
Indeed its diagonal commutative semisimple subalgebra has dimension four.
Lemma~\ref{cmfinite} proves the full-order assertion.

For rational squares \(r>1\), \(T_r/\sqrt r\) is an involution exchanging
the two embeddings of \(K\). Together with \(K\) it generates \(M_2(\Q)\)
as in Section~\ref{algebra}. The diagonal matrix units give two complementary
nonzero rational projectors, and the off-diagonal units identify their
images up to isogeny. Clearing denominators realizes those images by
abelian subvarieties, necessarily elliptic by dimension. Rational squares
are dense in \((1,\infty)\).

For the simple examples use odd primes \(p\equiv2,3\bmod 5\).
There are infinitely many such primes even by an elementary argument.
Given any finite list, choose a positive integer \(>1\) congruent to
\(2\bmod 5\) and to \(1\) modulo every prime of the list and modulo \(2\).
Some prime divisor must be a nonsquare modulo \(5\).
The field \(K\) is unramified quadratic at each such \(p\), since
\(X^2-X-1\) has nonsquare discriminant modulo \(p\) by quadratic reciprocity.
The algebra \((5,p)_{\Q}\) is division at \(p\). Indeed the reduced norm
of \(x+T_p y\), for \(x,y\in K\), is
\(\Nm(x)-p\Nm(y)\), and the two nonzero terms have opposite valuation
parities over \(\Q_p\).
At the same place \((5,p')_{\Q}\) is split for another prime \(p'\)
in the list. Every \(p\)-adic unit is a norm in this unramified quadratic
extension. The residue norm is surjective by cyclicity of finite field
units, and a solution lifts by Hensel's lemma since a nonzero value of
the quadratic norm modulo odd \(p\) has nonzero gradient. Dividing the
second quaternion generator by an element of norm \(p'\) gives a generator
of square one, proving splitting. Thus the algebras for distinct such
primes are pairwise nonisomorphic.

For each \(p\) choose \(r=p u^2\) with \(u\in\Q_{>0}\) so that \(z_r\)
is in the prescribed open interval and avoids the finite exceptional set.
This is possible by density and the homeomorphisms of Section~\ref{series}.
The algebra is unchanged by scaling the generator. A division algebra
has no nontrivial idempotent, hence the Jacobian is simple by the
polarization projector construction in Lemma~\ref{tensor}. Isogenous
varieties have isomorphic rational endomorphism algebras by conjugating
through the isogeny.

Enumerate the open intervals with rational endpoints strictly between
zero and one. Use a fresh inert prime for each interval and make the
preceding choice of \(r\) there. For any finite subset of the resulting
index set \(\mathcal S\), the endomorphism algebra of the product of its
Jacobians is the product of the individual algebras. Indeed the factors
are simple and pairwise nonisogenous, so maps between distinct factors
vanish. Balance the tensor in Lemma~\ref{tensor} first by the projections
to these factors. Only terms within a single factor survive, and the
tensor product becomes a direct sum of the individual balanced spaces.
In each, \(F_-,F_+\) represent distinct cosets by the choice avoiding
the CM exceptions. Lemma~\ref{tensor} and the common normalization
\eqref{period} give independence including \(1\). This argument works
for every finite subset, proving Theorem~\ref{orders}.
\end{proof}

\subsection{A second dense locus}
The test with signs \((-,+)\) gives another dense set of algebraic
parameters. For rational \(s\) in \((0,1/\sqrt5)\), the numbers
\[
 \rho_s=\frac{1+s\sqrt5}{1-s\sqrt5}
\]
have norm one and are dense in \((1,\infty)\), since the fractional
linear function is an increasing bijection there from this interval.
Restrict to \(\rho_s<\varphi^2\) and apply Lemma~\ref{mono}.
At all these parameters the Jacobian is isogenous to an elliptic square
by the \(D_0\) construction. None has rational \(m\) by
Theorem~\ref{noCM}. Hence at every such parameter we have an algebraic \(F_-/F_+\) and a transcendental \(G_-/F_+\), by
Theorem~\ref{A}. This distinguishes exchanging two eigenlines from
exchanging them while reversing conjugation.

\section{A correspondence at product eight}\label{eightproof}
Put \(z=8/(78133+7625w)=(78133-7625w)/8\) with \(w=\sqrt{105}\),
and \(t=\sqrt{1-z}\). At present these are candidate parameters. Define
\[
 \lambda=\frac{10+w}{25},\qquad \kappa=t\lambda,\qquad
 h=\kappa^2=\frac{w-5}{8},\qquad b=\sqrt{\frac{19+w}{8}},
 \quad e=\frac8{b^2},\quad \delta=-\frac{5+w}{4}.
\]
The change \(u=\kappa x,\ v=\sqrt{\kappa}\,y\) gives a curve
\[
 y^2=f(x)=h^2 x^5-5h x^3+5x+100-10w .
\]
Use the four polynomials \(g,s,p,R\) of Appendix~\ref{table}, set \(d=g^2\)
and write
\[
 L(x,Z)=dZ^2-sZ+p,\qquad J(x,Z)=ed+x(s-dZ).
\]
The following are exact identities over \(\Q(w)\), with \(L_x\) denoting
partial differentiation keeping \(Z\) fixed.
\begin{align}
 f(x)L_x^2 + b^2 f(Z)J(x,Z)^2 &\equiv 0\pmod{L},\label{map}\\
 (-5x+3hx^3-\delta)d+h(es+xp)
 &= f(R'g-Rg')+\tfrac12 f'Rg .\label{primitive}
\end{align}
The coefficient tables and the finite recurrence in Appendix~\ref{table}
verify both equalities. The discriminant of \(L\) and its resultants with
\(J\) and \(f(Z)\) are nonzero in the function field.

For the two generic roots \(X_i\) of \(L\), put
\[
 Y_i=\frac{y L_x(x,X_i)}{\ii b J(x,X_i)} .
\]
By \eqref{map}, \(Y_i^2=f(X_i)\). The unordered pair minus twice infinity
gives a rational map to the Jacobian, because interchanging
the roots fixes this divisor. It extends by properness across
the missing points. After translation to send infinity to zero it induces
by the universal property of the Jacobian \cite[Ch.~III]{Milne}
an integral endomorphism \(T\). Its action on differentials is the trace
over the two roots. Indeed on the smooth complete cover ordering the
pair, addition on the Jacobian pulls a degree-one class back to the sum
of its two pullbacks. Translation acts trivially. The map in cohomology to
the cover is injective by trace. These statements apply
to second-kind classes via the Abel--Jacobi identification on \(H^1\).
The addition formula follows by K\"unneth and restriction to each factor,
and translation is homotopic to the identity.

For \(i\ne j\) we have \(L_Z(x,X_i)=d(X_i-X_j)\),
\(J(x,X_i)=d(e+xX_j)\). Hence
\[
 \frac{\dd X_i}{Y_i}=-\ii b\,\frac{e+xX_j}{X_i-X_j}\frac{\dd x}y .
\]
Multiplying by \(1,X_i,X_i^2\) and summing gives the respective
coefficients of \(\dd x/y\)
\[
 \ii b x,\qquad -\ii b e,\qquad -\ii b\frac{es+xp}{d}.
\]

\subsection{Rescaling the traced differentials}
Rescaling the three trace formulas, and using
\(\dd(yR/g)=[f(R'g-Rg')+f'Rg/2]\dd x/(d\cdot y)\), gives
\begin{align*}
 T^*\eta_+&=\ii B\eta_-, & B&=b/\kappa,\\
 T^*\eta_-&=-\ii A\eta_+, & A&=8\kappa/b,\\
 T^*\xi_-&=\ii(C\xi_++D\eta_+),& C&=3b/\kappa,\quad D=b\delta .
\end{align*}
In detail, \(T^*\xi_-/(\ii b)\) is represented by
\((x+h(es+xp)/d)\eta_+\). Equation~\eqref{primitive} reduces it modulo
exact forms to \((6x-3hx^3+\delta)\eta_+\), giving the last line.

\subsection{Normalization of the marking}\label{marking} The holomorphic action gives \(T^2=[8]\) and
\(\overline T=-T\) by faithfulness on the tangent space. To recover the integral marking,
observe that conjugation implies
\(T_*\alpha_j=\sum_i M_{ij}\beta_i\) with \(M\) integral. Define
\[
 l=-A F_+/G_-,\qquad n=B F_-/G_+ .
\]
The first two trace formulas, evaluated on the \(\alpha\)-cycles, give
\[
 QM=\diag(l,n)\begin{pmatrix}\varphi&1\\1&-\varphi\end{pmatrix}.
\]
Inverting \(Q\) yields
\[
 M_{12}=-M_{21}=M_{11}+M_{22}=(l-n)/\sqrt5,\qquad
 M_{11}-M_{22}=l+n .
\]
Here \(3<A<4\) since \(A^2=-50+6\sqrt{105}\), and \(0<B=8/A<3\).
As \(z<10^{-4}\), \(x_0=(1-t)/2<1/20000\) and \(-\log x_0>9\).
For \(u_j=(a)_j(1-a)_j/(j!)^2\) we have \(u_j\le1\) and
\(u_j\ge a(1-a)/j\) for \(j\ge1\) since
\(u_{j+1}/u_j=j/(j+1)+a(1-a)/(j+1)^2\).
Thus \(F_\pm<1.001\), \(G_->1.81\), \(G_+>2.89\) since \(G_a\ge1-a(1-a)\log x_0\).
Consequently
\[
 0<n-l<1.001(4/1.81+3/2.89)<2\sqrt5,\qquad n<1.1 .
\]
It follows that \(M_{12}=-1\) and \(n-l=\sqrt5\). The diagonal difference
is odd with absolute value below \(\sqrt5\). If it were \(1\), then
\(n=\varphi>1.1\). Thus it is \(-1\), and \(M=N\), \(l=-\varphi\),
\(n=1/\varphi\). We obtain \(\varphi G_-=AF_+\) and
\(G_+=\varphi BF_-\), hence \(m(t)=AB=8\). The upper block is \(8N^{-1}\)
because \(T^2=[8]\).

Finally \(tA=125\sqrt{35}-425\sqrt3\),
\(tC=(375\sqrt3-105\sqrt{35})/4\) and
\(D=-(\sqrt{35}+5\sqrt3)/2\) by squaring with the indicated signs.
Substituting in \eqref{family} gives the evaluation of Theorem~\ref{eight}.

\subsection{Comparison at product two}\label{r2}
For completeness we put the smaller correspondence in the same notation. In this subsection only,
take \(t=\sqrt3/2\), \(\kappa=b=\sqrt3\), \(h=3\),
\(e=2/3\), \(\delta=-1\), \(v_5=\sqrt5\), and
\begin{align*}
 f(x)&=9x^5-15x^3+5x-1,\\
 d&=3(3(v_5-1)x^2-6x+2),\\
 s&=-3(-6x^2+(3+5v_5)x-1+v_5),\\
 p&=6x^2+3(v_5-1)x+1+7v_5,\qquad
 V_0=-\frac{12+(6-6v_5)x}{d}.
\end{align*}
Use \(L=dZ^2-sZ+p\) and \(J=ed+x(s-dZ)\) unchanged. Direct
polynomial reduction as in Appendix~\ref{table} gives \eqref{map} and
\[
 -5x+3hx^3-\delta+h(es+xp)/d=f V_0'+\tfrac12 f'V_0.
\]
For the second equality clear \(d^2\) and use \(v_5^2=5\). The
discriminant of \(L\) and the resultants with \(J\) and \(f(Z)\) are
nonzero at \(x=0\). The trace calculation above now uses the exact
differential \(\dd(yV_0)\). It gives
\[
 A=\kappa b e=2,\qquad B=b/\kappa=1,\qquad
 C=3b/\kappa=3,\qquad D=b\delta=-\sqrt3 .
\]
The same lattice argument applies. Indeed \(1<F_\pm\le 2/(1+t)<1.1\)
and \(G_\pm>1\) by the coefficient bounds. Thus \(n-l<3.3<2\sqrt5\)
and \(n<1.1\), which force \(M=N\) as before. Consequently \(m=2\)
and \eqref{family} gives the weight \(t(3+40j+20k)/10\), the mixed evaluation on the quarter fibre.

\section{Two full orders and a geometric separation}\label{red}
We now exclude the extra sign spaces directly at both explicit
parameters. This also addresses the possibility that an isogeny between
the two surfaces might exist over a larger field.

\subsection{Four finite-field calculations}
Use the scaled quintics \(f\) in Sections~\ref{eightproof} and
\ref{r2}, defined over \(\Q(\sqrt{105})\) and \(\Q\), respectively.
These changes of model preserve geometric isogeny questions.
The reductions in the table have \(\gcd(f,f')=1\) and nonzero leading
coefficient. The indicated roots of \(w^2=105\) specify degree-one
primes. Let \(N_i\) count curve points over \(\mathbb F_{p^i}\).
\[
\begin{array}{rrrrrrr}
\toprule
 r&p&w\bmod p&N_1&N_2& b_0&\text{square class of }b_0^2-4p^2\\
\midrule
 2&11&\text{--}&12&126&2&-30\\
 2&13&\text{--}&14&186&8&-17\\
 8&13&1&14&206&18&-22\\
 8&23&6&24&518&-6&-130\\
\bottomrule
\end{array}
\]
For a short reproducible count, choose the least positive nonsquare
\(d_0\bmod p\), put \(\tau^2=d_0\), and write
\(f(a+b\tau)=A_0+B_0\tau\) modulo \(p\). With \(\chi(0)=0\) and
\(\chi\) the quadratic character of \(\mathbb F_p\), the formulas are
\[
 N_1=p+1+\sum_{a\bmod p}\chi(f(a)),\quad
 N_2=p^2+1+\sum_{a,b\bmod p}\chi(A_0^2-d_0B_0^2).
\]
They count the unique point at infinity and \(1+\chi\) choices of each
ordinate, since the extension character is the character of the norm.
The numerator of the zeta function is the reciprocal characteristic
polynomial of Frobenius on the Jacobian Tate module
\cite[Ch.~III, Corollary 11.4]{Milne}. The trace \(p+1-N_1\)
is zero, so reciprocity and the second trace give
\[
 P_p(X)=X^4+b_0 X^2+p^2,\qquad 2 b_0=N_2-p^2-1.
\]

\subsection{Why field extensions cannot remove the obstruction}
The roots \(\lambda,\bar\lambda\) of \(X^2+b_0 X+p^2\) are distinct
and nonreal in each row. Their ratio cannot be a root of unity. Otherwise
\[
 \lambda/\bar\lambda+\bar\lambda/\lambda=b_0^2/p^2-2
\]
would be a rational algebraic integer, whereas \(p\nmid b_0\).
Thus for every \(k\ge1\) their \(k\)-th powers are distinct and
\[
 \Q(\lambda^k)=\Q(\lambda)=\Q\big(\sqrt{b_0^2-4p^2}\big).
\]
Indeed \(\lambda^k\) is nonreal and lies in this quadratic field.
The four roots of \(P_p\) are distinct. Frobenius to the power
\(2k\) is therefore diagonalizable over an algebraic closure, with two
eigenvalues each of multiplicity two.

Take the rational \(5\)-adic Tate module. Good reduction identifies
the action of a lift of arithmetic Frobenius with the finite-field
action, since the \(5^a\)-torsion is finite \'etale over the local
ring for these good primes \(p\ne5\) and the Jacobian of a smooth proper
curve has good reduction. See \cite[Chs.~I--III]{Milne}.
The geometric endomorphism algebra tensored with \(\Q_5\) acts
faithfully. Indeed in characteristic zero the compatible complex
torsion groups identify the integral Tate module with the homology
lattice tensored with \(\Z_5\). The rational homology representation
is faithful and remains so after scalar extension.
All endomorphisms of a rational basis are defined over a common number
field by descent, so a suitable even power of each Frobenius lift fixes
that field and centralizes this algebra.

In each row the quadratic field above remains a field at \(5\).
For \(r=2\) the square classes \(-30,-17\) give a ramified field and
an unramified field, respectively. For \(r=8\), \(-22,-130\) give
an unramified and a ramified field. Indeed the two units are nonsquares
modulo \(5\), while the other two valuations are odd. The centralizer
of each such Frobenius power is \(M_2\) of the resulting quadratic
extension of \(\Q_5\), since the four-dimensional vector space is
two-dimensional over the field generated by the power. Its dimension
over \(\Q_5\) is eight. If the geometric algebra had dimension eight,
it would equal the centralizer at both primes for that surface. Its centre
would be simultaneously ramified and unramified, an impossibility.
By Proposition~\ref{components} the dimension must be four, and the
intersection of Theorem~\ref{orders} is the full ring. The reduced
discriminants are therefore \(10\) and \(40\). Both algebras are division
by the valuation argument at \(2\), since \(X^2-X-1\) is irreducible
and separable modulo \(2\) and \(8=2\cdot2^2\).

If the surfaces were geometrically isogenous, descent would give an
isogeny over a number field containing \(\Q(w)\). Choose a place above
\(13\) with \(w\equiv1\). A common even power of its Frobenius lift
would have the same characteristic polynomial on both Tate modules.
But the fields over \(\Q\) generated by the two distinct eigenvalues
of the power are \(\Q(\sqrt{-17})\) in one row and
\(\Q(\sqrt{-22})\) in the other. They are different, contradicting
equality of the polynomials over \(\Q\). This finishes Theorem~\ref{eight}.

\subsection{A consequence for the two series}
Since \(H=\{(+,+),(-,-)\}\) in both examples, each has just two
independent normalized periods. In fact the four numbers
\[
 F_-(t_2),\ F_+(t_2),\ F_-(t_8),\ F_+(t_8)
\]
are linearly independent over \(\qq\). Apply Lemma~\ref{tensor} to
the product. Its endomorphism algebra is the direct product of the
two algebras, since a nonzero homomorphism between the simple surfaces
would be an isogeny. The balanced tensor product therefore splits into
the two individual summands via the two projections. The common
normalization in \eqref{period} cancels.

\section{A single-line identity and the golden ratio}\label{gold}
The sign \((+,-)\) permits a different construction. It preserves each
real-multiplication eigenline and reverses the sign of the cycles.
We first treat every point of this type. We then give the rational
calculation which fixes the original Family 10 weights.

\subsection{The square and its weight}
For either \(a\) write
\[
 c_n(a)=\frac{(1/2)_n(a)_n(1-a)_n}{(n!)^3},\qquad
 S_a(A_0,B_0;t)=\sum_{n\geq0}c_n(a)(A_0+B_0n)(1-t^2)^n.
\]
The argument \(a\) distinguishes \(c_n(a)\) from the mixed coefficients
\(c_j\) in Section~\ref{intro}. The coefficients are positive and decreasing
since each of \(n+1/2,n+a,n+1-a\) is less than \(n+1\).
For \(0<t<1\) the series and its derivatives converge locally uniformly.
By the quadratic transformation \eqref{analytic} and Clausen's identity
\cite[16.12.2]{D} with parameters \(a/2,(1-a)/2\) of sum \(1/2\),
\[
 F_a^2={}_3F_2\left(\tfrac12,a,1-a;1,1;z\right)
       =\sum_{n\ge0}c_n(a)z^n .
\]
The denominator parameters in Clausen's identity are twice the sum and
the sum plus \(1/2\), both equal to one. Since
\(z\partial_z=-z\partial_t/(2t)\), differentiation gives
\begin{equation}\label{pureweight}
 S_a(A_0,B_0;t)=F_a\mathcal D F_a,\qquad
 \mathcal D Y=A_0Y-\frac{B_0 z}{t}Y'.
\end{equation}
Suppose that at the parameter in question \(\mathcal D G_a=-g_a\mathcal D F_a\).
Then
\[
 2g_a F_a\mathcal D F_a
 =G_a\mathcal D F_a-F_a\mathcal D G_a
 =\frac{B_0 z}{t}(F_aG_a'-F_a'G_a)
 =\frac{2 B_0\sin(\pi a)}{\pi t}.
\]
For a given \(B_0\), the derivative condition determines \(A_0\) uniquely
because its coefficient in
\(\mathcal D G_a+g_a\mathcal D F_a\) is \(2G_a>0\).

\begin{proposition}\label{pure}
At every \(t\in(0,1)\) with \((+,-)\in H\), and for each \(a\),
there is a unique real algebraic \(\alpha_a\) such that
\[
 S_a(\alpha_a,1;t)=\frac{\sin(\pi a)}{\pi t g_a}.
\]
At an algebraic \(t\) the quantity \(1/(tg_a)\) is algebraic for
either sign exactly when this sign test holds for the fibre.
\end{proposition}
\begin{proof}
Use the action of type \((+,-)\) in Proposition~\ref{components}
with \(u=1\). In the two-dimensional period plane of a fixed sign,
a row \((fP_a,\ii gQ_a)\) maps to the row with coefficient pair
\[
 (f,g)\longmapsto\ii\epsilon_a(g,g_a^2f),\qquad
 \epsilon_-=1,\quad\epsilon_+=-1.
\]
Indeed \(X=\diag(1,-1)\) and \(Y=\diag(-g_-^2,g_+^2)\) in the changed
basis. The eigenvalue on \(\eta_a\) is \(\ii\epsilon_a g_a\), and the
trace on this plane is zero. Consequently the action on \(\xi_a\)
is \(\ii\epsilon_a(d_a\eta_a-g_a\xi_a)\). Both coefficients are
algebraic by Section~\ref{descent}, and real after division by
\(\ii\epsilon_a\) by the displayed row rule. The opposite eigenclass
is \(\xi_a-d_a\eta_a/(2g_a)\). Multiplying it by \(a/t\) gives
\[
 \alpha_a\eta_a-(z/t)\nabla_t\eta_a,\qquad
 \alpha_a=\frac{a}{t}\left(t-\frac{d_a}{2g_a}\right).
\]
The first coefficient of the row rule gives
\(\mathcal D G_a=-g_a\mathcal D F_a\) with \(A_0=\alpha_a,B_0=1\).
Equation~\eqref{pureweight} proves the equality, and positivity of
\(F_a^2\) gives uniqueness. For the last assertion, \(G_a,F_a\) have
labels differing by \((+,-)\) in Theorem~\ref{A}.
\end{proof}

\subsection{The quartic CM model}
We use the explicit correspondence of van Wamelen
\cite[\S11.3]{vanW} with the normalization and second-kind reduction of
Appendix~\ref{goldtable}. Put
\[
 t_0=\frac{11\sqrt6}{27},\quad z_0=\frac1{243},\quad
 \kappa_0=\frac{\sqrt6}{3},\quad \rho_0^2=\frac{\sqrt6}{27},
 \quad \rho_0>0 .
\]
Here \(t_0\) is a separate CM parameter and is not indexed by a
value of \(m\). The substitution \(u=\kappa_0x,\ v=\rho_0 y\) gives
\(y^2=f(x)=4x^5-30x^3+45x-22\) by direct expansion. With
\(\omega_j=x^j\dd x/y\) for \(0\le j\le3\) we get
\[
 \eta_+=\frac{\kappa_0}{\rho_0}\omega_0,\qquad
 \eta_-=\frac{\kappa_0^2}{\rho_0}\omega_1 .
\]
Let
\[
 s=\sqrt5,\quad h_\pm=\sqrt{5\pm s},\quad
 \mu=\ii h_-,\quad \nu=-\ii h_+,\quad c_0=\nu/\mu=-\varphi.
\]
The root functions \(S,P_0^\ast\) in Appendix~\ref{goldtable} will be
abbreviated as \(S,P^\ast\) here. They are distinct from the period
matrix \(P\). For the generic roots \(X_1,X_2\) of
\(X^2-SX+P^\ast=0\), set
\[
 Y_i=\frac{y(S'X_i-(P^\ast)')}{\mu(c_0X_i+x-c_0 S)} .
\]
Appendix~\ref{goldtable} proves \(Y_i^2=f(X_i)\), with the requisite
nonvanishing conditions. As in Section~\ref{eightproof}, the unordered
pair translated at infinity gives an integral endomorphism \(\Phi\).
The normalization of the cover ordering the roots gives the trace
on all four classes, including the meromorphic forms of the second kind.
For \(j\ne i\), differentiating the quadratic cancels the numerator
in \(Y_i\) and gives
\[
 \frac{\dd X_i}{Y_i}=\frac{\mu x-\nu X_j}{X_i-X_j}\frac{\dd x}{y}.
\]
Sum after multiplying by \(1,X_i,X_i^2,X_i^3\). The resulting
coefficients of \(\dd x/y\) are
\[
 \nu,\quad \mu x,\quad\mu h_2,\quad\mu h_3,\qquad
 h_2=xS-c_0P^\ast,\quad
 h_3=x(S^2-P^\ast)-c_0 P^\ast S .
\]
For example the difference quotient of the cubes is
\(X_1^2+X_1X_2+X_2^2=S^2-P^\ast\), and the crossed numerator gives
\(X_1X_2(X_1+X_2)=P^\ast S\).
The primitives of Appendix~\ref{goldtable} reduce \(h_2,h_3\) to the
indicated cubic polynomials. Hence the full action is
\begin{align*}
 \Phi^*\omega_0&=\nu\omega_0,&
 \Phi^*\omega_1&=\mu\omega_1,\\
 \Phi^*\omega_2&=\tfrac32(\mu+\nu)\omega_0-\mu\omega_1-\mu\omega_2,&
 \Phi^*\omega_3&=-\tfrac52\nu\omega_0+3(\mu+\nu)\omega_1-\nu\omega_3 .
\end{align*}
In particular the combinations
\[
 \theta_-=3\omega_0-\omega_1-2\omega_2,\qquad
 \theta_+=-5\omega_0+12\omega_1-4\omega_3
\]
have eigenvalues \(-\mu,-\nu\). Indeed the coefficients of the first
pullback are \((-3\mu,\mu,2\mu,0)\), and of the second
\((5\nu,-12\nu,0,4\nu)\). On holomorphic forms the two eigenvalues
are purely imaginary. The tangent action is faithful, so complex
conjugation negates \(\Phi\). Equivalently it changes the sign of
both \(Y_i\), which negates the divisor class since a point plus its
hyperelliptic conjugate is linearly equivalent to twice infinity.

\subsection{Recovering the integral action}
In the cut basis, conjugation forces
\(\Phi_*\alpha_j=\sum_i M_{ij}\beta_i\) with integral \(M\). Evaluate
\(\Phi^*\eta_-=\mu\eta_-\) and \(\Phi^*\eta_+=\nu\eta_+\) on both
\(\alpha\)'s. By \eqref{period},
\[
 QM=\diag(L,H_0)P,\qquad L=h_-F_-/G_->0,\quad H_0=-h_+F_+/G_+<0 .
\]
Since \(Q^{-1}=(1+\varphi^2)^{-1}
\left(\begin{smallmatrix}\varphi&1\\-1&\varphi\end{smallmatrix}\right)\),
the entries satisfy
\begin{align*}
 M_{11}=M_{22}&=(L+H_0)/s,\\
 M_{12}&=-((5+s)L-(5-s)H_0)/10,\\
 M_{21}&=-((5-s)L-(5+s)H_0)/10 .
\end{align*}
Both off-diagonal entries are negative. With \(x_0=(1-t_0)/2<1/100\)
the coefficient bounds of Section~\ref{marking} give
\(F_\pm<100/99\) and \(G_a>1+4a(1-a)\), since \(-\log x_0>4\).
Thus \(h_-<7/4,\ h_+<11/4\) imply
\[
 0<L-H_0<\frac{100}{99}
       \left(\frac{175}{136}+\frac{275}{184}\right)<3 .
\]
The sum of the two negative integers is \(H_0-L>-3\). Both must
be \(-1\), so their difference \(-M_{11}\) vanishes.
This forces \(L=1,\ H_0=-1\). In particular
\begin{equation}\label{goldperiod}
 M=\begin{pmatrix}0&-1\\-1&0\end{pmatrix},\qquad
 g_-=h_-,\quad g_+=h_+ .
\end{equation}
Here \(m=2\sqrt5\) is irrational and \(\rho=\varphi\) has norm
\(-1\). Theorem~\ref{A} therefore gives exactly the signs
\((+,+),(+,-)\). Since \(\mu^2=s-5\) is totally negative in \(K\)
and \(\nu=-\varphi\mu\), the minimal polynomial is
\(X^4+10X^2+20\), and the entire rational endomorphism algebra is
\(\Q[\Phi]\).

There is also an integral conclusion. As \(\Phi\) is purely
off-diagonal on the lattice and \(M\) is unimodular, testing the
two blocks as in Section~\ref{ordersproof} gives
\[
 \End_{\C}(J_{t_0})=\OK\oplus\Phi\OK .
\]
The relative trace discriminant on \(1,\mu\) is
\(-4(5-\sqrt5)\). To check maximality put
\(5-\sqrt5=2(3-\varphi)\), where \(\Nm(3-\varphi)=5\).
The prime two is inert and \(3-\varphi\) generates a prime of norm
five. At either prime the radicand has valuation one, hence adjoining
its square root gives the maximal local order. Indeed the two terms
in \(x+y\mu\) have valuations of different parities for the normalized
valuation upstairs, so integrality forces both \(x,y\) integral
downstairs. Away from these primes the trace determinant is a unit,
which excludes a larger integral lattice by trace duality. The absolute
discriminant is therefore \(5^2\Nm(4(5-\sqrt5))=8000\).

\subsection{The weight and the evaluation}
Let \(A_-=13,\ A_+=21,\ B_0=220\) and
\(\ell_a=A_a\eta_a-(220 z_0/t_0)\nabla_t\eta_a\).
From Section~\ref{cut} the coefficients in units of \(\dd u/v\) are
\[
 13u-\frac{22}{t_0}(t_0u+u^2-1),\qquad
 21-\frac{66}{t_0}(t_0+u^3-2u).
\]
Using \(\kappa_0/t_0=9/11\), \(t_0\kappa_0=22/27\) and
\(\kappa_0^2=2/3\), substitution of \(\kappa_0 x\) gives
\(9\kappa_0(3-x-2x^2)\) and \(9(-5+12x-4x^3)\), respectively.
Thus \(\ell_-=9\kappa_0^2\theta_-/\rho_0\) and
\(\ell_+=9\kappa_0\theta_+/\rho_0\). These are the opposite
eigenclasses. The same matrix \(M\) acts on their periods.
Since \(QM=\diag(1,-1)P\), the two first-block equations give
\(\mathcal D G_a=-h_a\mathcal D F_a\), with the matching sign in
\eqref{pureweight}. Uniqueness there shows that a common nonzero slope
fixes the two intercept-to-slope ratios at \(13/220,21/220\). The
primitive positive integer normalization has slope \(220\).

For \(S_\pm=S_{a_\pm}(A_\pm,220;t_0)\), the Wronskian reduction yields
\[
 S_\pm=\frac{90\sqrt6\,\sin(\pi a_\pm)}{\pi h_\pm}
 =\frac{18\sqrt{15}\,\sin(2\pi a_\pm)}{\pi}
 =\frac9\pi\sqrt{\frac{15}{2}(5\pm\sqrt5)} .
\]
Indeed \(220/t_0=90\sqrt6\) and
\(h_\pm=\sqrt{10}/(2\cos(\pi a_\pm))\) by the half-angle formulas.
All roots are positive. Squaring and adding gives \(6075/\pi^2\),
and division gives \(S_+/S_-=\varphi\).
For the Ferrers function \(\mathsf P_\lambda\) evaluated at \(t_0\),
\cite[14.3.1 and 14.10]{D} gives \(F_a=\mathsf P_{a-1}=\mathsf P_{-a}\)
and \(z_0 F_a'=a(t_0 F_a-\mathsf P_a)\). Hence
\[
 S_-=9\mathsf P_{-1/10}(\sqrt6\,\mathsf P_{1/10}-\mathsf P_{-1/10}),
 \quad S_+=9\mathsf P_{-3/10}(3\sqrt6\,\mathsf P_{3/10}-5\mathsf P_{-3/10}).
\]
This proves Theorem~\ref{Golden}.

\section{The quarter fibre, Shimura comparison and units}\label{units}
We include both the identification and
the obstruction to using it for a global period identity. We extend
the finite-order calculation to the full family of marked orders.

\subsection{A specialization in the discriminant-ten family}
Use \(f_*(x)=9x^5-15x^3+5x-1\) as in Section~\ref{r2}.
In Baba and Granath's convention \cite[Proposition 4.2 and Theorem 4.8]{BG},
the parameter \(j=4\) gives \(s=\sqrt{-10(1-4j)}/5=\sqrt6\) and
\((8j-27)/5=1\). With \(a=\sqrt6\) their specialized sextic is
\begin{align*}
 g(w)={}&(a^2+2a-10)w^6-4(3a+4)w^5+15(3a^2+2a+2)w^4\\
 &-40aw^3+15(-3a^2+2a-2)w^2-4(3a-4)w-(a^2-2a-10).
\end{align*}
Substitution of \(x=(a/3)(1+w)/(1-w)\) gives
\begin{align*}
 (1-w)^6 f_*(x)
 &=\tfrac{4a}{3}(1+w)^5(1-w)-\tfrac{10a}{3}(1+w)^3(1-w)^3\\
 &\quad+\tfrac{5a}{3}(1+w)(1-w)^5-(1-w)^6
 =-\tfrac{a}{12}g(w).
\end{align*}
The last equality uses only \(a^2=6\). Thus \(y=\gamma v_B/(1-w)^3\)
with \(v_B^2=g(w)\), \(\gamma^2=-a/12\), gives a geometric isomorphism
of the smooth curves. The inverse abscissa is \(w=(3x-a)/(3x+a)\).
As a check, the Igusa coordinates in this convention are
\[
 \left(\frac{1575}4,\frac{556875}{128},
       \frac{42373125}{1024},\frac{184528125}{4096}\right)
 =\left(140\lambda,550\lambda^2,1860\lambda^3,256\lambda^5\right),
 \qquad \lambda=\frac{45}{16}.
\]
For a pair \(F,G\) of binary forms of degrees \(m,n\) use
\[
 (F,G)_k=\frac{(m-k)!(n-k)!}{m!n!}
 \sum_{j=0}^k(-1)^j\binom kj
 \partial_X^{k-j}\partial_Y^jF\,
 \partial_X^j\partial_Y^{k-j}G .
\]
For \(b=Y^6 f_*(X/Y)\), let \(i=(b,b)_4,\ \Delta=(i,i)_2\)
and \(A=(b,b)_6,\ B=(i,i)_4,\ C=(i,\Delta)_4\).
Then the conventional quantities
\begin{align*}
 I_2&=-120A,& I_4&=-720A^2+6750B,\\
 I_6&=8640A^3-108000AB+202500C,& I_{10}&=81\operatorname{disc}(f_*)
\end{align*}
give \((3150,202500,190451250,184528125)\) by polynomial
differentiation. Substituting \(J_2=I_2/8,\ J_{10}=I_{10}/4096\),
\(J_4=(4J_2^2-I_4)/96\) and
\(J_6=(8J_2^3-160J_2J_4-I_6)/576\) gives the tuple above.
The fractional linear transformation already proves the isomorphism.

\subsection{An obstruction under arbitrary finite covers}
For the specific Heun example of \cite[abstract]{Heun}, the equation is
\[
 H''+\left(\frac2{3u}+\frac1{2(u-1)}+\frac1{2(u-27/2)}\right)H'
      +\frac{7(u-4)}{144u(u-1)(u-27/2)}H=0 .
\]
At a finite singularity \(u_0\) of \(Y''+pY'+qY=0\) the indicial
polynomial is
\(s(s-1)+s\lim(u-u_0)p+\lim(u-u_0)^2q\).
Here the last term vanishes, giving differences \(1/3,1/2,1/2\).
At infinity replace \(u\) by \(1/v\), so the coefficients become
\(2/v-p(1/v)/v^2,\ q(1/v)/v^4\).
This gives \(s^2-2s/3+7/144\), with roots \(1/12,7/12\).
For the Gauss equation of parameters \(\alpha,\beta;1\) the same
calculation gives differences \(0,|1-\alpha-\beta|,
|\alpha-\beta|\) at \(0,1,\infty\). Thus the two equations in \(x=(1-t)/2\)
have profiles \((0,0,4/5),(0,0,2/5)\), and those in \(z\) have
\((0,1/2,2/5),(0,1/2,1/5)\). The elliptic example
\((1/2,1/2;1)\) of \cite[p.~408]{BGPF} has profile \((0,0,0)\).

\begin{proposition}\label{obstruction}
Neither of the two rank-two period systems is projectively isomorphic
to the displayed Heun system after pullback to any common finite
algebraic cover of the two parameter lines.
\end{proposition}
\begin{proof}
All local exponent differences for this Heun equation are rational and
nonintegral. The Frobenius local solutions have no logarithms, and
local projective monodromy is finite, including at ordinary points.
On the Gauss side at \(x=0\), reduction of order starting with the
solution \(F(0)=1\) gives
\[
 F(x)\int\frac{\dd x}{x(1-x)F(x)^2}.
\]
The integrand has residue one. Projective local monodromy is
nontrivial unipotent. At a point above \(x=0\) on a common finite cover
the ramification indices raise the monodromies to positive powers.
Such powers preserve the two incompatible properties.
\end{proof}
This argument concerns the displayed equation. It leaves other
equations and isolated special-value comparisons open.

\subsection{The representation and its adjoint}
In the notation of Theorem~\ref{orders}, put \(j=j_r\), \(n=P_0Q_0\).
Then \(j^2=nI\), \(jU=(I-U)j\), \(U^2=U+I\).
For \(r=2\), the ordered basis \(I,U,j,Uj\) applied to the first
coordinate vector gives columns
\[
 \begin{pmatrix}1&0&0&0\\0&-1&0&0\\0&0&-1&-2\\0&0&1&1\end{pmatrix}
\]
of determinant \(-1\). This identifies the homology representation
with left multiplication on the order. The integral unit \(E=I+j\)
has positive eigenvalue \(1+\sqrt2\), and \(U\) has positive eigenvalue
\(\varphi\). They satisfy \(E^2=2E+I\) and
\[
 C=UE,\qquad C^2=C-I,\qquad C^3=-I,\qquad (2C-I)^2=-3I,
\]
by \(UjU=-j\). Thus \(C\) has order six.
For \(k\ge1\) the powers of \(U,E\) are \(\mathcal F_k U+\mathcal F_{k-1}I\)
and \(\mathcal Q_k E+\mathcal Q_{k-1}I\), respectively, where \(\mathcal F_0=\mathcal Q_0=0\),
\(\mathcal F_1=\mathcal Q_1=1\), and the recurrences have the form
\(X_{k+2}=dX_{k+1}+X_k\) with \(d=1,2\). Here the letters
denote Fibonacci and Pell numbers only in this paragraph.

To fix the signs of the polarization, traverse a cut in increasing
\(u\) on the sheet with \(v>0\) for a positive cut, and with
\(v=-\ii\sqrt{|f_t(u)|}\) for a negative cut, where \(f_t\) denotes
the quintic defining \(C_t\). These choices give the orientation of
Section~\ref{cut}. In the local parameter \(v\) at a shared endpoint
the ordered tangents \((\alpha,\beta)\) have directions
\((-1,-\ii)\) if the positive interval is on the left and
\((1,\ii)\) otherwise. Hence
\[
 \mathcal J=\begin{pmatrix}0&B_\star\\-B_\star^{\mathsf T}&0\end{pmatrix},
 \qquad B_\star=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
The Rosati adjoint for the principal polarization is
\(Y^\dagger=\mathcal J^{-1}Y^{\mathsf T}\mathcal J\).
The relations \(R_1^{\mathsf T}B_\star=B_\star R_2\) and
skew symmetry of \(B_\star N,\ B_\star^{\mathsf T}N^{-1}\) give
\(U^\dagger=U,\ j^\dagger=j\) for all \(r\).

\begin{theorem}\label{pell}
Let \(x,y\) be positive integers with \(x^2-ny^2=\pm1\),
put \(E=xI+yj\), and let \(a,b\in\Z\).
Among the products \(U^a E^b\), only \(a=b=0\) preserves the
principal polarization. A nonidentity product has finite order exactly
when
\[
 n=2,\quad x=y=1,\quad |a|=|b|=1 .
\]
Its order is six for equal signs and three for opposite signs.
\end{theorem}
\begin{proof}
The Pell condition makes \(E\) an integral unit. Put
\(\varepsilon=x+y\sqrt n>1,\ \varepsilon'=x-y\sqrt n\) and
\[
 L_a=\varphi^a+(-\varphi^{-1})^a,\qquad
 X_b=(\varepsilon^b+(\varepsilon')^b)/2.
\]
Here \(X_b\) is the integral scalar coefficient of \(E^b\), including
for negative \(b\) by the unit condition. The reduced trace and norm of
\(U^aE^b\) are \(L_a X_b\) and \((-1)^a(x^2-ny^2)^b\), since
the \(jK\) component has trace zero. Both trace factors are nonzero.
The absolute values of \(L_a\) are \(2,1,3,4,\ldots\) at
\(|a|=0,1,2,3,\ldots\) by the Fibonacci recurrence.
For \(|b|\ge1\), \(|X_b|\ge1\), with equality only if
\(|b|=1,\ x=y=1,\ n=2\). Indeed \(|X_1|=x\), and the positive
sequence for \(b\ge1\) has the form
\((\varepsilon^b\pm\varepsilon^{-b})/2\).
It increases strictly from \(b=1\), since
\(\varepsilon\ge1+\sqrt2\) and
\(\varepsilon^2-\varepsilon^{-2}>\varepsilon+\varepsilon^{-1}\).
Negative powers have the same absolute scalar parts.

Both \(U\) and \(E\) have infinite order. For \(a,b\ne0\) the product
is nonscalar since \(K\cap\Q[j]=\Q\) and the two real eigenvalues
of either nonzero power have unequal absolute values.
A finite-order element has roots of unity as reduced roots.
Norm \(-1\) gives positive discriminant, so both roots would be
real and hence \(1,-1\), contradicting the nonzero trace. For norm one a nonscalar
finite-order element cannot have trace \(\pm2\), since a finite-order
matrix in characteristic zero is diagonalizable. Thus
\(|L_a X_b|=1\). The bounds leave only the stated cases, and
their polynomials are \(X^2-X+1\) or \(X^2+X+1\) according to the signs.

Finally the condition \((U^aE^b)^\dagger U^aE^b=I\) gives
\(U^{2a}=E^{-2b}\in K\cap\Q[j]=\Q\), forcing \(a=b=0\)
by the same eigenvalue argument.
\end{proof}
The statement concerns a product of two powers. It gives no
classification for unrestricted words.

\section{Additional exact arguments and conjugate markings}\label{more}
The product-eight proof scales to higher degree if we keep the
absolute coordinate \(z\) as a field generator. The following table
specifies the real embeddings and the integer acting on homology.
In this section \(n=P_0Q_0\), \(q=Q_0\), so \(r=n/q^2\).
Use \(M_n(Z)\) for the irreducible polynomial in the data file
\texttt{cert\_\(\langle n\rangle\)\_1.json} in \texttt{checks/marked}.
The field generator is the indicated root in \((0,1)\). Entries in
the root column are locators only. When two occur they are ordered
by increasing value and correspond to the denominators in the next
column in the same order. The integer \(D_n\) is the degree of the
correspondence denominator. Each locator is rounded to eight decimal
places. The root order and the exact defining data take precedence.
\[
\begin{array}{rrrrrl}
\toprule
 n&\deg M_n&D_n&\text{roots in }(0,1)&q& r\\
\midrule
 3&4&5&0.04131792&1&3\\
 4&4&6&0.00826812&1&4\\
 5&2&9&0.00196150&1&5\\
 6&6&10&0.00052968,\ 0.60587720&1,2&6,\ 3/2\\
 7&12&13&0.00015817&1&7\\
 9&14&17&0.00001771&1&9\\
 10&10&18&0.00000648,\ 0.09961652&1,2&10,\ 5/2\\
 11&8&21&0.00000249&1&11\\
 12&8&22&0.00000099,\ 0.77381679&1,3&12,\ 4/3\\
 14&6&26&0.00000018,\ 0.01804210&1,2&14,\ 7/2\\
\bottomrule
\end{array}
\]
For clarity the three smallest defining equations are
\begin{align*}
 M_3&=65536-1935360Z+9140688Z^2-16664940Z^3-59049Z^4,\\
 M_4&=25000-3460625Z+61487164Z^2-1043409328Z^3-158470336Z^4,\\
 M_5&=126976-64693952Z-20511149Z^2 .
\end{align*}
The first order with two embeddings in this list has
\begin{align*}
 M_6={}&-9765625+18720703125Z-2057174971875Z^2\\
 &+2877745055686875Z^3-11695954221707652Z^4\\
 &+22886177673260304Z^5-18836004445705152Z^6 .
\end{align*}

\subsection{Uniform coefficient formula}
In the indicated embedding put \(t=\sqrt{1-z}\), \(h=1-z\) and take
\(b>0\) from the field element \(b^2\) in the data. Write
\(\delta\) for the field element in the same record. For each listed
parameter the coefficients of \(1,j,k\) in the series
\eqref{family} are respectively
\begin{equation}\label{weightsmore}
 \frac{nh/b+3b+b\delta}{10q},\qquad
 \frac{2nh}{qb},\qquad \frac{2b}{q}.
\end{equation}
In particular a second example with a quadratic argument, besides
product eight, can be stated using relatively small integers.
\[
 \begin{gathered}
 M_5(z)=0,\quad 0<z<1,\quad
 b^2=\frac{244672-108547z}{77248},\qquad
 \delta=-\frac{87158976+20511149z}{31240000},\\
 \sum_{j,k\ge0}
 \left(\frac{5(1-z)/b+(3+\delta)b}{10}
       +\frac{10(1-z)}b j+2bk\right)c_jd_k z^{j+k}=\frac1\pi .
 \end{gathered}
\]

\subsection{Exact certificate and degree bounds}
For the proof change variables by \(u=t x,\ v=\sqrt t\, y\). Then
\(y^2=f(x)=h^2x^5-5hx^3+5x-2\).
In each record the lists \texttt{M}, \texttt{b2} and \texttt{delta}
give increasing powers of \(z\). The lists \texttt{d}, \texttt{s},
\texttt{p} and \texttt{N} give increasing powers of \(x\) with
entries in \(\Q[Z]/(M_n)\), represented in increasing powers of
\(Z\). Denote the last polynomial by \(V\), reserving \(N\) for the
integral matrix in \eqref{exchange}. In particular \(V\) is the
numerator of the primitive, with denominator \(d\).

Compute \(e=n/b^2,\ L=dX^2-sX+p,\ J=ed+x(s-dX)\).
The exact checks are
\begin{align}
 f(x)L_x^2+b^2 f(X)J^2&\equiv 0\pmod L,\label{mapnew}\\
 (-5x+3hx^3-\delta)d^2+h(es+xp)d
 &= f(V'd-Vd')+\tfrac12 f'Vd.\label{primnew}
\end{align}
The first identity is a congruence over the rational function field.
For explicit reproducibility, specialize \(x\) to the first
\(8D_n+4\) nonnegative integers with \(d(x)\ne0\). At each, write
\(S=s/d,\ P^\ast=p/d\). Reduce a product of two linear polynomials in
\(X\) with coefficient pairs \((a,b_1),(c,d_1)\) to the pair
\[
 (ac-P^\ast b_1d_1,\ ad_1+b_1 c+S b_1d_1).
\]
Use \(L_x=(p'-P^\ast d',Sd'-s')\) and
\(J=(ed+xs,-xd)\) in these coordinates. In every row the two
components in \eqref{mapnew} vanish, as does the difference of the
sides of \eqref{primnew}. At the first accepted sample the discriminant
\(s^2-4dp\) and the norms \(a^2+Sab_1+P^\ast b_1^2\) for
\(J,f(X)\) are nonzero.
These computations are implemented exactly in \texttt{verify\_more.py}.
They suffice because \(\deg_x(s),\deg_x(p)\le D_n\),
\(\deg_x(V)<D_n\) and the degree in \(x\) before pseudo-division
in \eqref{mapnew} is at most \(2D_n+3\). There are six reductions
in \(X\), each raising this bound by at most \(D_n\), as in
Appendix~\ref{table}. Thus each final polynomial coefficient has
degree at most \(8D_n+3\). The second identity needs degree at most
\(2D_n+3\). The argument uses exact evaluation and the polynomial
root bound, without any inference from a decimal residual.

Both identities now have the same interpretation as
\eqref{map} and \eqref{primitive}. In particular the ordinate formula
\(Y_i=yL_x(x,X_i)/(\ii b J(x,X_i))\) produces an integral endomorphism
\(T\) with
\[
 T^*\eta_-=-\ii\widehat A\eta_+,\quad
 T^*\eta_+=\ii\widehat B\eta_-,\quad
 T^*\xi_-=\ii(3\widehat B\xi_++b\delta\eta_+),\qquad
 \widehat A=\frac{nt}{b},\quad \widehat B=\frac bt .
\]
Indeed the first two traces are \(-\ii b e\) on \(x\,\dd x/y\)
and \(\ii b x\) on \(\dd x/y\). The second-kind reduction subtracts
the exact differential \(\dd(yV/d)\), since dividing \eqref{primnew}
by \(d^2\) produces \(f(V/d)'+f'(V/d)/2\).
It follows that \(T^2=[n]\) and \(\overline T=-T\).

\subsection{Separating embeddings by integral homology}
Only the integral marking remains. The following interval checks
are part of the proof. Exact integer factorization by the polynomial
algorithms in SymPy verifies that each \(M_n\) is irreducible over
\(\Q\). Rational isolation of all real roots to width \(10^{-86}\)
gives exactly the indicated roots in \((0,1)\). In each embedding
we certify \(b^2>0\). Use \(x_0=(1-t)/2\), \(u_i=(a)_i(1-a)_i/(i!)^2\),
and
\[
 k_i=2\psi(i+1)-\psi(i+a)-\psi(i+1-a).
\]
For the numerical enclosure count \(i=0,\ldots,31\).
Evaluate \(F_a\) by \(\sum u_i x_0^i\) and \(G_a\) by
\(\sin(\pi a)\sum u_i(k_i-\log x_0)x_0^i/\pi\)
\cite[15.8.10]{D}. Since the digamma function increases on the
positive reals, \(k_i>0\). Also
\[
 k_{i+1}-k_i=\frac2{i+1}-\frac1{i+a}-\frac1{i+1-a}<0 .
\]
Using \(u_i\le1\), enlarge the intervals before the sine factor by
the respective radii
\(x_0^{32}/(1-x_0)\) and
\((k_0-\log x_0)x_0^{32}/(1-x_0)\).
All operations including the elementary functions and digamma use
outward enclosures in Arb at 320 bits \cite{Arb}. For each specified
root and \(q\), with \(l=-\widehat A F_+/G_-\) and
\(v_0=\widehat B F_-/G_+\), the verifier gives
\[
 \left|\frac{l-v_0}{\sqrt5}+q\right|<10^{-6},
 \qquad |l+v_0+q|<10^{-6}.
\]
By the matrix identities of Section~\ref{marking} both expressions
inside the absolute values are integers. They vanish. Thus the lower
block equals \(qN\), and the upper block is \(nN^{-1}/q\) by squaring.
It follows that \(T=qT_{n/q^2}\) and \(m=n/q^2\).
Dividing the three pullback coefficients by \(q\) gives
\(A=nt/(qb),\ C=3b/(qt),\ D=b\delta/q\).
This proves \eqref{weightsmore} using Theorem~\ref{infinite}.
Irreducibility also proves that the arguments on each double row of
the table are algebraic conjugates.

\subsection{Full rings for the additional arguments}
For each row we give two good reductions. A tuple
\((p,z_p,a,b_0,d_0)\) means that \(z_p\) is the reduction of the
root of \(M_n\), the Frobenius polynomial is
\(X^4-aX^3+b_0X^2-paX+p^2\), and \(d_0\) denotes the squarefree
radicand of the quadratic field obtained below. The prime \(\ell\)
in the last column distinguishes the corresponding quadratic
algebras over \(\Q_\ell\).
\[
\begin{array}{rrrr}
\toprule
 n&\text{first tuple}&\text{second tuple}&\ell\\
\midrule
 3&(11,3,0,2,-30)&(61,33,-12,158,-13)&3\\
 4&(7,6,0,6,-10)&(13,8,0,-10,-1)&5\\
 5&(11,3,0,2,-30)&(19,3,-12,74,-10)&3\\
 6&(13,5,0,20,-69)&(37,5,0,20,-141)&7\\
 7&(31,4,12,98,-22)&(41,19,-12,118,-2)&3\\
 9&(41,6,0,62,-5)&(71,17,0,-38,-130)&3\\
 10&(19,3,-12,74,-10)&(71,17,0,-38,-130)&7\\
 11&(11,3,0,2,-30)&(41,31,0,2,-105)&7\\
 12&(7,4,0,2,-3)&(17,4,0,26,-30)&5\\
 14&(11,3,0,2,-30)&(23,22,0,24,-385)&3\\
\bottomrule
\end{array}
\]
Each \(z_p\) is a simple root modulo \(p\) with leading coefficient
a unit. Hensel lifting gives the required degree-one prime.
For \(h=1-z_p\) the quintic is squarefree of degree five. The two
counts in Section~\ref{red} give \(a=p+1-N_1\) and
\(2b_0=a^2-(p^2+1-N_2)\). These finite identities, including the
splitting tests, are verified in \texttt{reductions.py}.
If \(a=0\), use the square class of \(b_0^2-4p^2\) exactly as in
Section~\ref{red}. If \(a\ne0\), every listed polynomial is
\((X^2-(a/2)X+p)^2\), with \(p\nmid a/2\).
Frobenius over a finite field is semisimple on the rational Tate
module \cite[Ch.~II]{Milne}. The same nonintegrality argument for
the quotient of its two eigenvalues uses \((a/2)^2/p-2\)
and shows that every positive power generates the field with
square class \((a/2)^2-4p\).

For either profile, the centre of the centralizer for a suitable
even power is \(\Q(\sqrt{d_0})\otimes\Q_\ell\). When split, this
means two distinct eigenvalues over \(\Q_\ell\) each of multiplicity
two, giving \(M_2(\Q_\ell)\times M_2(\Q_\ell)\) as the centralizer.
Its dimension is still eight. When nonsplit the argument in
Section~\ref{red} applies verbatim. The two Legendre symbols
\((d_0/\ell)\) in each row differ. Zero detects ramification since
the radicand is squarefree and \(\ell\) is odd. The two centres are
therefore nonisomorphic, excluding dimension eight. Every embedding
has the same geometric endomorphism dimension by field conjugation.
The order in Theorem~\ref{orders} is full and its reduced discriminant
is \(5n\). The algebras for \(n=4,5,9,11\) split since these integers
are norms of \(2,\sqrt5\varphi,3,4-\varphi\) in \(K\), respectively.
Each of the other listed \(n\)'s has an inert prime to an odd
valuation, so its algebra is division.
This proves Theorem~\ref{morethm}.

\section{Real conjugates and effective decisions}\label{effective}
The finite exceptional set in Lemma~\ref{cmfinite} has no explicit
height bound in this argument. A fixed input is more accessible.
We separate a bound on conjugates from a decision procedure.

\subsection{An arithmetic bound on real conjugates}
Suppose \(r=P_0/Q_0>1\) is rational and the full geometric algebra
at \(t_r\) is a division quaternion algebra. Let \(z'\) be a conjugate
of \(z_r\) in \((0,1)\) and \(t'=\sqrt{1-z'}\). Field conjugation
preserves the geometric ring. Even if the chosen embedding sends
\(t_r\) to \(-t'\), the curves at parameters \(\pm t'\) are isomorphic
over \(\C\) by \((u,v)\mapsto(-u,\ii v)\). Thus the geometric ring at
\(t'\) has the same reduced discriminant. By Section~\ref{algebra}
the only possible nontrivial sign for a division quaternion algebra
is \((-,-)\). Hence \(m(t')=P'/Q'\) in lowest terms, with \(P'>Q'\),
and Theorem~\ref{orders} gives
\[
 P'Q'=P_0Q_0=n.
\]
Every prime power dividing \(n\) exactly must go entirely to one of
\(P',Q'\). Of the \(2^{\omega(n)}\) allocations exactly half have
\(P'>Q'\), where \(\omega\) counts distinct primes. Each allocation gives
at most one real root by strict monotonicity. Thus the number of
conjugates in the open interval is at most \(2^{\omega(n)-1}\).
The rows with two roots in Section~\ref{more} attain this bound. The
division hypothesis matters to the argument because the sign \((-,+)\)
can give a split algebra without a rational period product.

\subsection{Computing an individual argument and its weights}
Here an effective procedure means a terminating algorithm over exact
algebraic data with no complexity guarantee. We describe all required
searches so that termination does not rely on recovering numbers from
a numerical fit.

Enumerate real algebraic \(t\) in \((0,1)\) by defining polynomials
and isolating intervals. At the same time enumerate four rational
functions \(S,P^\ast,H_1,H_0\) on \(C_t\) over \(\qq\). This is a
single enumeration by finite description length. In the quadratic
algebra
\[
 X^2-SX+P^\ast=0,\qquad Y=H_1X+H_0,
\]
test the nonvanishing of the discriminant and the norm of \(Y\), and
the identity \(Y^2=X^5-5X^3+5X-2t\). These are finite tests using
\(v^2=u^5-5u^3+5u-2t\) and the quadratic relation. Every success
gives a rational map from the curve to its Jacobian, hence an integral
endomorphism after translation. Its two holomorphic pullbacks follow
by implicit differentiation and trace, as in Section~\ref{eightproof}.
Expressing the resulting differentials in the basis
\((\eta_-,\eta_+)\) is linear algebra over \(\qq\).

This enumeration reaches every endomorphism. Indeed, compose the
Abel map with an endomorphism and translate the resulting curve by an
algebraic point so the generic image lies in the open chart of distinct
finite points with distinct abscissae and nonzero ordinates. Such
a translate exists by placing one image point in that nonempty open
set. The degree-two Abel map from the symmetric square is birational
because a generic effective divisor \(D\) of degree two has
\(h^0(D)=1\) by Riemann--Roch, with the sole exceptional class the
canonical one. The inverse on the open chart gives \(S,P^\ast\) and
linear interpolation gives \(H_1,H_0\). Their coefficients are
rational functions on the source by symmetry. All data are algebraic by
Section~\ref{descent}. Translation has no effect on the induced homomorphism.

For every successful record, the actual homology matrix is recoverable
with certified intervals. Stack the real and imaginary parts of
\(\Omega\) into a real \(4\times4\) matrix. Its determinant is nonzero
by \eqref{period}. Do the same for the holomorphic pullbacks and solve
the real system. Each Gauss series has positive coefficients bounded
by one, so at an argument \(x\in(0,1)\) the tail after \(k\) terms
is at most \(x^k/(1-x)\). Refining algebraic intervals and increasing
\(k\) isolates unique integers in all entries, because the endomorphism
is already known to be integral. Stop when the matrix is \(Q_0T_r\).
Existence follows from Theorem~\ref{infinite} and Section~\ref{ordersproof},
and Section~\ref{algebra} forces the unique input \(t=t_r\).
This gives \(z_r,A,B\) exactly. For \(D\) in \eqref{secondaction},
enumerate algebraic coefficients and rational primitives until the
second-kind pullback differs from
\(\ii Q_0(C\xi_++D\eta_+)\) by the differential of the primitive,
with \(C=3r/A\). A trace of meromorphic forms of the second kind
has zero residues by the trace formula for residues.
Equality of these de Rham classes means exactness in the rational
second-kind model of the curve. A rational primitive exists over
\(\qq\) since for fixed poles and orders its determination is linear
algebra over \(\qq\). Thus the last search also terminates.

\subsection{Deciding whether the marked ring is full}
We give a termination argument for clarity. It uses Faltings's
endomorphism theorem \cite[Ch.~IV, \S2]{Milne}. More efficient
special-purpose methods appear in \cite{CM}. The procedure here is
separate from the small reduction tests used for explicit inputs.

For an algebraic curve parameter take a number field \(L\) containing
it and all coordinates of \(J_t[3]\). This is computable by algebraic
equations. In detail, each reduced class has a unique expression
\(D-d\infty\) with \(0\le d\le2\), \(D\) effective off infinity and
without a hyperelliptic pair. Existence follows by Riemann--Roch and
cancelling pairs. For uniqueness, pad with copies of infinity to degree
two. Two distinct equivalent representatives would be canonical and
hence pairs, leaving only the zero class under reduction. To compute
sums, test \(D_1+D_2+\iota D_3\sim (d_1+d_2+d_3)\infty\), where
\(\iota\) is the hyperelliptic involution. This is equivalent to
existence of a nonzero function in the span of \(u^i,u^jv\) with
\(2i,2j+5\le d_1+d_2+d_3\), respectively, vanishing on that divisor.
Indeed these functions have precisely the allowed poles at infinity,
and the required vanishing uses the entire degree. The test is algebraic
by Taylor expansion using \(u\) off ramification and \(v\) at ramification.
Consequently any finite torsion group, its addition table and the
Galois action on it can be found by solving finite polynomial systems
and taking a splitting field. Permutations of the ordered points give
only finitely many encodings of a reduced divisor.

All geometric endomorphisms are defined over \(L\).
The integral endomorphism group is free of finite rank as a subgroup of
\(M_4(\Z)\). Its Galois action factors through a finite group by taking
a common field of definition of a basis. The action over \(L\) is
trivial modulo three, since an endomorphism killing \(J_t[3]\)
factors through multiplication by three. This last assertion also follows
from the period lattice, as its matrix is divisible by three.
A finite-order integral matrix congruent to the identity modulo three
is the identity. For a nontrivial such matrix take a power of prime
order \(p\) and write it as \(I+3^aB\) with \(a\ge1\) and \(B\)
nonzero modulo three. The binomial expansion of its \(p\)-th power
minus the identity has valuation \(a\) for \(p\ne3\) and \(a+1\)
for \(p=3\), a contradiction.

At level \(k\), take the endomorphisms of \(J_t[3^k]\) commuting with
the finite Galois image over \(L\), and let \(W_k\) be their restrictions
to \(J_t[3]\). These are computable decreasing subspaces of
\(\End_{\mathbb F_3}(J_t[3])\). The intersection consists precisely of
reductions of integral Tate-module endomorphisms commuting with Galois.
In fact an element in all \(W_k\) admits compatible lifts by the
infinite path lemma on the finitely branching tree of its lifts.
The integral commutant is saturated in the matrix lattice, since its
equations are linear with torsion-free target. Hence its reduction has
dimension equal to its rank, which by Faltings over the number field
\(L\) equals \(\dim_\Q E_t\).

Concurrently use the enumeration above to obtain a growing span of
integral endomorphisms on homology. Its rational dimension eventually
equals \(\dim_\Q E_t\). Thus the first equality with \(\dim W_k\)
is a stopping criterion, and it occurs after finitely many steps.
If desired, the integral ring is the intersection of this rational span
with \(M_4(\Z)\) by the period-lattice criterion. For our rational
product the final dimension is either four or eight. The larger value
is precisely the CM exception by the classification of
Section~\ref{algebra}. This proves Theorem~\ref{decision}.

\subsection{A lattice that also sees the split case}\label{sec:polar}
For an algebraic parameter in the real arc take the integral lattice
\[
 \mathcal L_t=\{Y\in\End_{\C}(J_t):YV=-VY,\quad Y^\dagger=Y\},
 \qquad q(Y)=\tfrac14\operatorname{Tr}_{H_1}(Y^2).
\]
Here $\dagger$ is the adjoint for the principal polarization from
Section~\ref{units}. We prove $Y^2=q(Y)I$ with $q$ positive definite.
This makes the lattice invariant under algebraic conjugation of
the parameter. In fact $V$ acts on the two algebraic differentials
by $\sqrt5,-\sqrt5$. A field embedding therefore carries $V$ to
$V$ or $-V$, since tangent action is faithful in characteristic zero.
The canonical polarization is preserved under base change.
The isomorphism changing $t$ to $-t$ is diagonal on the same two
differentials and preserves the polarization too. A scalar integral
square has integer coefficient. Thus the form is preserved without
identifying Betti lattices by a field embedding.

\begin{lemma}\label{polar}
In the sign decomposition of Proposition~\ref{components},
$\mathcal L_t$ is the orthogonal direct sum of at most two integral
lines. The $(-,-)$ line occurs exactly for rational $m=P_0/Q_0$
and has primitive norm $P_0Q_0$. The $(-,+)$ line occurs exactly
for $\rho\in K$, $\rho^\sigma=\rho^{-1}$, and has primitive norm
$\Nm_{K/\Q}(\lambda)$, where $\lambda\in\OK$ is the unique totally
positive primitive element with $\lambda^\sigma=\rho\lambda$.
Here primitive means indivisible by any rational integer greater than
one in $\OK$.
\end{lemma}
\begin{proof}
The two pieces are the off-diagonal and diagonal blocks in the
original integral basis. Cutting away either piece preserves
integrality, even at 2. Adjoint preserves both pieces by the shape
of $\mathcal J$. The first is $j_r\OK$ before imposing adjoint,
so its self-adjoint part is $\Z j_r$, since $(j_r k)^\dagger=j_r k^\sigma$.

Identify the two integral planes with $\OK$ by
$x=x_1-\varphi x_2$, $y=\varphi y_1-y_2$.
In the $P,Q$ bases the corresponding columns are
$(x,\varphi x^\sigma)^{\mathsf T}$ and
$(y,-\varphi y^\sigma)^{\mathsf T}$. Their intersection is
$\operatorname{Tr}_{K/\Q}(u xy)$ for $u=\varphi^{-2}/\sqrt5$.
Indeed the traces of $u,u\varphi,u\varphi^2$ are $-1,1,0$,
giving $B_\star$. The $(-,+)$ matrices from
Proposition~\ref{components} act by
\[
 (x,y)\longmapsto(l x^\sigma,-\rho l y^\sigma).
\]
They are integral exactly when $l,\rho l\in\OK$. Self-adjointness is
$(u l)^\sigma=-u\rho l$, by nondegeneracy of the trace, or
$l=\varphi^2\lambda$ with $\lambda^\sigma=\rho\lambda$.
There is a totally positive solution $1+\rho^{-1}$, and the quotient
of two nonzero solutions belongs to $\Q$. Integrality requires just
$\lambda\in\OK$, since $\rho\lambda=\lambda^\sigma$. Clearing denominators
and removing the common divisor of the two integer coordinates gives
the unique positive primitive generator. Squaring gives
$\Nm_{K/\Q}(\lambda)$ on both planes.

The anticommutator of the two generators has signs $(+,-)$ and
is self-adjoint. Such a map is zero. Indeed it is diagonal in the
two holomorphic eigenlines, since it commutes with $K$. Its entries
are purely imaginary by the second sign, since the forms are real
over the real model. Self-adjointness for the positive Hermitian
form of a polarization gives real eigenvalues. Thus the two squares
add and the lines are orthogonal.
\end{proof}

\begin{lemma}\label{windows}
For $n>1$ there are exactly $a(n)$ parameters on the arc
having a primitive $(-,-)$ line of norm $n$, and exactly
$b(n)$ having a primitive $(-,+)$ line of norm $n$. Neither
line can have norm one.
\end{lemma}
\begin{proof}
Allocate each prime power to one of $P_0,Q_0$ and retain $P_0>Q_0$.
Lemma~\ref{mono} gives each parameter once.
For the other sign count primitive, totally positive
generators $\lambda$ of norm $n$ in the strict window
$1<\lambda^\sigma/\lambda<\varphi^2$.
The ring $\OK$ is norm Euclidean. Rounding the two coordinates
in $1,\varphi$ gives an error $a+b\varphi$ of absolute norm
$|a^2+ab-b^2|\le3/4$ after division by the divisor. Consequently
every ideal is principal. Its generator can be made totally positive
using $-1$ and $\varphi$ of norm $-1$. Totally positive units are
exactly the powers of $\varphi^2$. Indeed a unit strictly between
$1$ and $\varphi^2$ would have integral trace strictly between $2$
and $3$. Scaling proves the claim.

Primitivity means no inert factor, at most the first power of the
ramified prime over $5$, and at most one of the two primes above each
split prime. These conditions say exactly that no rational prime
divides $\lambda$. If there are split primes, the
$2^{\omega(n_0)}$ possible ideals pair off under conjugation.
Choose a totally positive generator. Its ratio can
be moved uniquely into $[1,\varphi^4)$ by a positive unit.
Neither $1$ nor $\varphi^2$ can occur as a ratio, since either
would make the ideal invariant under conjugation. The conjugate ideal
has reduced ratio $\varphi^4$ divided by the first ratio, so exactly
one member of each pair contributes. Without a split prime
the only possibilities are $1,5$. For norm one the reduced
ratio is $1$, and for norm five the generator $\sqrt5/\varphi$ gives
$\varphi^2$. Both are excluded. The range and monotonicity of $\rho$
in Lemma~\ref{mono} and Theorem~\ref{A} complete the count.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{realconj}]
At a rational product the rank is one by the sign tests and
Theorem~\ref{noCM}, whose proof below uses only
Lemmas~\ref{polar} and~\ref{windows} from this subsection. The single line at a real conjugate can belong to
either sign, so summing the two counts gives the bound.

The decision procedure of Section~\ref{effective} computes the
integral line norms for the input by linear equations on matrices.
For the plus sign replace the stopping matrix $Q_0T_r$ in the
preceding enumeration by the explicit integral action
$(\varphi^2\lambda\,\sigma,-\varphi^2\lambda^\sigma\,\sigma)$
on the two planes. Its existence follows from Lemma~\ref{polar},
and the period equation forces the unique ratio
$\lambda^\sigma/\lambda$. Thus every candidate can be computed.
Test its algebraic argument against the minimal polynomial of $z_r$.

For perspective, the lattice argument also gives a conditional
rank-two bound before applying Theorem~\ref{noCM}. The unordered
pair of primitive norms $n,N$ would be intrinsic. Its lesser entry
is the minimum of the form and its product is the determinant
of the Gram matrix for $(q(X+Y)-q(X)-q(Y))/2$. Each assignment to
the two lines requires both tests simultaneously. Equal norms permit
just one assignment. Thus the resulting bound would be
$\min(a(n),b(N))+\mathbf 1_{n\ne N}\min(a(N),b(n))$.
\end{proof}

For example, at $n=4$ the algebra is split, but the prime 2 is inert,
so $b(4)=0$ and the only conjugate on the arc is $z_4$ itself.
The same conclusion holds for $9$ and $5$ by Theorem~\ref{morethm}.
By contrast $b(11)=1$, with generator $4-\varphi$ of norm $11$.
Its conjugate ratio belongs to the open window. This gives candidates
only. It does not assert that all candidates lie in one Galois orbit.

\subsection{Counting by the two primitive norms}\label{sectors}
A further consequence of the two sign tests is a counting law. Write
$N_-(X;u,v)$ for the number of distinct parameters $t$ with a
$(-,-)$ line of primitive norm at most $X$ and $u<m(t)<v$.
Define $N_+(X;u,v)$ using the $(-,+)$ line and $u<\rho(t)<v$.
Take $1\le u<v<\infty$, with $v\le\varphi^2$ for $N_+$.
\begin{theorem}\label{density}
For fixed endpoints, as $X\to\infty$,
\begin{align*}
 N_-(X;u,v)&=\frac{\log(v/u)}{2\zeta(2)}X+
             O_{u,v}(\sqrt X\log X),\\
 N_+(X;u,v)&=\frac{\log(v/u)}{2\sqrt5\,\zeta(2)}X+
             O_{u,v}(\sqrt X\log X).
\end{align*}
In particular the second family, counted over its full interval,
has $\log\rho$ uniformly distributed on $(0,2\log\varphi)$ in the
limit. Both formulas persist on discarding all CM parameters.
\end{theorem}
\begin{proof}
Use respectively the lattices $(Q_0,P_0)\in\Z^2$ and
$(\lambda,\lambda^\sigma)$ for $\lambda\in\OK$. Their covolumes are
$1,\sqrt5$ by the two bases. Lemma~\ref{windows} and its proof
identify the desired parameters bijectively with primitive lattice
points in
\[
 x,y>0,\qquad xy\le X,\qquad u<y/x<v .
\]
With $x=\sqrt n\,e^{-w},\ y=\sqrt n\,e^w$, the absolute Jacobian is
one in $(n,w)$, so the area is $X\log(v/u)/2$. This is a dilation
by $\sqrt X$ of a bounded region with piecewise smooth boundary.
For either lattice the total point count is area divided by covolume
up to $O_{u,v}(\sqrt X+1)$. To see this, tile by fundamental cells.
Cells meeting the boundary lie within a fixed distance of arcs of
total length $O_{u,v}(\sqrt X)$, a strip of the stated area by covering
the arcs by a bounded number of disks per unit length.

A common integer divisor $j$ of the two lattice coordinates replaces
$X$ by $X/j^2$. In both lattices the positive product is integral,
so $j\le\sqrt X$. Use M\"obius inversion over these divisors.
The error sums to $O_{u,v}(\sqrt X\log X)$ and extending
$\sum\mu(j)/j^2$ to $1/\zeta(2)$ costs $O(\sqrt X)$ after multiplying
by $X$. This proves both formulas. Divide the second by its value
on the full window to get the distribution statement. Finally
Lemma~\ref{cmfinite} changes either count by at most a constant.
\end{proof}

A simple check uses $\lambda=a-k\varphi$ with $a,k\in\Z$. The strict
window and total positivity are equivalent to $k>0,\ a>3k$, since
$\varphi^2\lambda-\lambda^\sigma=(a-3k)\varphi$.
Thus $n=a^2-ak-k^2>5k^2$. The program \texttt{polar.py} counts
coprime pairs up to norm $100000$, finding $13089$ points and the
predicted count at every norm. It also checks 260 integral matrices
through norm 2000, including their adjoints, squares and
anticommutators with a rational-product matrix. These tests concern
the lattice identities and do not require finding period values.

\subsection{A conditional algorithm for all CM points on the arc}\label{sec:global}

The effective listing result in the preprint \cite{Jaswal} would
give a global version of the preceding decision. We isolate that
input, including the analytic result used in its Theorem 1.5.
The unconditional arguments above do not require either result.

\begin{proposition}\label{prop:globalCM}
Assume the listing theorem of \cite[Theorem 1.5]{Jaswal} with its
stated inputs. There is a terminating algorithm to list all
\(t\in(0,1)\) with \(J_t\) of CM type, and to compute their full
endomorphism rings.
\end{proposition}

\begin{proof}
\emph{Obtaining the moduli space.}
Use the Mumford marking of type \(\Upsilon=(8,8)\)
in \cite[\S11.1]{Jaswal}. Its theta coordinates lie in
\(\mathbb P^{63}\), indexed by \((\Z/8\Z)^2\). The marked
moduli space \(M_\Upsilon\) has a finite surjective forgetful map
to \(\mathcal A_2\), and the universal fibre \(A_b\) over \(b\)
is embedded by a line bundle of numerical class \(8\Theta_b\)
for the principal polarization \(\Theta_b\).

The projective theta equations include a locus outside the required
open moduli space. Lemma 11.3 of \cite{Jaswal} computes that open
and its universal family once one closed irreducible subvariety in
the open is known by equations for its projective closure. A single
marked point suffices. Here are details to obtain one without knowing
the curve in the moduli space. Take the product of two copies of the
elliptic curve \(E:y^2=x^3-x\) with origin \(O\) and use the exterior
product of the two bundles \(\mathcal O_E(8O)\). This bundle is totally
symmetric and induces eight times the product principal polarization.
A basis on each factor consists of \(1,x,x^2,x^3,x^4,y,xy,x^2y\).

Compute the \(8\)-torsion by the group law. For a torsion translation
by \(P\) on a factor, a lift on sections is
\(f(Q)\mapsto g_P(Q)f(Q+P)\), where
\(\operatorname{div}(g_P)=8[-P]-8[O]\). Such a function exists by
the elliptic divisor criterion and is found in the given basis by
linear vanishing conditions, with \(g_O=1\). Tensor products supply
lifts on the product. All lifts for a fixed translation differ by a
scalar. Enumerate identifications of the torsion group with
\(D\oplus D^\vee\), where \(D=(\Z/8\Z)^2\) and
\(D^\vee=\operatorname{Hom}(D,\mu_8)\). In the model on functions
on \(D\) use translations, multiplication by characters and the
involution \(h(a)\mapsto h(-a)\). Impose on the chosen lifts the
multiplication table of these model operators, including its central
scalars, and the action of inversion by conjugation. Require an
invertible change of basis intertwining the lifts and model operators.
These are polynomial tests over \(\qq\) with nonvanishing conditions.
A symmetric theta structure exists by the level description in
\cite[\S11.1]{Jaswal}. Its operators realize these tests since a lift
of a fixed translation is unique up to scalar, and the theta basis
intertwines the actions. Conversely the tests give a symmetric theta
structure by adjoining the central scalars. Evaluating the resulting
basis at the origin in a common trivialization gives a marked point.
Thus the auxiliary invocation of Lemma 11.3 does not require the
unknown image as input.

\emph{Recognizing the polarized Jacobian.}
For \(t^2\ne1\) impose the existence of a closed embedding
\(C_t\hookrightarrow A_b\) of projective degree \(16\). A polarized
Jacobian admits one by the Abel embedding, whose image represents the
theta class in genus two. Conversely let \(D_t\) be the image.
Adjunction and the degree give
\[
 D_t^2=2,\qquad \Theta_b D_t=2,\qquad \Theta_b^2=2 .
\]
By the Hodge index theorem \(D_t-\Theta_b\) is numerically trivial.
After translation the map induces a homomorphism \(J_t\to A_b\).
Its image cannot be an elliptic curve, since the embedded curve of
genus two would equal that curve. Thus it is an isogeny. A nonzero
kernel point would translate the Abel curve to a disjoint curve,
by injectivity on \(C_t\). Their intersection number is two, a
contradiction. In characteristic zero the isogeny is therefore an
isomorphism. The numerical class calculation identifies its principal
polarization, since numerical equivalence of line bundles on an
abelian variety gives the same polarization homomorphism.

\emph{Writing the incidence by finite equations.}
Allow a variable projective coordinate change and transform the
equations of the fibre accordingly. A general first hyperplane
pulls back to sixteen distinct finite unramified points
\(P_j=(u_j,v_j)\) with distinct abscissae. Indeed hyperplanes
containing the images of a given pair of distinct conjugate points
under the hyperelliptic involution have codimension two and the pairs
vary in dimension one. Avoid also tangencies and the finitely many
excluded points. Put \(q(u)=\prod_{j=1}^{16}(u-u_j)\).
The other 63 coordinates divided by the first are of the form
\[
  \frac{A_i(u)+vB_i(u)}{q(u)},\qquad
   \deg A_i\le16,\qquad \deg B_i\le13 .
\]
In fact multiplication by \(q\) cancels all finite poles and allows
a pole of order at most 32 at infinity. The pole orders of \(u,v\)
there are two and five, which gives these bounds.

Impose that each numerator vanish at \((u_j,-v_j)\) and that for
each \(P_j\) some numerator is nonzero at \(P_j\). Thus the
displayed functions together with \(1\), viewed as sections with
pole divisor bounded by \(\sum P_j\), have no common zero and
define a morphism of degree 16 with respect to \(\mathcal O(1)\).
Require the fibre equations, separation of all distinct points
and a nonzero tangent map everywhere. These are finite first-order
conditions over algebraically closed fields. At \(P_j\) multiply all
coordinates by \(u-u_j\), and at its conjugate use division by the
simple zero via expansion to order two. At other finite points use
\(u-u(P)\) off ramification and \(v\) at ramification. At infinity
write \(w=1/u,\ h=v/u^3\), so
\(h^2=w-5w^3+5w^5-2tw^6\) and \(h\) is a uniformizer.
Multiplying numerator and denominator by \(w^{16}\) gives regular
expressions there with unit denominator. These charts compute the
values and first derivatives by polynomial tests. Separation of
points and tangent vectors is the closed-embedding criterion for
a base-point-free linear system on a smooth projective curve.
Elimination therefore computes exactly the constructible incidence
of pairs \((t,b)\) in the parameter line and the marked moduli space.

\emph{Listing and filtering.}
Project onto the marked space and compute the geometric irreducible
components of the projective closure by elimination and decomposition
over number fields. Intersecting back with \(M_\Upsilon\) gives the
relative closure. Its dimension is one by finiteness of the level map
and nonconstancy in Lemma~\ref{cmfinite}. Each curve component maps
onto the original image closure in \(\mathcal A_2\), since a finite
map preserves dimension and closedness. A special component would
have special image under the change of level, contrary to that lemma.
Thus \cite[Theorem 1.5 and Algorithm 11.13]{Jaswal} lists the special
points of each such curve from the computed projective equations.
Any isolated components may simply be retained as candidates.
Pull back the finite list by the \emph{original} incidence, discarding
boundary points and repetitions. The fibres are finite by
Lemma~\ref{cmfinite}. Real root isolation selects \(0<t<1\).

For each candidate compute the rational endomorphism space by the
preceding procedure. In the sign classification of
Section~\ref{algebra}, CM occurs exactly when the \((+,-)\) space
is nonzero. The exclusion in Section~\ref{sec:rigidCM} leaves only the
quartic case. All tests after
the listing use algebraic data and terminating searches.
\end{proof}

This reduction supplies no numerical height bound here. We have
not run the global listing algorithm. The individual computations
and the finiteness statement remain independent of the conditional
listing step.

\section{CM on the real arc and exclusion at rational products}\label{sec:rigidCM}

We prove Theorem~\ref{noCM}. We use CM reciprocity only for an
imprimitive type whose reflex field is imaginary quadratic. The
separation near the cusp uses an explicit measure for two logarithms
with algebraic coefficients and a finite interval certificate.

\subsection{The two integral planes and a central order}
Suppose that $m=P/Q>1$ in lowest terms and $J_t$ is CM. Throughout
this section $P,Q$ denote positive integers, independently of the
period matrices in \eqref{period}. Put $n=PQ$. An algebra of dimension
four of quaternion type has no commutative semisimple subalgebra
of dimension four. Thus all four signs occur. By
Lemma~\ref{polar} there is a primitive totally positive $\lambda\in\OK$
with $\rho=\lambda^\sigma/\lambda$. Set
\[
 N=\lambda\lambda^\sigma,\quad h=(5,N),\quad
 \gamma=\sqrt{P/(QN)},\qquad (g_-,g_+)=\gamma(\lambda,\lambda^\sigma).
\]
In particular $N$ has at least one split prime divisor. The only
possible nonsplit prime divisor is $5$, and $5^2\nmid N$, by Lemma~\ref{windows}.
Use the two integral planes in Lemma~\ref{polar}. After scaling the
second complex coordinate by $1/\varphi$ and dividing the two rows
by their respective real periods, our lattice has the form
\begin{equation}\label{cmplanes}
 (x+\ii g_-y,\ x^\sigma-\ii g_+ y^\sigma),
 \qquad x,y\in\OK.
\end{equation}
Its alternating form pairs $x$ and $y$ by
$\operatorname{Tr}_{K/\Q}(u xy)$, $u=\varphi^{-2}/\sqrt5$.
Complex conjugation is $(x,y)\mapsto(x,-y)$.

Let $D=5nN/h^2$ and $w=\ii\sqrt D$. In \eqref{cmplanes} scalar
multiplication by $w$ is given by
\begin{equation}\label{cmcentral}
 (x,y)\longmapsto (d y,c x),\qquad
 d=-P\sqrt5\,\lambda/h,\qquad c=Q\sqrt5\,\lambda^\sigma/h.
\end{equation}
Indeed $\gamma\lambda c=\sqrt D$ and $\sqrt D\,\gamma\lambda=-d$,
and taking $\sigma$ on the coefficients in $K$ gives the other two
identities with the opposite imaginary sign. The common factor at
$5$ has been cancelled. More precisely, $\sqrt5\,\lambda/h$ is
integral and primitive. This is immediate away from $5$ and follows
there from $v_{(\sqrt5)}(\lambda)=v_5(N)\in\{0,1\}$. The same holds
for $\lambda^\sigma$. Consequently $c,d$ are integral and no rational
prime divides both in $\OK$, since $P,Q$ are coprime.

Put $L=\Q(w)$. This is the centre of $E_t$ by the calculation
in Section~\ref{algebra}, since $w$ acts as a scalar. Its multiplier
order on the lattice is exactly
\[
 \mathcal R=L\cap\End_\C(J_t)=\Z[w],\qquad
 \operatorname{disc}\mathcal R=-4D.
\]
Indeed the diagonal blocks of $a+bw$ force $a\in\Z$, and integrality
of $bc,bd$ forces $b\in\Z$. The argument applies locally at every
prime, including $2$. It also shows that the compositum $M=KL$
acts with the two embeddings extending the chosen embedding of $L$.
This is a CM field of degree four. Its complex conjugation fixes $K$
and sends $w$ to $-w$, in agreement with Rosati.
The fractional lattice in $M$ is $\OK+(w/c)\OK$ because $w/c$
has images $\ii g_-$ and $-\ii g_+$ at the two embeddings. Thus
the two-plane calculation also specifies the common rational
$M$-space.

\subsection{Real conjugates from local changes of lattice}
Write $\Lambda$ for the lattice in \eqref{cmplanes}. We recall
precisely the consequence of the main theorem of complex multiplication
that we use \cite[Theorem 9.17]{MilneCM}. A finite idele $s$ of $L$
is a tuple of invertible local elements, integral units at almost
all primes. Choose a field automorphism $\tau$ fixing $L$ and
inducing the Artin action of $s$ on the abelian closure of $L$, with
the convention of that theorem. In complex coordinates compatible
with the $M$-action, the conjugate has lattice $s\Lambda$, meaning
the unique lattice with completions $s_\ell\Lambda_\ell$ at all
rational primes $\ell$. Its alternating form is a positive rational
multiple of the original form. Indeed the type is induced from $L$,
so its reflex field is $L$ and the reflex norm is the inclusion
of $L$ in $M$. For instance the determinant on the type, applied
to an element of $M$, is its norm to $L$, and the dual type has a
single embedding of $L$. The polarization factor is the cyclotomic
character divided by $s\bar s$, a positive rational number by
reciprocity. The $M$-action here corresponds to the transported
action on $J_{\tau t}$. The assertion uses fractional lattices,
without any maximal-order hypothesis on $\Lambda$.

In particular, relative to the displayed family, the identification
of the $K$-actions is linear if $\tau$ fixes $K$ and semilinear
via $\sigma$ otherwise. This follows on the differentials
$\eta_-,\eta_+$, which are defined by the equation of the curve,
since $U$ acts by $\varphi,\varphi^\sigma$. The action of $\tau$
on $K\subset\Q(\zeta_5)$ is read from the norm idele $s\bar s$.
Only its quadratic character matters, so inverting the Artin
convention does not change that character.

\begin{lemma}\label{cmreal}
Let $S$ be a finite set of rational primes. Use $s_\ell=w$ for
$\ell\in S$ and $1$ elsewhere. There is a conjugate with real
parameter $t'=|\tau t|\in(0,1)$, where a change of parameter sign
is allowed. If $P_S,Q_S$ are the parts of $P,Q$ supported on $S$,
then
\[
 m(t')=\max(R,R^{-1}),\qquad
 R=\frac{P}{Q}\frac{Q_S^2}{P_S^2}.
\]
\end{lemma}
\begin{proof}
In the coordinates \eqref{cmplanes} the new lattice has independent
planes $x\in\mathfrak a$, $y\in\mathfrak b$, where $\mathfrak a$ and
$\mathfrak b$ are the parts of $(d)$ and $(c)$ over $S$, respectively.
It is preserved by coordinatewise complex conjugation. This
antiholomorphic involution reverses the sign of the alternating
form, commutes with $K$, and acts trivially on the two-torsion
because its eigenspaces split integrally.

We justify why this particular real structure returns to the same
real arc. Transport it to $J_{\tau t}$. It comes from an
antiholomorphic map of the curve, up to sign on the Jacobian.
In genus two one can see this directly. The Abel image is a theta
divisor, and all effective representatives of the principal
polarization differ by translation, since the polarization identifies
the variety with its dual and every representative line bundle has
one section up to scalar. Applying this to the holomorphic isomorphism
from the conjugate polarized Jacobian gives an isomorphism of the
Abel curves after translation. On differences of points it induces
the given map. The possible sign is absorbed by the hyperelliptic
involution. See also \cite[\S13]{MilneJV}.

The map fixes each of the six Weierstrass points. Indeed the fifteen
unordered pairs give distinct nonzero two-torsion differences.
Equivalence of two distinct effective degree-two divisors would
force both into the hyperelliptic pencil by Riemann--Roch, which
does not contain a pair of distinct branch points. Thus the
permutation fixes every unordered pair, hence every point. The
involution preserves the two real-multiplication eigenlines on
differentials, so on their ratio $u$ on the curve it acts as
$u\mapsto b\bar u$ for a constant $b$. The five finite roots are
therefore on a line through zero. Their squares sum to $10$ by the
quintic equation. This forces the line to be real. Thus $\tau t$ is
real and lies strictly between $-1$ and $1$ by the critical values
of the quintic. It cannot be zero. The map on the $u$-line is usual
conjugation, so on the Jacobian it is conjugation up to sign. Changing
$\tau t$ to $t'$ if necessary by $(u,v)\mapsto(-u,\ii v)$ preserves
the eigenlines and again changes at most the sign of conjugation.

It follows that the integral real and imaginary planes of $J_{t'}$
go to the two planes of the new lattice, either in order or
interchanged. Each plane map is multiplication by a generator
of the corresponding ideal, possibly composed with $\sigma$,
because of the $K$-action. Write $A,B$ for generators of
$\mathfrak a,\mathfrak b$ in this identification and put $b_0=B/A$.
If the planes are in order, comparing ratios of imaginary to real
coordinates in \eqref{cmplanes} gives the two positive numbers
\[
       g_- |b_0|,\qquad g_+|b_0^\sigma|
\]
in that order in the linear case, and in reverse order in the
semilinear case. If the planes are exchanged one takes both reciprocals.
Indeed any complex-linear identification respecting the eigenlines
has only two row scalars, which cancel in these ratios. In each case
$b_0$ and $b_0^\sigma$ have the same sign. To see this, before taking
absolute values the two imaginary coordinates have opposite signs
in \eqref{cmplanes} on both sides. Permuting the embeddings or
inverting the ratios reverses both of the signed comparisons at once.
Finally $|\Nm_{K/\Q}(b_0)|=Q_S^2/P_S^2$ by \eqref{cmcentral},
since $(\lambda)$ and $(\lambda^\sigma)$ have the same norm over
each rational prime. The product is larger than one at $t'$, proving
the formula.
\end{proof}

\begin{proposition}\label{cmsupport}
The support of $n$ is exactly the set of split primes dividing $N$.
There is a conjugate on the real arc, up to parameter sign, with
$m=n$.
\end{proposition}
\begin{proof}
Suppose a split prime $\ell\mid N$ does not divide $n$ and use
$S=\{\ell\}$. Then $m(t')=m(t)$, whence $t'=t$ by strict
monotonicity. The planes have not interchanged since $R>1$.
The norm idele is supported at $\ell$, so its Artin action on
$K$ is trivial. Indeed local units act trivially there, and
$\ell$ splits. Thus the two ratios are in order. Their equality
with the original ones gives $|b_0|=1$, so $b_0=\pm1$.
This is impossible since $\mathfrak a,\mathfrak b$ are supported
on opposite primes over $\ell$ by primitivity.

Conversely, suppose $\ell\mid n$ does not belong to that split
support. The quotient $\mathfrak b/\mathfrak a$ for $S=\{\ell\}$
is generated by a rational number, also at $5$ since there is
only one prime above $5$. Thus $b_0$ is rational times a unit
with equal signs at the real embeddings. By Lemma~\ref{windows},
the new ratio $\rho(t')$ is $\rho(t)^{\pm1}\varphi^{4j}$ for some
integer $j$. Only the original $\rho(t)$ belongs to $(1,\varphi^2)$.
This forces $t'=t$ and $R=m$ or $1/m$. The first is impossible
since $\ell\mid n$. The second requires $n$ to be a power of
$\ell$, also impossible since at least one split prime of $N$
has already been shown to divide $n$. This proves the support
claim. Take $S$ to consist of the prime divisors of $Q$ to get
$R=PQ=n$.
\end{proof}

We may now start over at this last parameter. Its geometric algebra
still has dimension eight. We use $P=n,Q=1$ and recompute $\lambda,N$
there. In particular $n\ge11$ and every prime dividing $n$ is $1$
or $4$ modulo $5$. No equality of the two values of $\lambda$ is
needed.

\subsection{Two bounds on the orbit}
Write $b_t=[\Q(t):\Q]$ at the new parameter, and write
$\mathcal R=\Z+f\mathcal O_L$ for the central order. We obtain a
lower bound using only local units. This avoids the need for an
effective lower bound for imaginary quadratic class numbers.

\begin{lemma}\label{cmorbit}
One has
\[
  f^2\ge N/25,\qquad b_t\ge \frac{f}{24(\omega(n)+2)}.
\]
\end{lemma}
\begin{proof}
The field $L$ is generated by a square root of a negative integer
supported on $5n$, by Proposition~\ref{cmsupport}. Its absolute
discriminant is at most $20n$. Since
$f^2|\operatorname{disc}L|=4D$, the first bound follows.

Let $\widehat{\mathcal O}_L^\times$ denote the product of the
local unit groups. For $s$ in this group, the rational polarization
factor in the CM theorem is $1$ since it is a unit at every
finite prime. Choose one such idele from each coset modulo
$\widehat{\mathcal R}^{\,\times}$. At most twelve of the resulting
polarized objects with their $M$-actions can coincide with any
one of them. Indeed an $M$-linear isomorphism on the common
one-dimensional rational $M$-space is multiplication by some $a\in M^\times$.
Preservation of the form gives $a\bar a=1$ by the adjoint property.
Moreover $a$ is an algebraic unit. To see this, extend both lattices
by $\mathcal O_M$ at every prime. They become equal fractional
ideals locally because both ideles are units there. Hence $a$ has
valuation zero everywhere. All its conjugates have modulus one,
so it is a root of unity by Kronecker's theorem. A degree-four
field has at most twelve roots of unity, by the degree of a
cyclotomic polynomial. For each such $a$ there is at most one
coset taking the given lattice to $a$ times it. This follows from
the local multiplier calculation in \eqref{cmcentral}.
For a fixed value $\tau t$ there are at most two transported
$M$-actions. Indeed the scalar $w$ is fixed by $\tau$ and the
two eigenvalues of $U$ can only be kept or interchanged. The
tangent action is faithful. This proves
\[
 24b_t\ge [\widehat{\mathcal O}_L^\times:\widehat{\mathcal R}^{\,\times}]
 = f\prod_{\ell\mid f}\left(1-\frac{\chi_L(\ell)}{\ell}\right),
\]
where $\chi_L$ is the quadratic character of $L$. At
$\ell^a\Vert f$ the index is obtained by dividing the number of
units modulo $\ell^a\mathcal O_L$ by the number of scalar units
modulo $\ell^a$. These counts give respectively
$\ell^a(1-1/\ell),\ell^a(1+1/\ell),\ell^a$ for the index at
a split, inert or ramified prime.

For clarity, in bounding the prime support one may use the exact
factorization. Write $D=D_0 e^2$ with $D_0$ squarefree. Then $f=e$
or $2e$. At $5$ the valuation of $D$ is zero or one since
$5\nmid n$ and $h=(5,N)$. Thus every prime of $f$ divides $2n$.
There are at most $\omega(n)+1$ such primes. The $j$th smallest
prime in any list is at least $j+1$, so the product of
$1-1/\ell$ over this list is at least $1/(\omega(n)+2)$.
\end{proof}

\begin{lemma}\label{cmdeg}
One has $b_t\le 4(5n)^8$.
\end{lemma}
\begin{proof}
\emph{An elliptic curve of bounded degree.}
All primes of $n$ split, so Lemma~\ref{windows} gives a totally
positive $\xi\in\OK$ of norm $n$. By a power of $\varphi^2$
arrange $\varphi^{-1}\le \xi/\sqrt n\le\varphi$.
Set $j=j_n$, the integral marked exchange of square $n$.
The integral map $T=\xi+j$ has rank one on the tangent space.
Indeed its diagonal product is $n$ and its two off-diagonal entries
have product $n$. Its image is an elliptic curve $E$ with inclusion
$i:E\to J_t$. Write $T=i\pi$ with $\pi:J_t\to E$. Use the
principal polarization of $E$ for adjoints. Let
$i^\dagger i=[k]$ and $\pi\pi^\dagger=[k']$ for positive integers
$k,k'$. These endomorphisms of an elliptic curve are positive
self-adjoint, hence positive integral scalars. Thus the trace on
the tangent space gives
\[
 k\le kk'=\operatorname{tr}(T^\dagger T)
 =\xi^2+(\xi^\sigma)^2+2n\le5n.
\]
The cross terms have zero trace because they exchange the two
eigenlines. The integer $k$ is the degree of the restriction of the
theta divisor to $E$.

\emph{A polarized quotient.}
The kernel $E'$ of $i^\dagger$ is connected, since the dual of the
inclusion is surjective with connected kernel. Equivalently the
inclusion of integral lattices is primitive, so the dual map is
surjective on integral lattices. Therefore
$E\cap E'=E[k]$. Addition $E\times E'\to J_t$ has degree $k^2$.
The pulled-back polarization is diagonal since $i^\dagger$ vanishes
on $E'$. Its two elliptic degrees have product $k^2$ and the first
is $k$, so both equal $k$. Consequently the adjoint isogeny from
$J_t$ to $E\times E'$ pulls back the product polarization to $k$
times the given one. Its kernel is an isotropic subgroup of order
$k^2$ in $J_t[k]$. Indeed its composite with addition is $[k]$,
and the polarization identity gives trivial Weil pairing on the
kernel. These properties persist under every field conjugation.

\emph{A polynomial counting all such parameters.}
Let $H$ range over the isotropic subgroups of order $k^2$ in
$(\Z/k)^4$ with its standard symplectic form. Their number $b$
is at most $k^8$. To see this, lift a subgroup to an index-$k^2$ sublattice
of $\Z^4$. The number of index-$m$ sublattices is
$\sum_{a_1a_2a_3a_4=m}a_2 a_3^2 a_4^3$ by triangular Hermite
normal form. We derive the required upper bound at the end of the proof.

On a principally polarized surface take the product over all $H$
of the weight-ten Igusa form $\chi_{10}$ of the principally polarized
quotient by $H$. We identify differentials by pullback along each
quotient. The principal form on the larger lattice is $k$ times
the original one. Isotropy gives integrality, and index $k^2$
gives unimodularity. The factors are permuted by change of marking,
so their product is a holomorphic form of weight $10b$.
The zero locus of $\chi_{10}$ in the interior is precisely the
product locus \cite[Introduction]{CG}. Thus the product vanishes
at every conjugate of $t$. It is not identically zero in the family
since a generic member is simple, as its rational endomorphism
algebra is $K$.

Evaluate this product in the differential frame
$\eta_-\wedge\eta_+$ to obtain a single-valued holomorphic function
away from $1,-1$. At $t=1$ the first period block in \eqref{period}
has a nonsingular limit. To make the basis symplectic, change the
second block of cycles by $B_\star^{-1}$ on the right.
Write $\mathcal P,\mathcal Q$ for the matrices denoted $P,Q$
in \eqref{period}. Then
$\mathcal Q B_\star^{-1}=\diag(\varphi,\varphi^{-1})\mathcal P$.
Hence for $x=(1-t)/2$ the normalized period matrix is
\[
 \tau_0=\ii\mathcal P^{-1}\diag(\varphi g_-,\varphi^{-1}g_+)\mathcal P
       =-\frac{\ii\log x}{2\pi}I+O(1)
\]
by \eqref{analytic}. Its imaginary part tends to infinity
in a positive definite direction.
The same expansion holds in a slit neighborhood, with a bounded
angular term, which suffices for boundedness on a full punctured
disk by single-valuedness. Each quotient admits a symplectic basis
starting with the intersection of its lattice with the rational
span of these first two cycles. This is a primitive Lagrangian.
In this basis, if the first block changes by right multiplication
by $C\in\mathrm{GL}_2(\Q)$, the normalized period matrix changes
from $\tau_0$ to
$k^{-1}C^{-1}\tau_0(C^{\mathsf T})^{-1}$ plus a constant real
matrix by the pairing of the two blocks. Thus its theta constants
are bounded by their convergent Gaussian series. The first period
determinant is bounded away from zero. Since $\chi_{10}$ is a
constant times the square of the product of the ten even theta
constants, all factors are bounded in the indicated frame.
At $-1$ use the isomorphism reversing the parameter. Both
singularities are removable.

At infinity set $u=t^{1/5}U_0$, $v=t^{1/2}V_0$ after a finite
base change. The limiting curve is $V_0^2=U_0^5-2$, smooth.
The two forms scale by $t^{-1/10},t^{-3/10}$, respectively.
The product, as a section of the $10b$-th power of the determinant
of the Hodge bundle, therefore has coefficient $O(|t|^{4b})$
in the original frame. It is a polynomial of degree at most $4b$.
It has at least $b_t$ distinct roots, independently of the field
of its coefficients.

Finally the sublattice count divided by $m^3$ is multiplicative
and at $\ell^a$ bounded by
$\prod_{j=1}^3 (1-\ell^{-j})^{-1}$. For $\ell\ge3$ this is less
than $2$, hence less than $\ell^a$. For $\ell=2$ it is less than
$4$, enough for $a\ge2$. As $m=k^2$ this covers all prime powers
present. Thus $b\le m^4=k^8$, as required.
\end{proof}

Combining the last two lemmas gives the useful polynomial bound
\begin{equation}\label{boundN}
 N\le25\big(96(\omega(n)+2)(5n)^8\big)^2\le(5n)^{22}.
\end{equation}
Indeed $\omega(n)+2\le n$ for $n\ge11$ and $480n\le(5n)^3$.

\subsection{A cusp estimate with bounded algebraic degree}
Put $x=(1-t)/2$, $L_x=-\log x$, and use the two quantities
\[
 \delta=\varphi g_--\varphi^{-1}g_+,\qquad
 \delta_\infty=\frac{3\sqrt5\log\varphi}{\pi}.
\]
The special feature of the real conjugate with $m=n$ is that
\begin{equation}\label{cmdelta}
 \delta=\sqrt{n/N}\operatorname{Tr}_{K/\Q}(\varphi\lambda).
\end{equation}
This follows from $\varphi^\sigma=-1/\varphi$. In particular
$\delta^2$ is rational of denominator at most $N$.

\begin{lemma}\label{cmcusp}
At this parameter one has
\[
 1<\delta<\delta_\infty<2,\qquad
 0<\delta_\infty^2-\delta^2<100\exp(12-2\pi\sqrt n).
\]
\end{lemma}
\begin{proof}
For $a=a_-,a_+$ put
\[
 c_{a,j}=\frac{(a)_j(1-a)_j}{(j!)^2},\quad
 r_{a,j}=2\psi(j+1)-\psi(j+a)-\psi(j+1-a),\quad
 R_a(x)=\frac{\sum_{j\ge0}c_{a,j}r_{a,j}x^j}
 {\sum_{j\ge0}c_{a,j}x^j}.
\]
The logarithmic series of \eqref{analytic} gives
$g_a=(\sin(\pi a)/\pi)(L_x+R_a(x))$. We have
$0<c_{a,j}\le1$ and $0<r_{a,j}\le r_{a,0}<12$.
Indeed $\psi$ is increasing and
$r_{a,j+1}-r_{a,j}=2/(j+1)-1/(j+a)-1/(j+1-a)<0$.
For the upper bound use
\[
 r_{a,0}=\sum_{j\ge0}
 \left(\frac1{j+a}+\frac1{j+1-a}-\frac2{j+1}\right).
\]
The tail starting at $1$ is at most $2$ by telescoping, and
$1/a+1/(1-a)\le100/9$ for the two values.

Write $R_\pm=R_{a_\pm}(x)$. Then
\begin{equation}\label{cmfixed}
 4\pi^2 n=(L_x+R_-)(L_x+R_+),\qquad
 \delta=\frac{R_- - R_+}{2\pi}.
\end{equation}
In the limit $x\to0$ the second expression tends to $\delta_\infty$.
In fact Gauss's digamma formula \cite[5.4.19]{D} gives
\[
 r_{a_-,0}-r_{a_+,0}
 =2\sqrt5\,\log\frac{\sin(3\pi/10)\sin(4\pi/10)}
                       {\sin(\pi/10)\sin(2\pi/10)}
 =6\sqrt5\log\varphi .
\]
The Wronskian gives
$\delta'(t)=(F_-^{-2}-F_+^{-2})/(\pi z)>0$, since every
nonconstant coefficient of $F_+$ exceeds its counterpart in $F_-$.
At zero the difference is one. These facts give the strict inequalities.
By \eqref{cmfixed},
$x\le X_n=\exp(12-2\pi\sqrt n)<1/1000$ for $n\ge11$.
Each $R_a(x)$ differs from $r_{a,0}$ by at most $12x/(1-x)$,
by subtracting inside the numerator and bounding the denominator
below by one. This yields the asserted bound with room to spare.
\end{proof}

\begin{lemma}\label{cmlogbound}
A putative exception has $n<10^{60}$.
\end{lemma}
\begin{proof}
Use the nonzero logarithmic form
\[
 \Lambda_0=\log\varphi+\frac{\ii\delta}{3\sqrt5}\log(-1)
 =\frac{\pi}{3\sqrt5}(\delta_\infty-\delta),\qquad
 \log(-1)=\ii\pi.
\]
Here nonvanishing already follows from Lemma~\ref{cmcusp}.
We spell out the inputs to Waldschmidt's two-logarithm estimate
\cite[Theorem 1.1]{Wald}. The coefficient
$\beta=\ii\delta/(3\sqrt5)$ satisfies
$45N\beta^2+n\operatorname{Tr}_{K/\Q}(\varphi\lambda)^2=0$.
Thus its ordinary polynomial height is at most $45N$ by
$\delta^2<4$, and the compositum of its field with $K$ has degree
at most four. Take two logarithms, constant coefficient zero,
coefficients $1,\beta$, degree bound $4$, $A_0=A_1=e$, $A_2=e^4$,
$B=45N$, $E_1=e$. These majorize the heights and the exponentials
of the absolute logarithms, with
$E_1\le e\log A_i/|\log\alpha_i|$ for $\alpha_1=\varphi$,
$\alpha_2=-1$. The constant $C_1(2)$ there is at most $2^{59}$.
The estimate therefore gives
\[
 \log|\Lambda_0|>
 -2^{59}4^4\cdot4(\log(45N)+\log4+1)
 >-10^{21}(\log(45N)+3).
\]
On the other hand Lemma~\ref{cmcusp} gives
$\log|\Lambda_0|<17-2\pi\sqrt n$.
By \eqref{boundN} these are incompatible for $n\ge10^{60}$.
At $10^{60}$ one has
$10^{21}(\log45+22\log(5n)+3)+17<10^{25}<2\pi\sqrt n$,
and the left side divided by $\sqrt n$ is decreasing thereafter.
\end{proof}

\subsection{An interval certificate for the remaining range}
The following finite computation uses only the real hypergeometric
functions, independently of the identification of the endomorphisms.
For each integer $n>1$ let $\delta_n$ be the value of $\delta$ at
the unique parameter with product $n$.

\begin{lemma}[Computer-assisted separation]\label{cmcertificate}
For $11\le n\le10^{60}$ supported on primes congruent to $1$ or
$4$ modulo $5$, $\delta_n^2$ is not a rational number of denominator
at most $(5n)^{22}$.
\end{lemma}
\begin{proof}
We give the rational separation test, interval algorithm and finite
ranges. The complete verifier is \texttt{checks/cm\_exclusion.py},
using Arb \cite{Arb}. If an interval $I$ lies strictly between
$h_0/k_0$ and $h_1/k_1$ with positive denominators,
$|h_0k_1-h_1k_0|=1$ and $k_0+k_1>B$, then no rational in $I$ has
denominator at most $B$. In fact the numerator and denominator of
a reduced intermediate fraction are a positive integral combination
of these two column pairs by unimodularity. To find the endpoints,
take consecutive continued-fraction convergents of the exact dyadic
midpoint until the denominator sum first exceeds $B$. The computation
checks the determinant and the strict inequality
$(k_0I-h_0)(k_1I-h_1)<0$ by interval arithmetic. A failure of
this last test would stop the verification.

For each of the following three ranges $[a,b]$ a single test uses
$B=(5b)^{22}$ and the interval of radius $100X_a$ around
$\delta_\infty^2$ from Lemma~\ref{cmcusp}, enlarged by all rounding
errors. Thus these tests do not require a list of the indices.
\[
\begin{array}{rrrc}
 a&b&\text{working bits}&\text{strict separation}\\\hline
 13000&10^5&1400&\text{yes}\\
 10^5&10^7&1800&\text{yes}\\
 10^7&10^{60}&11000&\text{yes}
\end{array}
\]
For $11\le n<13000$ trial division leaves exactly $1092$ integers
with the specified prime support. Start with $0\le x\le X_n$.
Compute interval enclosures for the two $R_a$ and use \eqref{cmfixed}
to intersect the current interval for $x$ with the interval for
\[
 \exp\left(\frac{R_-+R_+}2-
   \sqrt{4\pi^2 n+\left(\frac{R_--R_+}2\right)^2}\right).
\]
The true $x$ belongs to every intersection since the positive
square root equals $L_x+(R_-+R_+)/2$. Thus no assertion about
a global contraction or the accuracy of an approximate root is
needed. The ratios are evaluated by retaining indices $0$ to
$k-1$, with $k$ the first positive integer for which the computed
upper bound for $X_n$ to the power $k$ is below $10^{-300}$.
The discarded tails of both polynomials are bounded by
$24X_n^k$ by the inequalities in Lemma~\ref{cmcusp}. The coefficients
are computed by the consecutive ratio for $c_{a,j}$ and the
difference for $r_{a,j}$ in that proof. The calculation uses
$1152$ bits and at most $120$ terms. After at most $46$
intersections in every case the enclosure of
$((R_- -R_+)/(2\pi))^2$ has more than $950$ bits of relative accuracy.
The same strict rational separation test succeeds for all $1092$
intervals with $B=(5n)^{22}$. The script tests these inequalities
directly, without deciding equality by rounding.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{noCM}]
Proposition~\ref{cmsupport} replaces a putative exception by a
real conjugate with $m=n$ and the indicated split support.
Lemmas~\ref{cmorbit} and~\ref{cmdeg} imply \eqref{boundN}.
Lemma~\ref{cmlogbound} now puts $n$ in the range of
Lemma~\ref{cmcertificate}. But \eqref{cmdelta} gives $\delta^2\in\Q$
of denominator at most $N$, a contradiction. Hence the
full sign group never occurs. The intersection formula in
Theorem~\ref{orders} gives the full ring at every rational product.
A subgroup of $\{+,-\}^2$ with two distinct nonidentity signs
would have all four. The remaining CM points of the arc have only
the identity and $(+,-)$ signs, hence a quartic CM field by
Section~\ref{algebra}. Such a field has no nontrivial idempotent
and the Jacobian is simple.
\end{proof}

\subsection{A denominator bound for every other CM fibre}\label{quartic}
We now consider the remaining sign \((+,-)\) on its own. This
part of the argument uses neither reciprocity nor the orbit bounds.

\paragraph{Coordinates adapted to the denominator.}
Write \(h\) for the least positive integer with \(hg_-^2\in\OK\).
Since \(\varphi\) is a unit and \(g_+^2=(g_-^2)^\sigma\), there are
integers \(k,j\) with
\[
 h\varphi^2g_-^2=(k+j\sqrt5)/2,\qquad
 h\varphi^{-2}g_+^2=(k-j\sqrt5)/2 .
\]
In particular \(k\equiv j\bmod2\) and
\(\gcd(h,j,(k-j)/2)=1\) by minimality in the integral basis
\(1,\varphi\). For an arbitrary parameter put
\[
 u=\varphi g_-,\quad w=\varphi^{-1}g_+,\quad
 y=(u-w)^2,\quad s=(u^2-w^2)/\sqrt5,\quad
 y_\infty=\delta_\infty^2 .
\]
The calculation of Lemma~\ref{cmcusp} applies to all real products
\(m>1\), replacing \(n\) by \(m\) in \eqref{cmfixed}.
It gives \(1<y<y_\infty<1.06\) and, for \(m\ge11\),
\[
 0<y_\infty-y<100\exp(12-2\pi\sqrt m).
\]
The numerical upper bound on \(y_\infty\) follows directly from
its formula, or the interval check below.
Both \(s\) and \(y\) increase strictly from one, since \(s>0\) and
\(5s^2=y(y+4m)\). At the parameter under consideration
\begin{equation}\label{eq:qtest}
\begin{gathered}
 s=j/h,\quad k/h=y+2m=\frac{y+5s^2/y}2,\\
 P(y)=h^2y^2-2hky+5j^2=0,\qquad
 k^2-5j^2=4h^2m^2 .
\end{gathered}
\end{equation}
Indeed these follow by taking the sum, difference and product of the
two conjugates. At the golden-ratio parameter the values are
\(h=1,\ k=10,\ j=2\), by Theorem~\ref{Golden}. Thus \(s=2\)
characterizes this parameter on the whole arc.

\paragraph{Large products.}
Assume \(m\ge400\) and \(h\le m\).
Then \(k<3hm\), \(5j^2<5h^2m\) and
\(\beta=\ii\sqrt y/(3\sqrt5)\) satisfies
\[
       2025h^2\beta^4+90hk\beta^2+5j^2=0 .
\]
Its polynomial height is at most \(10^6m^4\).
Indeed the leading coefficient of a primitive irreducible factor
divides \(2025h^2\). The roots of the displayed
polynomial have moduli \(\sqrt{y/45}\) or
\(\sqrt{(y+4m)/45}\), both less than \(\sqrt m\). Expanding a
factor bounds each coefficient by \(6\cdot2025h^2m^2\).
Use the same two logarithms as in Lemma~\ref{cmlogbound} with
degree bound eight and coefficient bound \(10^6m^4\). We obtain
\[
 -10^{22}(\log(10^6m^4)+4)
 <\log|\log\varphi+\beta\log(-1)|<17-2\pi\sqrt m .
\]
Here \(2^{59}8^4\cdot4<10^{22}\).
At \(10^{60}\) the absolute logarithmic bound plus \(17\)
is below \(10^{26}\). Dividing this positive bound by
\(\sqrt m\) gives a decreasing function thereafter. Hence
\(m<10^{60}\).

We give a short integer lattice certificate for this entire range.
For each of the following four intervals \([A,B]\) take
\(T=10^6 B^{10}\).
\[
 [400,10^3],\qquad [10^3,10^5],\qquad
 [10^5,10^{15}],\qquad [10^{15},10^{60}].
\]
Use the lattice with row basis
\[
 V=\begin{pmatrix}
 1&0&0&T\\0&1&0&r_1\\0&0&1&r_2
 \end{pmatrix},\qquad |r_i-Ty_\infty^i|<1.
\]
In each interval \(100T\exp(12-2\pi\sqrt A)<1\).
Consequently \(|r_1-Ty|<2\) and \(|r_2-Ty^2|<4\).
The vector \((5j^2,-2hk,h^2)V\) is nonzero and has Euclidean
length below \(100 B^3\). Indeed the first three entries have
absolute values at most \(5B^3,6B^3,B^2\). In the last entry
\(TP(y)=0\) leaves only the rounding and cusp errors, of total
size at most \(12B^3+4B^2\).

The program \texttt{checks/quartic.py} rules this out in all four
intervals. At \(2\operatorname{bitlength}(T)+120\) bits it checks
the strict bounds by intervals. Integer basis reduction supplies
a matrix \(U\) and the program checks \(|\det U|=1\) and
\(R=UV\) exactly. For \(D_i\) the leading principal minors of
\(RR^{\mathsf T}\) and \(D_0=1\), it verifies
\[
 D_i>(100B^3)^2 D_{i-1}\qquad(1\le i\le3).
\]
These ratios are the squared lengths of the orthogonalized rows.
Project a nonzero combination of the rows to the orthogonal complement
of those preceding its last nonzero coefficient. The projection is a
nonzero integer multiple of the corresponding orthogonalized row.
This contradicts the required length, independently of any quality
guarantee for the basis reduction.

\paragraph{Small products.}
If \(1<m<400,\ h\le400\), then \(1<s<19\) by the formula for
\(5s^2\). Test the \(1\,443\,200\) integer pairs
\(1\le h\le400,\ h<j<19h\), keeping the \(400\) occurrences of
\(s=2\) separate. We detail the entire exclusion of the other pairs.
Parametrize \(t=1-\exp(-v)\), \(v\ge0\). Enclose \(s,y\) at
\(v=i/128\), \(0\le i\le4096\), evaluating the Gauss functions at
\(x=\exp(-v)/2\) and \(1-x\) with interval arithmetic at \(240\)
bits. The hypergeometric parameters satisfy the exact relation
\(a+(1-a)=1\). At \(v=0\) take the two exact values one.
Round the intervals outwards to multiples of \(10^{-18}\).
For \(s=j/h\), choose the last grid point whose upper bound for
\(s\) is at most \(j/h\), and the first whose lower bound is at
least \(j/h\). If the latter is absent use \(y_\infty\) as upper
bound. By monotonicity this gives an enclosure \([l,r]\) for \(y\).

The expression \((Y+5s^2/Y)/2\) decreases on this range, since
\(Y\le1.06\) and \(s>1\). Thus it suffices to enumerate integers
\[
 \frac h2(r+5s^2/r)\le k\le \frac h2(l+5s^2/l).
\]
Use the parity and primitivity tests above and
\(k^2-5j^2>4h^2\). Exactly \(1930\) triples remain.
Each has a finite upper grid point. For each, bisect the interval
in \(v\), comparing \(s(v)\) with \(j/h\) by strict interval
inequalities. Update the corresponding endpoint for \(y\) by
monotonicity. By \eqref{eq:qtest} the required value of \(y\) is
\[
                    (k-\sqrt{k^2-5j^2})/h .
\]
In every case this lies strictly outside the enclosure after at
most thirteen bisections. These steps are implemented in the same
program. This leaves only \(s=2\), proving the denominator assertion
of Theorem~\ref{boundedCM}.

\subsection{A local restriction at five}
We prove the remaining assertion of Theorem~\ref{boundedCM}. In this
subsection write \(\alpha=g_-^2\), \(F=K(w)\) with \(w^2=-\alpha\),
and use \(w=\ii g_-\) in the first embedding. Theorem~\ref{noCM}
implies that \(m=\sqrt{\alpha\alpha^\sigma}\) is irrational.
In the complex coordinates of \eqref{cmplanes}, valid also for this
product, the lattice is \(\OK+w\OK\), with the second embedding
taking \(w\) to \(-\ii g_+=-mw/\alpha\). The following argument
works for fractional \(\alpha\).

\paragraph{Computing the reflex norm.}
Put \(M=\Q(m)\), \(\theta=w(1-m/\alpha)\). The normal closure
is \(F(m)\). A lift \(\gamma\) of the second embedding acts by
\(\sigma\) on \(K\), sends \(m\) to \(-m\) and \(w\) to
\(-mw/\alpha\). If \(M=K\) these prescriptions agree since \(m^2\)
is rational. Otherwise \(m\notin F\) since \(F\cap\R=K\), and
the prescriptions define a map by the two quadratic relations.
Its square is complex conjugation. The sum of the two images of
\(w\) in the type is \(\theta\), and
\(\theta^2=-\operatorname{Tr}_{K/\Q}(\alpha)+2m\).
Thus \(\Q(\theta)\) has degree four. It is the reflex field.
Indeed the stabilizer of the unordered type fixes \(\theta\).
In degree eight the map fixing \(m\), acting by \(\sigma\) on \(K\)
and sending \(w\) to \(-mw/\alpha\) interchanges the two
embeddings. In degree four there is nothing further to show.

The reflex embeddings are the restrictions of \(1,\gamma^{-1}\).
To see this, lift the type to the normal closure and invert its
elements. In degree eight the other two lifts differ on the right
by the map fixing \(F\) and negating \(m\). This map interchanges
\(\theta\) and \(\gamma^{-1}\theta=w(1+m/\alpha)\).
Consequently the reflex norm at a finite place, on \(u+v\theta\)
with \(u,v\) in the local algebra of \(M\), is
\[
 [u+vw(1-m/\alpha)]\,[u'+v'w(1+m/\alpha)],
\]
where the prime acts on \(M\) by \(m\mapsto-m\). Its product
with its complex conjugate is the absolute norm of the input.

\paragraph{The local argument.}
Set \(\mathfrak p=(\sqrt5)\) and
\(e=v_{\mathfrak p}(\alpha)\), with \(v_{\mathfrak p}(\sqrt5)=1\).
Suppose \(e\) even. The norm of a local unit reduces to a square in
\(\mathbb F_5^\times\) since \(\mathfrak p\) is ramified.
The norm of \(\sqrt5\) is \(-5\), so \(m^2\) is a square in
\(\Q_5^\times\) by Hensel's lemma. Thus \(M\) splits at five.
Choose a value \(m_0\) of \(m\) there. An idele trivial off five
and equal to \((a+b\theta,1)\) over the two factors at five
has reflex norm with local component
\[
 z=a+bw(1-m_0/\alpha),\qquad
 z\bar z=a^2+b^2(\operatorname{Tr}_{K/\Q}(\alpha)-2m_0).
\]
We use only choices with \(z\bar z\ne0\).
By \cite[Theorem 9.17]{MilneCM} the conjugate lattice is obtained by
multiplying at five by \(z\), with the polarization changed by
a positive rational scalar, as in Lemma~\ref{cmreal}.

First let \(e\ne0\) and use \(a=0,b=1\).
Here \(1-m_0/\alpha\ne0\), since \(\alpha=\alpha^\sigma\)
would give rational \(m\). Locally the real and imaginary planes
change by the ideals generated respectively by
\(-\alpha(1-m_0/\alpha)\) and \(1-m_0/\alpha\).
Their quotient, imaginary over real, has global generator
\(5^{-e/2}\). In particular the planes remain integrally split.
The real-structure proof in Lemma~\ref{cmreal} uses only this
splitting, the marked eigenlines and the polarization, and thus
returns a parameter on the arc. The ratio there must be
\(\rho^{\pm1}\varphi^{4l}\), \(l\in\Z\), since the remaining
factor in a generator of the quotient is a unit with equal signs.
The strict window \(1<\rho<\varphi^2\) forces the original value
of the ratio. Thus the parameter is unchanged. But its product
would be \(m5^{-e}\) or the reciprocal of this number. Equality
with \(m\) would require \(e=0\) or \(m^2=5^e\), both impossible.

Finally let \(e=0\). Choose the sign of \(m_0\) so that
\(m_0\equiv-\alpha\bmod\mathfrak p\).
Then \(d=\operatorname{Tr}_{K/\Q}(\alpha)-2m_0\)
reduces to \(4\alpha\ne0\). Choose \(a,b\in\Z_5\) such that
\(a^2+db^2\) is a nonsquare unit. Modulo five this is possible
by surjectivity of the norm of the quadratic field or split
quadratic algebra. Both \(z\) and \(\bar z/(z\bar z)\) preserve
the local lattice because \(\alpha\) is a unit. The lattice has
therefore not changed. But the norm idele acts nontrivially on
\(K\), the quadratic subfield of \(\Q(\zeta_5)\), by cyclotomic
reciprocity. The two embeddings are interchanged. Returning again
to the real arc, the planes cannot be interchanged because
\(m>1\) would be replaced by \(1/m\). Now the ratio would be
\(\rho^{-1}\varphi^{4l}\), outside the strict window for every
integer \(l\). This final contradiction proves oddness.
Since \(v_5(m^2)=e\), five ramifies in \(M\).

\subsection{Rigidity of independent local changes}
Keep \(\alpha,F,M\) from the preceding proof. Call \(p\) active
if some valuation of \(\alpha\) above it is nonzero.
\begin{proposition}\label{twistCM}
At most one rational prime \(p\) split in \(K\) satisfies at least
one of the following conditions.
\begin{enumerate}
\item It is active and splits in \(M\).
\item At one of its places \(\alpha\) has nonzero valuation and
is a square in \(\Q_p\).
\end{enumerate}
In the first case the two valuations have distinct absolute values.
If both are nonzero, neither component is a square.
\end{proposition}
\begin{proof}
Write \(X=\log m,\ f(X)=\log\rho\), extended oddly to all real $X$ by reflection. It has values strictly between \(-2\log\varphi,2\log\varphi\), and \(f'\) is even and strictly decreasing on the positive axis. To prove the latter claim let \(H_a(x)={}_2F_1(a,1-a;1;x)\), \(x=(1-t)/2\), and put \(u_a=H'_a/H_a,\ R=H_{a_+}/H_{a_-},\ v=(\log R)'=u_{a_+}-u_{a_-}\). With \(A_a=a(1-a)\) the Gauss equation gives
\[
 x(1-x)v'=\Delta-Dv,\quad
 \Delta=A_+-A_->0,\quad D=1-2x+x(1-x)(u_{a_+}+u_{a_-}).
\]
Here \(D'=-2+A_++A_- -x(1-x)(u_{a_+}^2+u_{a_-}^2)<0\). At zero \(v=\Delta\) and \(2v'(0)=-D'(0)\Delta>0\). At any first zero of \(v'\) we would have \(x(1-x)v''=-D'v>0\), a contradiction. Thus \(v\) is strictly increasing. The Wronskian gives
\[
 W=\frac{(\log g_+)'}{(\log g_-)'}=
 \frac{\sin(\pi a_+)}{\sin(\pi a_-)}\frac{1}{R(x)R(1-x)},
 \qquad f'(X)=(W-1)/(W+1),
\]
using $t$-derivatives for the periods. Since \(v(x)<v(1-x)\) for \(x<1/2\), \(W\) decreases strictly as \(t\) increases. Indeed \(v(x)-v(1-x)\) is the logarithmic derivative of the product in the denominator with respect to \(x\). At zero the derivative with respect to \(X\) exists since \(dX/dt>0\) there.

A twist is here a reflex norm whose new planes remain independent and whose Artin action fixes \(K\). For a norm supported at a prime split in \(K\) this last condition is automatic. For the local changes below the quotient of the two plane ideals has totally positive generator \(b\), by norm Euclideanity and the signs of units. Write \(A=\log N_{K/\mathbb Q} b\) and \(C=\log(b^\sigma/b)\). The real-arc comparison in Lemma~\ref{cmreal}, allowing exchange of both planes, gives
\[
 f(X+A)\equiv f(X)+C\pmod{4\log\varphi}.
\]
The modulus comes from multiplying \(b\) by a totally positive unit. If \(X+A<0\) the planes are exchanged and the odd extension takes account of the inversion of both ratios. Equality \(X+A=0\) is excluded by irrationality of \(m\). Two twists on disjoint places (also at distinct places over the same split prime if the other local component is scalar) can be multiplied, giving additive shifts \(A,B\) and additive changes in $C$. Hence
\[
 f(X+A+B)-f(X+B)=f(X+A)-f(X).
\]
This equality initially holds modulo \(4\log\varphi\). Both differences have the same sign and each has absolute value below \(4\log\varphi\), so it holds exactly. For \(A\ne0\), the function \(|f(Y+A)-f(Y)|\) strictly decreases with \(|Y+A/2|\), by evenness and strict decrease of \(f'\). Thus \(B=0\) or \(m^2\exp(A+B)=1\). The latter is impossible since the shifts are supported off 5 whereas \(v_5(m^2)\) is odd.

It remains to construct the changes. If \(p\) splits in \(M\),
use the component \((\theta,1)\) of the previous proof at \(p\).
The quotient of the two plane ideals is locally
\((\alpha)^{-1}\) at both places. Writing \(e_1,e_2\) for their
valuations on \(\alpha\), the shift is
\(-(e_1+e_2)\log p\). If the sum vanishes, the product and hence
the parameter are unchanged. The planes are in order and comparison
of both ratios forces the quotient ideal to be trivial, contradicting
activity. If \(e_1=e_2\ne0\), a rational generator is available,
so the ratio window forces the same parameter again. This would
give the original product after multiplication by \(p^{-2e_1}\)
or inversion of the result, impossible since \(m\) is irrational.
Thus the absolute values are different.

If the two local values are \(a,c\) with \(a\) a square and
\(v_p(a)\ne0\), use \(u=\sqrt a-m/\sqrt a,\ v=1\) in the reflex
formula. The components are
\(2(a-c)w/\sqrt a\) and \(2(a-c)\), by multiplication.
They are invertible since \(\alpha\ne\alpha^\sigma\).
Only the first place changes the quotient, giving shift
\(-v_p(a)\log p\). Two such changes at opposite places are
independent, since the other component is scalar. If \(p\) splits
in \(M\), then \(ac=m^2\) is a local square and either both components
are squares or neither is. Two nonzero valuations in the square
case would therefore give two forbidden shifts. Finally changes
at different rational primes are independent by disjoint support.
This proves all assertions.
\end{proof}

\subsection{The odd part of the denominator is squarefree}\label{sec:shear}
We now use conjugates which need not be real. A large local
denominator permits a change in just the real part of the Siegel
period matrix. On this family the tangent to the theta divisor
at a distinguished point rules out a whole interval of such changes.

\begin{lemma}\label{shearbound}
In the planes of \eqref{cmplanes} use real basis \(1,\varphi\)
and imaginary basis \(\varphi,\varphi^2\) (the coefficients of \(w\)).
Write \(Y\) for the imaginary part of the resulting normalized
period matrix. Suppose \(X\) is real symmetric and the principally
polarized torus of period matrix \(X+\ii Y\) has a smooth symmetric
theta divisor through zero whose tangent there is the first
eigenline of \eqref{cmplanes}. Then
\[
                 \operatorname{dist}(X_{12},\Z)<1/10 .
\]
\end{lemma}
\begin{proof}
The two bases are dual for \(\operatorname{Tr}(u xy)\) by
Lemma~\ref{polar}. In the real basis the two coordinate rows are
\((1,\varphi),(1,-\varphi^{-1})\). Multiplication by the inverse of
this real period matrix gives
\[
 Y=\begin{pmatrix}D&d\\d&D+d\end{pmatrix},\qquad
 D=(g_-+g_+)/\sqrt5,\quad d=(\varphi g_--\varphi^{-1}g_+)/\sqrt5 .
\]
Thus \(D-2d=g_+-g_-\ge0\) and \(d\ge1/\sqrt5\) by the cusp
estimate in Section~\ref{quartic}. The specified tangent vector
in normalized coordinates is \(v=(\varphi^{-1},1)\), since the
second coordinate row annihilates it.

Recall why a theta series tests the assertion. The theta function
with zero characteristic defines the standard principal polarization.
Every divisor representing that polarization is a translate of this
divisor, uniquely so because the polarization is principal. Symmetry
forces a translation by a half-period. Translation of the defining
series, followed by completing the square, gives the series with
characteristic \((a,b)\), \(a,b\in\{0,1/2\}^2\), up to a nowhere
vanishing factor. Replacing the summation vector by its negative shows
that the parity is \((-1)^{4a^{\mathsf T}b}\). A smooth zero at
the origin requires odd parity. Hence \(a\ne0\) and vanishing of
the derivative along \(v\) gives
\[
 \sum_{\nu\in\Z^2+a}(v\cdot\nu)
 e^{\pi\ii(\nu^{\mathsf T}X\nu+2\nu^{\mathsf T}b)}
 e^{-\pi \nu^{\mathsf T}Y\nu}=0.
\]
Opposite vectors give the same term. Count one from each pair.

Write \(2a=(i,j)\) and \((|\nu_1|,|\nu_2|)=(A,B)
=(n+i/2,k+j/2)\) for nonnegative integers \(n,k\).
Divide by the largest Gaussian factor at \(n=k=0\).
The increase of the quadratic form above its minimum there is at least
\[
 (D-2d)(A^2+B^2-(i+j)/4)+d L,\qquad
 L=2A^2+3B^2-2AB-c,\quad
 c=\begin{cases}1/2&j=0,\\3/4&j=1.\end{cases}
\]
This follows by taking opposite signs on the two coordinates.
In all three cases \(L\ge n^2+k^2\). Indeed the differences are
\((n-k)^2+k(k-1)+2n\), \((n-k)(n-k-1)+k^2+2k\)
and \((n-k)^2+k^2+n+2k\), respectively for \(10,01,11\).

Since \(e^{-\pi/\sqrt5}<1/4\), the contribution in absolute
value for each \((n,k)\ne(0,0)\) is bounded by
\(\max(5A/4,2B)4^{-L}\). Here we summed the absolute values for
the two possible relative signs and used \(\varphi^{-1}<5/8\).
For clarity the sums of this bound over \(0\le n,k\le2\) with
\(n+k>0\) are, respectively, less than \(141/1000,317/1000,33/1000\).
These are just eight rational terms in each case. The remaining
shells contribute at most
\(\sum_{l\ge3}(2l+1)^2 4^{-l^2}<1/5000\), by grouping at
\(l=\max(n,k)\) and bounding the ratio by \(2/4^7\).
For \(10,01\) the leading absolute values are
\(\varphi^{-1}/2,1/2\), respectively, giving a contradiction.

For \(11\) the leading pair with opposite signs has absolute
value \((1-\varphi^{-1})/2>3/16\). The phase difference between
the two leading pairs is \(\pi X_{12}\) modulo \(\pi\), since
their quadratic forms in \(X\) differ by \(X_{12}\).
Project perpendicular to the term with equal signs. If the
distance in the statement is at least \(1/10\), the remaining
projection has absolute value at least
\((3/16)\sin(\pi/10)> 1/20\). The tail is smaller.
\end{proof}

\begin{theorem}\label{sheardenom}
At every CM point on the open arc, for every finite prime
\(\mathfrak q\) of \(K\), normalized by
\(v_{\mathfrak q}(\mathfrak q)=1\), we have
\[
 v_{\mathfrak q}(\alpha)\ \ge\
 \begin{cases}-1&\mathfrak q\nmid2,\\ -4&\mathfrak q\mid2,\end{cases}
 \qquad \alpha=g_-^2 .
\]
In particular \(h\) divides \(16\) times an odd squarefree integer.
\end{theorem}
\begin{proof}
Keep the notation of the reflex norm calculation above. We first
record a way to change the lattice at a single place. For a rational
prime \(p\) below \(\mathfrak q\) take \(T\in K\otimes\Q_p\),
zero in all factors other than \(\mathfrak q\). Assume
\(1\pm T^2\alpha\) are units and \(2T\) is integral. Put
\[
 Z=(1+Tw)^2(1+(T^\sigma)^2\alpha^\sigma).
\]
This is a reflex norm. In fact take in the local reflex algebra
\[
 U=1+TT^\sigma m,\qquad
 V=\frac{\alpha T-mT^\sigma}{\alpha-m},\qquad U+V\theta .
\]
The denominators are invertible since \(\alpha\ne\alpha^\sigma\).
Multiplying numerator and denominator of \(V\) by \(\alpha+m\)
gives
\[
 V=\frac{\alpha T-\alpha^\sigma T^\sigma+
             (T-T^\sigma)m}{\alpha-\alpha^\sigma},
\]
whose two coefficients belong to \(\Q_p\), also when \(M=K\).
In the reflex formula the first factor is
\((1+Tw)(1-T^\sigma mw/\alpha)\) and the other has the
opposite sign on \(m\). Their product is \(Z\), and
\(Z\bar Z=\Nm_{K/\Q}(1+T^2\alpha)^2\) is a rational local unit.
Thus the input is invertible. Use it only at \(p\), taking \(1\)
elsewhere. The multiplier idele is a unit everywhere and is a
square at \(p\), so the rational polarization factor is one and
its Artin action on \(K\subset\Q(\zeta_5)\) is trivial.

The final factor of \(Z\) is a unit of the local real order
and preserves the lattice. The other factor acts on the
coefficients \(x,y\) of \(x+wy\) by
\[
 \begin{pmatrix}1-T^2\alpha&-2T\alpha\\
                 2T&1-T^2\alpha\end{pmatrix}.
\]
Set \(B_0=-2T\alpha/(1-T^2\alpha)\). Subtract \(B_0\) times
the second row from the first. The result is integral invertible,
because the upper left entry is
\((1+T^2\alpha)^2/(1-T^2\alpha)\). Hence globally the new lattice is
\[
       \{x+(w+B)y:x,y\in\OK\},
\]
where \(B\in K\) has principal part \(B_0\) at \(\mathfrak q\)
and is integral everywhere else. Such a \(B\) exists by the
Chinese remainder theorem for fractional ideals. Adding a multiple
of \(y\) to \(x\) in this fashion preserves the alternating form.
The real part of the new normalized period matrix is
\((\operatorname{Tr}_{K/\Q}(u B y_i y_j))_{i,j}\) with
\(y_1=\varphi,y_2=\varphi^2\). In particular
\[
                    X_{12}=\operatorname{Tr}_{K/\Q}
                       (\varphi B/\sqrt5).
\]

By CM reciprocity this is a polarized conjugate. The action on
\(K\) fixes the ordering of the two eigenlines. The Abel curve
based at infinity on the conjugate curve is a smooth symmetric
theta divisor through zero. Its tangent is annihilated by
\(\eta_+=\dd u/v\), since this form has a double zero at infinity.
The differential \(\eta_-=u\eta_+\) is nonzero there.
This is precisely the first eigenline in Lemma~\ref{shearbound}.
We may therefore use its strict distance bound for every such \(B_0\).

Suppose \(v_{\mathfrak q}(\alpha)=-r<0\) and write
\(\alpha=\pi_{\mathfrak q}^{-r}a_0\) with \(a_0\) a unit and
\(\pi_{\mathfrak q}\) a local uniformizer.
For odd \(p\) and \(r\ge3\), take
\(T=\pi_{\mathfrak q}^{r-1}x\) at this place, with \(x\) integral.
Then \(T^2\alpha\) has positive valuation and
\(\pi_{\mathfrak q}B_0\equiv-2a_0 x\bmod\mathfrak q\).
For \(p=2\), which is inert, use instead \(T=2^{r-2}x\) when
\(r\ge5\), giving \(2B_0\equiv-a_0x\bmod2\).
Thus every class in \(\mathfrak q^{-1}/\OK\) occurs.
The trace map above on these classes is onto
\(p^{-1}\Z/\Z\). Indeed it is killed by \(p\), and if it were zero
then the fractional ideal \(\mathfrak q^{-1}\), closed under
multiplication by \(\OK\), would lie in the trace dual of
\((\varphi/\sqrt5)\OK\), namely \(\OK\). This is impossible.
One class has distance at least \(1/3\) from the integers, a
contradiction.

It remains to treat \(r=2\) at an odd prime. The valuation at
five is odd by Theorem~\ref{boundedCM}. Thus \(p\ne5\) and
we may use \(T=px,\ \alpha=p^{-2}a_0\). In the residue field
of order \(q\) the available values of \(pB_0\) include
\[
       \frac{-2a_0 x}{1-a_0 x^2},\qquad
                         1\pm a_0 x^2\ne0 .
\]
At most four inputs are excluded. Each nonzero value has at
most two preimages, and zero has just one. This gives at least
\((q-3)/2\) distinct classes. Each value of the trace modulo
one has \(q/p\) preimages among all classes. Fewer than or
equal to \(1+p/5\) of the \(p\) trace values have distance below
\(1/10\). For split \(p\) we have \(q=p\ge11\), and for inert
\(p\ge7\) we have \(q=p^2\). In both cases
\((q-3)/2>(1+p/5)q/p\), a contradiction.

For the last case \(p=3\) we use a separate observation valid
at every active inert prime. Such a prime cannot split in \(M\).
Indeed, if it did, the reflex input \((\theta,1)\) there would
have image \(w(1-m_0/\alpha)\) for a local value \(m_0\) of \(m\).
The quotient of the independent plane ideals is then generated
by \(p^{-e}\), \(e=v_{(p)}(\alpha)\ne0\). The real comparison of
Lemma~\ref{cmreal} and the strict ratio window force the same
parameter, whereas the product becomes \(mp^{-2e}\) or its
inverse. This would give \(e=0\) or \(m=p^e\), both impossible.
At \(3\) the residue of \(a_0\) in \(\mathbb F_9\) must therefore
be nonsquare. Otherwise the norm of \(a_0\) is a square unit by
Hensel's lemma and \(m^2=3^{-4}\Nm(a_0)\) splits \(M\) there.
As \(-1\) is a square in \(\mathbb F_9\), no inputs are excluded.
We get at least five classes, whereas just three classes map to
trace zero. This proves the last exclusion. Passing from prime
ideals to the rational denominator gives the assertion about \(h\).
\end{proof}

\begin{proposition}\label{twoVal}
The valuation of \(\alpha\) at the inert prime \(2\) lies between
\(-2\) and \(2\). Consequently \(4\) times the odd radical of
\(h\) is a multiple of \(h\).
\end{proposition}
\begin{proof}
Suppose \(e=v_{(2)}(\alpha)\) satisfies \(|e|\ge3\). In the
reflex norm \(Z\) of Theorem~\ref{sheardenom} choose
\(T=2^{-e-1}x\) if \(e<0\), and \(T=x/2\) if \(e>0\), where
\(x\in\OK\otimes\Z_2\). In both cases \(v_{(2)}(T^2\alpha)\ge1\).
The lattice is unchanged because \(2T\) and \(2T\alpha\) are
integral. The last factor of \(Z\) is \(1\) modulo \(2\).
In the coefficient planes modulo \(2\) we therefore obtain all
four maps of one of the following groups, respectively, as
\(x\) varies in the residue field:
\[
 (a,b)\longmapsto(a+c b,b),\qquad
 (a,b)\longmapsto(a,b+c a),\qquad c\in\mathbb F_4 .
\]

These maps must preserve a common five-element subset of the
nonzero two-torsion. Indeed the torsion diagram in
\cite[Theorem 9.17(b)]{MilneCM} identifies the conjugation action
in the two uniformizations with multiplication by \(Z\).
The polarized torus is unchanged and the order of the eigenlines
is fixed. The Abel curve based at infinity is the unique symmetric
theta divisor through zero tangent to the first eigenline. To
verify uniqueness, all such divisors are translates of the Abel
curve. Passing through zero makes the translate an Abel curve
based at a point \(P\). Its tangent is annihilated by \(\eta_+\)
only if \(P\) is the unique zero of this differential, namely
infinity. Thus the Abel curve of the conjugate, transported to
the same torus, is this very divisor. Its nonzero two-torsion
points are the five differences \([P-\infty]\) for finite
Weierstrass points \(P\), since \(2P\sim2\infty\) precisely at
ramification points of the hyperelliptic pencil.

Either displayed group has only three nonzero fixed vectors.
Every other orbit consists of four vectors in an affine line
over \(\mathbb F_4\). The five-element set must therefore contain
such an orbit. Its six unordered pair differences lie among the
three nonzero vectors of the corresponding line through zero.
This contradicts the distinctness of Weierstrass pair differences
proved in Lemma~\ref{cmreal}.
\end{proof}

\subsection{Classification for cyclic quartic CM fields}\label{sec:cycliccm}
\begin{theorem}\label{cycliccm}
On the open real arc the only fibre with cyclic quartic CM is
\[
                 t=\frac{11\sqrt6}{27},\qquad z=\frac1{243}.
\]
In particular any further CM fibre has normal closure with dihedral
group of order eight. For such a fibre there is an odd rational
prime split in \(K\) and ramified in \(M=\Q(m)\).
\end{theorem}
\begin{proof}
By Theorem~\ref{noCM}, \(m\) is irrational. The normal closure
calculation in the proof of Theorem~\ref{boundedCM} identifies
the cyclic case with \(M=K\). In fact the lift of \(\sigma\)
there has order four. If \(M\ne K\), the degree is eight and the
involution fixing \(F\) and negating \(m\) conjugates that lift
to its inverse.

Suppose \(M=K\). Every active rational prime split in \(K\)
then splits in \(M\). By Proposition~\ref{twistCM} there is at most
one such prime \(p\). We shall rule out even this one. Use at \(p\)
the change of lattice with reflex input \((\theta,1)\) as in
that proposition. Take the totally positive generator \(b\) of
the quotient of the plane ideals, having
\[
 v_{\mathfrak p_i}(b)=-e_i,\qquad
 e_i=v_{\mathfrak p_i}(\alpha)\quad(i=1,2)
\]
at the two primes above \(p\), and zero valuation elsewhere.
Then \(\alpha b\) is supported only at inert primes and at
\((\sqrt5)\), with odd valuation at the latter.
Every totally positive element with this property has the form
\(q\sqrt5\,\varphi^{2l+1}\) for \(q\in\Q^\times\), \(l\in\Z\).
Indeed remove the rational inert prime powers and the even part
of the ramified power. The remaining unit has opposite signs,
so it is up to sign an odd power of \(\varphi\).
Consequently
\[
       \log\frac{(\alpha b)^\sigma}{\alpha b}
                  \equiv 2\log\varphi\pmod{4\log\varphi}.
\]
Put \(X=\log m,\ A=\log\Nm_{K/\Q}(b)\) and use the odd function
\(f\) of Proposition~\ref{twistCM}. Since
\(\log(\alpha^\sigma/\alpha)=2f(X)\), the real comparison gives
\[
 f(X+A)\equiv 2\log\varphi-f(X)\pmod{4\log\varphi}.
\]
The right hand side is strictly between zero and \(2\log\varphi\),
so the strict range of \(f\) makes this an equality. In particular
\(X+A>0\). The two planes have therefore stayed in order. The
embeddings have also stayed in order, as \(p\) splits in \(K\).
At the new real point the squared first ratio is \(\alpha b^2\)
up to a unit, by Lemma~\ref{cmreal}. Its two valuations above
\(p\) are \(-e_1,-e_2\).
Apply Theorem~\ref{sheardenom} to both real points. We get
\(|e_i|\le1\). Since \(p\) splits in \(M\), \(m^2\) is a
local square and \(e_1+e_2\) is even. Hence
\(|e_1|=|e_2|\), contrary to Proposition~\ref{twistCM}.

Thus \(\alpha\) itself is supported only at inert primes and at
five. The same unit calculation, now with \(b=1\), shows
\(2\log\rho\equiv2\log\varphi\bmod 4\log\varphi\).
The strict window forces \(\rho=\varphi\). At the point of
Theorem~\ref{Golden}, \(\alpha=5-\sqrt5\),
\(\alpha^\sigma=5+\sqrt5\), so \(\rho=\varphi\) and
\(m^2=20\). Strict monotonicity identifies the parameter uniquely.

Finally, \(v_5(m^2)\) is odd and each inert prime of \(K\) has
even valuation in \(\Nm_{K/\Q}(\alpha)\). If no split prime
had odd valuation, the positive square class of \(m^2\) would
be \(5\), giving \(M=K\). Any other case therefore supplies
an odd split prime of odd valuation, ramified in \(M\).
\end{proof}

\subsection{A genus obstruction in the dihedral case}\label{sec:d4genus}
There is a further restriction involving the prime two and the
split primes at which \emph{both} valuations are nonzero.
For a finite prime of \(K\), call its valuation active if the
valuation of \(\alpha\) is nonzero. The letter \(F\) still denotes
\(K(w)\), \(w^2=-\alpha\), and \(\Lambda=\OK+w\OK\).

\begin{lemma}\label{d4transport}
Suppose \(F\) has dihedral normal closure of degree eight.
Write \(E\) for the alternating form on \(F\) of \eqref{cmplanes}
and \(E_\beta(x,y)=E(\beta x,y)\) for \(\beta\in K^\times\).
Let \(s\) be a finite idele of \(F\) and suppose
\[
                    \beta s\bar s=\chi\in\widehat{\Z}^{\,\times}.
\]
For a suitable CM type the polarized lattice
\((s\Lambda,E_\beta)\) occurs on a Galois conjugate of the
family. In these coordinates the map on two-torsion is given by
\(s\) from \(\frac12\Lambda/\Lambda\) to
\(\frac12s\Lambda/s\Lambda\).
The final automorphism has the same restriction to \(K\) as
the cyclotomic action of \(\chi\).
\end{lemma}
\begin{proof}
Choose an automorphism with cyclotomic character \(\chi\).
Identify the rational homology of its conjugate with \(F\), using
the transported action of the field. This is possible because the
space has rank one over \(F\). Under the Betti to Tate comparisons
the maps on all finite Tate modules are then multiplication by
an idele \(s_0\), since they respect that action. The conjugate
lattice is \(s_0\Lambda\). The transported alternating form is
\(E_{\beta_0}\) for some \(\beta_0\in K^\times\). Indeed the
ratio of the two forms commutes with \(F\) since both induce
complex conjugation by adjunction. It is self-adjoint and hence
belongs to \(K\). The Weil pairing gives
\(\beta_0s_0\bar s_0=\chi\).

The element \(\beta_0/\beta\) is a local norm from \(F/K\)
at every finite prime. Global reciprocity applied to this principal
element in the quadratic extension \(F/K\) makes its two real
signs equal: each negative place contributes the nontrivial
element, while all finite contributions are trivial.
We may arrange that both signs are positive. Indeed complex
conjugation on the normal closure generates the commutator subgroup
of its dihedral group. It thus fixes the intersection of that
closure with the cyclotomic field. There is an automorphism inducing
complex conjugation on the normal closure and the identity on
all roots of unity, by extension from the compositum. Composing
on the left with this automorphism if needed reverses both
embeddings of the CM type without changing \(\chi\). This reverses
both signs of \(\beta_0\): the positivity of a Riemann form in
each complex coordinate fixes its sign there, and coordinatewise
conjugation reverses it.

The Hasse norm theorem for the quadratic extension \(F/K\)
now gives \(d\in F^\times\) with
\(d\bar d=\beta_0/\beta\) \cite[Ch.~VIII, Theorem 3.1]{MilneCFT}.
Changing coordinates by \(d\) gives form \(E_\beta\) and idele
\(d s_0\). Thus \(r=s/(d s_0)\) has \(r\bar r=1\).
Write \(r=v/\bar v\) by local Hilbert 90, choosing units at almost
all places. At unramified field places a uniformizer of the local base field $K_{\mathfrak q}$
removes the common valuation, and at split places one may use
\((r_1,1)\). The composite of the type norm of the new type with
its reflex norm sends \(v\) to
\[
                    v^2\Nm_{F/\Q}(v)/(v\bar v)=r H,
                    \qquad H=\Nm_{F/\Q}(v).
\]
Indeed in the four embeddings the composite at the first one
uses that embedding twice and the two embeddings other than
itself and its conjugate once each. This calculation applies
to either choice of the two signs.

Apply CM reciprocity for this new type with that type-norm input
\cite[Theorem 9.17]{MilneCM}. The lattice becomes \(H s\Lambda\).
If \(h_0=\prod_p p^{v_p(H_p)}\), then this is \(h_0 s\Lambda\).
The additional polarization multiplier is \(h_0^{-2}\), since
it is positive rational and its valuations are those of \(H^{-2}\).
Dividing coordinates by \(h_0\) gives the required model and
the torsion map is now \((H/h_0)s\), which is \(s\) on two-torsion.
The additional cyclotomic multiplier is \((H/h_0)^2\), trivial
on the quadratic field \(K\).
\end{proof}

\begin{theorem}\label{d4obstruction}
At any CM fibre on the arc other than the golden-ratio fibre,
at least one of the following holds.
\begin{enumerate}
\item An odd prime \(p\equiv3\bmod4\) splits in \(K\) and
both primes of \(K\) above \(p\) are active.
\item \(|v_{(2)}(\alpha)|=2\) and \(2\) is inert in \(M\).
\end{enumerate}
\end{theorem}
\begin{proof}
By Theorem~\ref{cycliccm} we are in the dihedral case.
We show that failure of both conditions permits a conjugate with
the same period ratio but a different product.

\paragraph{The local test at two.}
Write \(K_2=K\otimes\Q_2\), \(\mathcal O=\OK\otimes\Z_2\),
\(e=v_{(2)}(\alpha)\), \(d=|e|\le2\).
Take \(u=w\) when \(e\ge0\) and \(u=w/\alpha\) otherwise.
Then \(u^2=-2^d a\) with \(a\in\mathcal O^\times\).
The units of \(\mathcal O[u]\) preserve \(\Lambda_2\), by direct
multiplication. In \(\Z_2^\times/\Z_2^{\times2}\), identified
with the four odd residues modulo eight, consider the subgroup
\(H_2\) generated by
\[
 \Nm_{K_2/\Q_2}(z\bar z)\quad(z\in\mathcal O[u]^\times),
 \qquad \Nm_{K_2/\Q_2}(a).
\]
We claim \(H_2\) is the full group if the second condition fails.

For \(d=0\), rescale \(u\) by a real local unit to write
\(a=1+2c\). This is possible since squaring permutes
\(\mathbb F_4\). For \(z=1+T(u-1)\) the relative norm is
\[
             1-2T+(1+a)T^2 .
\]
Replacing \(T\) by \(T+2X\) changes it modulo eight by \(-4X\).
Taking \(X\) of odd trace gives the class \(5\) in the subgroup
by division of the two absolute norms. If \(c\bmod2\) has
nonzero trace then \(\Nm(a)\equiv3\bmod4\). If \(c\equiv1\bmod2\),
take \(T\) of odd trace to get absolute norm \(3\bmod4\).
Together with \(5\) either value generates the full group.

The remaining possibility \(c\equiv0\bmod2\) is impossible.
For every residue \(T_0\in\mathbb F_4\) lift it to \(T\in\mathcal O\)
so that \(-T+(1+c)T^2\in\Z_2\). Indeed the reduction is
\(T_0^2-T_0\in\mathbb F_2\), so we can prescribe the target
\(0\) or \(1\) with that residue and use Hensel's lemma since
the derivative is a unit. Then \(z\bar z\in\Z_2^\times\).
Apply Lemma~\ref{d4transport} with \(\beta=1\), \(s_2=z\) and
\(s=1\) elsewhere. The lattice and polarization are unchanged,
as is the order of the eigenlines. On the lattice modulo two,
\(u-1\) is a nonzero square-zero operator over \(\mathbb F_4\),
since \(u\) is a unit multiple of \(w\) there. Hence the four
maps \(1+T_0(u-1)\) form the shear group excluded by the
five-point argument in Proposition~\ref{twoVal}.

For \(d=1\), take \(z=1+Tu\) with \(aT^2\) of odd trace.
Its absolute norm is \(3\bmod4\). If \(\Nm(a)\equiv1\bmod4\)
it must be \(5\bmod8\), since an active inert prime cannot split
in \(M\), as proved in Theorem~\ref{sheardenom}. Otherwise choose
a unit \(T\) with \(aT^2=1+2b\). Then \(\operatorname{Tr}(b)\)
is odd since \(\Nm(aT^2)\equiv3\bmod4\).
The absolute norm of \(1+Tu\) is now
\(\Nm(3+4b)\equiv5\bmod8\).
For \(d=2\), the absolute norm of \(1+Tu\) gives \(5\bmod8\)
when \(aT^2\) has odd trace. The class of \(\Nm(a)\) is neither
\(1\) nor \(5\), since these mean respectively split and unramified
quadratic at two. This proves the claim.

\paragraph{Choosing the plane changes.}
At each split prime use multiplication by \(w\) at both places.
At the ramified prime over five use the identity.
At each inert active prime choose either multiplication by \(w\)
or the identity, and at inactive inert primes use the identity.
Denote these preliminary factors by \(s^{(0)}\), which are units
at almost every place. Write \(e_p=v_{(p)}(\alpha)\) at inert
primes, \(e_5=v_{(\sqrt5)}(\alpha)\), and set
\[
 \beta=\frac{\sqrt5}{\alpha}\,
             5^{(e_5-1)/2}
             \prod_{\substack{p\ \mathrm{inert\ in}\ K\\
                              s^{(0)}_p=1}}p^{e_p}.
\]
Only nonzero exponents enter the product. This is a generator of
the quotient of the new imaginary and real plane ideals.
Indeed at a place changed by \(w\) their quotient is
\((\alpha)^{-1}\), and elsewhere it is trivial. In particular
\(\beta s^{(0)}\bar s^{(0)}\) is a unit at every finite place.
Adjusting a choice at an inert prime changes \(\beta\) by a
rational factor, harmless for the other local tests.

We want \(\beta s\bar s\) to be a rational unit locally, allowing
multiplication of each preliminary factor by a lattice-preserving
unit. At split primes where both places are active, the two units
of \(\beta\alpha\) have ratio \(-1\). By failure of the first
condition this is a square in \(\Q_p\), so multiplication at one
place by a real unit makes them equal. At an inactive place any
prescribed unit is a relative norm of a lattice-preserving unit:
the local algebra with basis \(1,w\) is split or unramified for
odd \(p\) with \(\alpha\) a unit. Thus a split pair with at
least one inactive place is also covered. At five a unit divided
by a rational unit of the same residue is a square by Hensel's
lemma, so a real unit suffices there.

At inert primes use the fact that a unit \(b\) of the quadratic
local field is a rational unit times a square of a local unit
precisely when \(\Nm(b)\) is a square in the base field.
For the reverse implication divide \(b\) by a square root of its
norm and use Hilbert 90, writing the quotient as
\(v/v^\sigma=v^2/\Nm(v)\) with \(v\) a unit.
At an odd active inert prime the two choices of preliminary
factor change the norm class by \(\Nm(\alpha)=m^2\), a nonsquare
there. Thus we can make the class trivial. Odd inactive places
were covered by the unit norm argument. At two the classes obtained
by lattice-preserving units and by changing the preliminary choice
generate exactly \(H_2\), since \(\Nm(\alpha)\) has unit square
class \(\Nm(a)\) and the choice occurs with exponent zero or one.
When \(e=0\), \(w\) itself preserves the lattice so this generator
is already available. The local claim therefore gives the required
adjustment at two as well. We have constructed \(s\) for
Lemma~\ref{d4transport}.

\paragraph{Returning to the real locus.}
The new lattice still has two independent planes. The real-structure
argument of Lemma~\ref{cmreal} applies to either CM type:
coordinatewise conjugation preserves the lattice, reverses
\(E_\beta\), commutes with \(K\) and fixes all two-torsion.
It therefore gives another point of the real arc, up to sign.
The signs of \(\beta\) are opposite at the two embeddings.
Thus positivity for \(E_\beta\) reverses exactly one of the
two original imaginary coordinate signs. Comparing the real and
imaginary planes as in Lemma~\ref{cmreal}, a generator of their
quotient in the comparison must have opposite signs as well.
Permuting embeddings or swapping the two planes reverses at most
both signs at once. This generator consequently differs from
\(\beta\) by a unit of equal signs, up to inversion when the planes
are interchanged.

Since \(\beta\alpha\) is rational times \(\sqrt5\), the new
ratio belongs to \(\rho^{\pm1}\varphi^{4\Z}\). The strict window
forces the same ratio and hence the same parameter. But the
new product is \(m|\Nm(\beta)|\) or its reciprocal. At a split
prime ramified in \(M\), supplied by Theorem~\ref{cycliccm},
the valuation of \(\Nm(\beta)\) is nonzero, so the former cannot
equal \(m\). At five \(v_5(\Nm(\beta))=0\) whereas \(v_5(m^2)\)
is odd, so the reciprocal cannot equal \(m\) either.
This contradiction completes the proof.
\end{proof}

\begin{corollary}[Removal of the dyadic alternative]\label{dyadicremove}
Every CM fibre on the open arc other than the golden-ratio fibre
has an odd prime $p\equiv3\bmod4$ split in $K$ with both valuations
of $\alpha$ nonzero. In particular such a prime is congruent
to $11$ or $19$ modulo $20$, by quadratic reciprocity.
\end{corollary}
\begin{proof}
We rule out the second alternative of Theorem~\ref{d4obstruction}
even in the presence of the first. Suppose $e=v_{(2)}(\alpha)=\pm2$
and $M$ is inert at two. Write $a_*=2^{-e}\alpha$.
Then $\Nm(a_*)$ is $5$ modulo eight, as it represents the
unramified quadratic square class. Take $u^2=-4a$ in the local
order as in the proof above. Pick $T$ integral with
$\operatorname{Tr}_{\mathbb F_4/\mathbb F_2}
 (\overline a\,\overline T^2)=1$.
The lattice unit $z=1+Tu$ has
\[
 \Nm_{K_2/\Q_2}(z\bar z)=\Nm_{K_2/\Q_2}(1+4aT^2)
                  \equiv 5\pmod8.
\]
Hence $a_* z\bar z$ has square norm. By the local Hilbert 90
argument above there is a real local unit $v\in\mathcal O^\times$
such that $a_*z\bar z v^2\in\Z_2^\times$.

Now take $s_2=wzv$, $s_\ell=1$ at all odd primes and
$\beta=2^{-e}$. The hypotheses of Lemma~\ref{d4transport}
hold at every place. Only the multiplication by $w$ changes
the lattice at two. The quotient of the imaginary by the real
plane ideal therefore has rational generator $2^{-e}$.
Since $\beta$ is totally positive, the two signs of the original
complex coordinates are preserved. The real comparison of
Lemma~\ref{cmreal} gives the same period ratio by the strict
window. The product must thus be $m$ again, whereas its only
possibilities are $m2^{-2e}$ and its reciprocal. These would
force $e=0$ or $m=2^e$. Both are impossible.
\end{proof}

\begin{corollary}[Unequal active valuations]\label{unequalD}
Every additional CM fibre has a split prime $p\equiv11,19\bmod20$
at which both valuations of $\alpha$ are nonzero and unequal.
At least one of the two is positive. Moreover, if
$|v_{(2)}(\alpha)|=1$, then $2$ is inert in $M$.
\end{corollary}
\begin{proof}
For the assertion at two, splitting is excluded by
Theorem~\ref{sheardenom}. If two ramifies in $M$, then for
$d=1$ in Theorem~\ref{d4obstruction} we have $\Nm(a)\equiv3\bmod4$.
The two units $1+Tu$ constructed there have absolute norms
$3\bmod4$ and $5\bmod8$, so their products account for all
unit square classes. Choose such a product $z$ making
$\Nm(a_*z\bar z)$ a square, with $a_*=2^{-e}\alpha$ as before.
The rest of the argument of Corollary~\ref{dyadicremove} applies
unchanged, giving a contradiction.

For the odd assertion suppose all the obstructing primes of
Theorem~\ref{d4obstruction} have equal valuations $e_p\ne0$.
At each such prime $v_p(m^2)=2e_p$. It cannot split in $M$
by Proposition~\ref{twistCM}. Hence the unit part of $m^2$
is a nonsquare there. In the construction of
Theorem~\ref{d4obstruction} use the identity at both places
over each of these primes and multiply $\beta$ by the product
of their $p^{e_p}$. This restores the required unit valuations.
The ratio of the two local units is now
$-\alpha^\sigma/\alpha=-m^2/\alpha^2$ in one of the two
embeddings. This is a square since $-1$ and the unit part of
$m^2$ are both nonsquares. Every other local test is unaffected
by a rational unit. The dyadic alternative was excluded above.
The real comparison is unchanged since the extra factor is
positive rational. The two product contradictions still hold,
as the altered primes are neither five nor ramified in $M$.
This proves inequality at some obstructing pair. Two unequal
nonzero integers at least $-1$ cannot both be negative.
\end{proof}

\subsection{A complementary pair of conjugates}\label{sec:partner}
\begin{proposition}[Pairs on the dihedral locus]\label{partnerD}
Every CM point on the open arc other than the golden-ratio point
has a distinct conjugate on that arc, up to parameter sign, with
\[
            \rho'=\varphi^2/\rho,\qquad mm'>20.
\]
This pairing is an involution. Write \(e_5=v_{(\sqrt5)}(\alpha)\),
\(e_q=v_{(q)}(\alpha)\) at inert primes of \(K\), and put
\[
 c=5^{(e_5-1)/2}
    \prod_{\substack{q\ {\rm inert\ in}\ K\\
                     q\ne2\ {\rm or}\ |e_2|\ne2}}q^{e_q},
 \qquad
 D=\prod_{p\ {\rm split\ in}\ K}p^{v_p(m^2)} .
\]
Only nonzero exponents enter. The following alternatives hold.
\begin{enumerate}
\item If \(D\equiv1\bmod5\), then
\(m'=5c^2/m\), \(\alpha'=5c^2/(\varphi^2\alpha)\).
All valuations of \(\alpha\) over split primes have absolute value
at most one.
\item If \(D\equiv-1\bmod5\), then
\(m'=m/(5c^2)\), \(\alpha'=\alpha^\sigma/(5c^2\varphi^2)\).
The valuations over each split prime are interchanged,
\(|e_5|=1\), and \(|e_q|\le1\) at every odd inert prime.
\end{enumerate}
\end{proposition}
\begin{proof}
Use Lemma~\ref{d4transport} with the totally positive element
\(\beta=c\varphi\sqrt5/\alpha\). Start with multiplication by
\(w\) at both places over each split prime and also at two if
\(|e_2|=2\). Use the identity elsewhere. These choices make
\(\beta s\bar s\) a unit everywhere, and \(\beta\) generates the
quotient of the imaginary and real plane ideals.

We check the adjustments by lattice-preserving units required
to make \(\beta s\bar s\) rational locally. At a split prime the
two components of \(\beta\alpha\) have ratio
\(-\varphi/\varphi^\sigma=\varphi^2\), a square even when both
places are active. At five use a rational unit with the same
residue and Hensel's lemma. At an odd active inert prime \(q\)
the norm of \(\beta\) has square class \(5/m^2\), trivial since
both \(5\) and \(m^2\) are nonsquares in \(\Q_q\) by inertness
and the active-prime argument of Theorem~\ref{sheardenom}.
The local Hilbert 90 test of Theorem~\ref{d4obstruction} applies.
At odd inactive inert primes relative norms of units suffice.

At two the unit norm calculation in Theorem~\ref{d4obstruction}
gives all four classes from lattice units alone when \(e_2=0\).
If \(|e_2|=1\), Corollary~\ref{unequalD} gives inertness in \(M\), so \(5/m^2\) is a
square locally. Finally for \(|e_2|=2\) the preliminary factor \(w\)
leaves norm class \(5\) for \(\beta\alpha\), cancelled by the
unit \(1+Tu\) of Corollary~\ref{dyadicremove}. In each case a
real local unit finishes the adjustment by Hilbert 90.

Let \(\chi=\beta s\bar s\). At five the adjustment used a real
unit, so \(\chi_5\) reduces to \(\beta\) times a square modulo
\((\sqrt5)\). Its quadratic character is therefore the reduction
of \(\Nm(\beta)\) modulo five, since this norm reduces to the
square of the residue of \(\beta\). Now
\(\Nm(\beta)=5c^2/m^2\equiv D^{-1}=D\bmod5\), as any omitted
dyadic factor has exponent divisible by four and each split
prime is \(\pm1\bmod5\).

The real comparison in Lemma~\ref{cmreal} applies as in the proof
of Theorem~\ref{d4obstruction}. The two signs are preserved since
\(\beta\) is totally positive, so a change of generator contributes
only a factor in \(\varphi^{4\Z}\) to the ratio. Before either
interchange the ratio is
\(\rho\beta^\sigma/\beta=\varphi^{-2}/\rho\).
This can be brought into \((1,\varphi^2)\) by multiplying by
\(\varphi^4\), whereas its reciprocal admits no such adjustment.
Hence the planes are exchanged exactly when the embeddings are
exchanged. The character just computed decides this, giving the
two asserted products from \(m\Nm(\beta)\) and its reciprocal.
The formulas for \(\alpha'\) follow from \(\alpha'=m'/\rho'\).
Apply Theorem~\ref{sheardenom} at both points to obtain the
valuation bounds, using oddness at five.

Strict monotonicity of \(\rho\) gives the involution and puts its
only fixed point at the golden-ratio fibre. For distinct partners,
strict concavity of \(f(\log m)=\log\rho\) from
Proposition~\ref{twistCM} gives
\[
 f\big((\log m+\log m')/2\big)>\log\varphi=f(\log\sqrt{20}).
\]
This proves the strict product inequality.
\end{proof}

In the first alternative of Proposition~\ref{partnerD} the unequal
nonzero valuations of Corollary~\ref{unequalD} must be $1,-1$ in
some order. Their sum is zero. Hence the split prime ramified
in $M$ from Theorem~\ref{cycliccm} must be a different prime.

\subsection{The marked five points and the prime two}\label{sec:marktwo}
We refine the local comparison by retaining the individual
Weierstrass differences on the two real planes.
Write \(k=\OK/2\OK\), let \(u\) be the class of \(\varphi\)
in \(k=\mathbb F_4\), and use \(u^2=u+1,\ u^3=1\).
A local coefficient with a subscript \(0\) in this subsection denotes
reduction to \(k\). Conjugation on \(k\) is squaring.
Identify the two-torsion with \(k^2\) by sending the half of
\(x+wy\) to \((x_0,y_0)\) in the coordinates of \eqref{cmplanes}.

\begin{lemma}\label{lem:F4mark}
The five classes of the finite Weierstrass points based at
infinity form the set
\[
 \begin{gathered}\mathcal S=\{(u^2,0),(u^2,u),(u,u),(u,u^2),(0,u^2)\}
         =\{(x,y)\in k^2:Q(x,y)=1\},\\
 \quad Q(x,y)=u^2(x^2+y^2)+u xy .\end{gathered}
\]
An invertible map \(v\mapsto (Lv)^\tau\), where \(\tau\) is either
automorphism of \(k\) and \(L\) is a matrix over \(k\), preserves
this set exactly when \(Q^\tau(Lv)=Q(v)\), where the superscript on
the form acts on coefficients.
\end{lemma}
\begin{proof}
Write the classes in the order of the five roots in
Section~\ref{cut}. The consecutive differences are represented
by halves of the four successive loops, since the return path on
the opposite sheet doubles the integral. By \eqref{period} and
Lemma~\ref{polar} their reductions are
\((0,u),(1,0),(0,1),(u,0)\).
The sum of the five classes is zero by the divisor of \(v\)
in the equation of the curve. These conditions give exactly the
displayed list. Substitution gives the value one at all five
vectors. They lie on distinct \(k\)-lines, so every nonzero
vector is a unique scalar multiple of one of them. Squaring
permutes the three nonzero scalars. This proves the assertions,
including equality of the two homogeneous forms from their
values on the five lines.
\end{proof}

\begin{theorem}[Dyadic alternatives with the marking]\label{thm:dyadic6}
At every additional CM point, let \(e=v_{(2)}(\alpha)\) and
\(D\) be as in Proposition~\ref{partnerD}. Exactly one of the
following possibilities is necessary.
\[
\begin{array}{c|c|c|c}
e& (2^{-e}\alpha)_0 & D\bmod5 & D\bmod8\\ \hline
1 & u^2 & 1 & 1\\
2 & u^2 & -1 & 3\text{ or }7
\end{array}
\]
In particular the denominator \(h\) is odd and squarefree.
\end{theorem}
\begin{proof}
Use the local field \(K_2\) and ring \(\mathcal O\) of
Theorem~\ref{d4obstruction}. Write \(\operatorname{Tr}_k\)
for the trace of \(k/\mathbb F_2\).
First consider a unit \(z\) preserving the local lattice.
If \(\Nm_{K_2/\Q_2}(z\bar z)\) is a square, then a real local
unit \(v\) makes \(z\bar z v^2\) rational by the local Hilbert
90 test. Use \(s_2=zv\) and the identity elsewhere with
\(\beta=1\) in Lemma~\ref{d4transport}. This gives the same
polarized lattice and the same ordered eigenlines. As in
Proposition~\ref{twoVal}, uniqueness of the Abel curve with the
marked tangent forces its action on two-torsion to preserve
\(\mathcal S\). When \((z\bar z)_0=1\) we have \(v_0=1\).

Suppose first \(e\ne0\). Set \(d=|e|\) and use
\(U=w\) for positive \(e\), \(U=w/\alpha\) for negative \(e\).
Thus \(U^2=-2^d a\), with \(a=2^{-e}\alpha\) or its inverse,
respectively. By Proposition~\ref{twoVal}, \(d=1\) or \(2\).
Choose \(T\) with \(aT^2=1+2b\), possible since squaring
permutes \(k\). For \(z=1+TU\) the norm of \(z\bar z\) is a
square. Indeed for \(d=2\) it is \(\Nm(5+8b)\equiv1\bmod8\).
For \(d=1\), Corollary~\ref{unequalD} gives
\(\Nm(a)\equiv5\bmod8\). Hence
\(\operatorname{Tr}_k(b_0)=0\) by taking norms of \(aT^2\)
modulo four, and \(\Nm(3+4b)\equiv1\bmod8\).
The map on \(k^2\) is a shear
\((x,y)\mapsto(x,y+T_0x)\) or its transpose.
Preservation of \(Q\) requires \(u^2 T_0^2+u T_0=0\).
Thus \(T_0=u^2\) and \(a_0=u^2\).
Writing \(A=(2^{-e}\alpha)_0\), we have obtained
\[
        A=u^2\quad(e>0),\qquad A=u\quad(e<0).
\]

We now apply the test to the partner of Proposition~\ref{partnerD},
also allowing \(e=0\). Write \(\tau=1\) for \(D\equiv1\bmod5\)
and \(\tau=\sigma\) otherwise. In the real and imaginary planes
of the changed lattice take generators \(a_1,a_2\) corresponding
to the two marked bases of the partner, in old plane order.
As in Lemma~\ref{cmreal}, the torsion map to the marked partner
is obtained by applying \(s_2\), dividing these coordinates by
\(a_1,a_2\) respectively and applying \(\tau\), with a possible
interchange of the coordinates. The interchange preserves \(Q\).
The ratio of the generators is
\[
    a_2/a_1=\pm\beta\varphi^{-2},\qquad
    \beta=c\varphi\sqrt5/\alpha .
\]
Indeed before the interchanges the ratio of the positive periods
must be \(\varphi^2/\rho\), whereas using \(\beta\) gives
\(\varphi^{-2}/\rho\). The necessary multiplier in the quotient
of the embeddings is \(\varphi^4\), forcing the displayed unit
by the equal signs. These identifications preserve the set
based at infinity because the algebraic conjugation transports
that point to infinity, as does the parameter sign change.

For \(e\ne0\) the lattice unit in the partner construction,
up to a scalar, acts by a shear \(L\) of the orientation just
found, possibly with parameter zero. The remaining transformation
before \(\tau\) is, up to a common scalar, given by
\[
 (x,y)\xmapsto{L}(x_1,y_1)
 \longmapsto
 \begin{cases}
   (x_1,Ry_1),&d=1,\quad R=u A,\\
   (y_1,Rx_1),&d=2,\quad R=u .
 \end{cases}
\]
For \(d=1\) reduce \(a_1/a_2=\pm\varphi^2/\beta\).
For \(d=2\) the factor \(w\) first gives \((-\alpha y_1,x_1)\)
in local generators, so one reduces \(a_1/(\alpha a_2)\).
In either case the odd rational factors reduce to one.
The coefficient of \(xy\) in the pulled back \(Q^\tau\),
before the common scalar, is \(u^\tau R\).
The shear fixes the \(y\)-axis for \(e>0\) and the \(x\)-axis
for \(e<0\). Comparing the square coefficient on that axis to
the mixed coefficient in Lemma~\ref{lem:F4mark} gives
\[
\begin{array}{c|c|c}
 e & R & \text{required equality}\\ \hline
  1 & 1   &u^\tau R=u\\
 -1 & u^2 &u^\tau/R=u\\
  2 & u   &u^\tau/R=u\\
 -2 & u   &u^\tau R=u
\end{array}
\]
Both negative cases are impossible. Positive \(e=1\) forces
\(\tau=1\), and \(e=2\) forces \(\tau=\sigma\).

It remains to exclude \(e=0\). Let \(r^2=\alpha_0\) in \(k\).
After multiplication by a real scalar the reduction of a lattice
unit is now
\[
 L_T(x,y)=(x,y)+T(x+ry)(r,1),\qquad T\in k .
\]
Indeed a unit \(a+bw\) has \(a_0+r b_0\ne0\). Divide by this
scalar and put \(T=b_0/(a_0+rb_0)\).
Here \(R=u r^2\) and the map before \(\tau\), up to a scalar,
is \(\diag(1,R)L_T\).
The vector \((r,1)\) is fixed by \(L_T\), whose determinant is
one. Comparing its value under the two forms after division by
their mixed coefficients yields
\[
 u^\tau(r^2/R+R)=u(r^2+1).
\]
For \(\tau=\sigma\) this would give \(r^2=0\).
For \(\tau=1\) we get \(r=u\), whence \(R=1\).
Thus the partner unit must give an \(L_T\) preserving \(Q\)
itself, since the mixed coefficient forces the common scalar
to be one. The condition is
\[
 T^2Q(u,1)+uT=0,\qquad\text{or equivalently } T\in\{0,1\}.
\]

To check which parameters are possible, use a lift
\(r_*=\varphi\) of \(r=u\) and \(b=(r_*^2+\alpha)/2\).
Write a normalized unit as \(z=1+t(w-r_*)\), so \(t_0=T\).
Then \(z\bar z=1+2(-r_*t+bt^2)\), and
\[
 \Nm(z\bar z)\equiv
 1+2\operatorname{Tr}_k((u+b_0^2)T)\pmod4 .
\]
Changing \(t\) by \(2X\) changes the relative norm by
\(-4r_*X\bmod8\), allowing either lift of its absolute norm
modulo eight. Therefore every \(T\) in the kernel of the
displayed trace can be realized with square absolute norm.
By the first paragraph these \(L_T\) preserve \(Q\), hence
the kernel must be exactly \(\{0,1\}\). Nondegeneracy of the
trace gives \(u+b_0^2=1\), so \(b_0=u\).
Consequently \(\alpha\equiv2\varphi-\varphi^2=\varphi-1\bmod4\)
and \(\Nm(\alpha)\equiv3\bmod4\).
But the partner unit also has \(T\in\{0,1\}\), so its absolute
norm is one modulo four. A real scalar changes that norm only
by a square. This contradicts the requirement that
\(\beta s_2\bar s_2\) be rational, since
\(\Nm(\beta)=5c^2/m^2\equiv3\bmod4\).
This excludes the last case.

For the last column use \(m^2=5^{e_5}2^{2e}D
\prod_{q\ {\rm odd\ inert}}q^{2e_q}\).
The unit part at two is \(5D\bmod8\). At \(e=1\) this is
\(5\) by inertness. At \(e=2\) it is \(3\) or \(7\) by the
exclusions of splitting and unramified quadratic extension.
The assertion about \(h\) follows from Theorem~\ref{sheardenom}.
\end{proof}

\subsection{Simultaneous plane choices}\label{sec:binary6}
We continue to assume the existence of a CM point different from
the golden-ratio point. Call a rational prime of split type if it
splits in \(K\) and some valuation of \(\alpha\) above it is nonzero.
Let \(\mathcal P\) be the set of these primes, \(r=|\mathcal P|\).
Call a prime of split type single or double according as one or
two of its valuations are nonzero.

\begin{theorem}\label{thm:splitharden}
Prescribe independently $j\in\mathbb F_2$ and one bit $b_p$
for each $p\in\mathcal P$. Here $j$ specifies the power of
$\varphi$ modulo squares in the quotient generator, and $b_p$
the parity of the sum of the valuations at the places changed
over $p$. There is a simultaneous choice of planes giving
these data at a conjugate on the real arc up to sign.
If \(e=2\), there are the following further restrictions.
Exactly one valuation over \(\mathcal P\) is greater than one.
Its underlying prime \(P\) is double and is \(11\) or \(19\)
modulo twenty. Moreover \((P/p)=1\) for every other \(p\in\mathcal P\). Writing \(E\ge2\) for that valuation, we have
\[
 \prod_{p\ {\rm single}}p < \frac45 P^{E-1}.
\]
\end{theorem}
\begin{proof}
We give a simultaneous form of the construction in
Theorem~\ref{d4obstruction}. For each active place \(\mathfrak p\)
above a split prime \(p\), let \(n_{\mathfrak p}=v_{\mathfrak p}(\alpha)\)
and let \(\pi_{\mathfrak p}\) be a totally positive generator
of \(\mathfrak p\). Its norm is \(p\). Choose a bit
\(s_{\mathfrak p}\in\mathbb F_2\) to indicate multiplication by
\(w\) at that place. At an inactive place take the bit to be zero. A bit \(t_q\) has the same meaning at
each active inert prime \(q\), including two. All other places
use the identity, in particular the place over five. With
\(j\in\mathbb F_2\) put
\[
 \beta=\varphi^j
 \prod_{\mathfrak p}\pi_{\mathfrak p}^{-n_{\mathfrak p}s_{\mathfrak p}}
 \prod_{q}q^{-e_qt_q},\qquad
 b_p=\sum_{\mathfrak p\mid p}n_{\mathfrak p}s_{\mathfrak p}\pmod2.
\]
Here and below a bit in an exponent has representative zero or
one unless a square class is being computed.
Write \(H=(-1)^j\prod_{p\in\mathcal P}p^{b_p}\).
Then \(H\) represents the rational square class of
\(\Nm(\beta)\). The new plane quotient has generator \(\beta\).

\paragraph{Local tests.}
At five we use the adjustment of Proposition~\ref{partnerD}.
The sign \(\epsilon\) of the automorphism on \(K\), positive
for the identity, is the sign with
\begin{equation}\label{eq:artinsplit6}
 \epsilon\equiv \Nm(\beta)\equiv
                 H(-1)^{\sum_q e_qt_q}\pmod5 .
\end{equation}
Indeed every split prime is \(\pm1\bmod5\), whereas the square
of each inert prime is \(-1\bmod5\). At an odd active inert
prime \(q\), the absolute norm of the preliminary local unit
has square class \(H (m^2)^{t_q}\). The unit part of \(m^2\)
is nonsquare there by Theorem~\ref{sheardenom}. Thus choose
\(t_q\) by
\[
              (-1)^{t_q}=\left(\frac{H}{q}\right).
\]
This suffices by the real local unit test. At inactive inert
places and at single primes the free unit norm on an inactive
place suffices as in Theorem~\ref{d4obstruction}.

At two set \(A=2^{-e}\alpha\). A lattice unit, up to a
real scalar, is \(1+Tw\) with \(T\in\mathcal O\), and
its absolute norm has class \(\Nm(1+2^e AT^2)\bmod8\).
For \(e=1\) these classes form a subgroup \(\{1,\gamma\}\)
with \(\gamma=3\) or \(7\). Indeed the norm modulo eight
depends only on \(T_0\). For \(T_0=0,u^2\) it is one by
the proof of Theorem~\ref{thm:dyadic6}. For \(T_0=1,u\)
it is three modulo four. The latter two have the same
class since multiplying the units adds the parameters in
\(k\), and the class is unchanged by a real unit.
For \(e=2\) the classes are \(\{1,5\}\) by the trace formula.
In both cases \(\Nm(A)\) lies outside this subgroup by
Theorem~\ref{thm:dyadic6}. Thus a unique bit \(t_2\)
makes \(H\Nm(A)^{t_2}\) belong to the subgroup.
This is a linear function of \((j,(b_p)_p)\) over \(\mathbb F_2\).
In particular for \(e=2\) it is determined by
\begin{equation}\label{eq:switchD}
                         (-1)^{t_2}\equiv H\bmod4 .
\end{equation}
One then adjusts the unit and finishes by local Hilbert 90.

At a double prime \(p\) the two components of the unit
\(\beta s^{(0)}\bar s^{(0)}\), for the preliminary choice
\(s^{(0)}\), must have square ratio for a real adjustment.
Equivalently their product must be square. Put
\(A_{\mathfrak p}=p^{-n_{\mathfrak p}}\alpha_{\mathfrak p}
\in\Z_p^\times\), where \(\alpha_{\mathfrak p}\) is the
component at \(\mathfrak p\). Taking the unit part of the
absolute norm, the condition is precisely
\begin{equation}\label{eq:localsplit6}
 \left(\frac{H/p^{b_p}}p\right)
 \prod_{\mathfrak p\mid p}
       \left(\frac{A_{\mathfrak p}}p\right)^{s_{\mathfrak p}}
       =1 .
\end{equation}
Removing even powers of the other primes does not affect
this test. All the local adjustments are by units preserving
the lattice. Thus any bits satisfying these conditions give
a conjugate by Lemma~\ref{d4transport}.

\paragraph{A constraint on every change.}
The product before possible plane interchange has logarithm
\[
 X_s=\log m-\sum_{p\in\mathcal P}\sum_{\mathfrak p\mid p}
 n_{\mathfrak p}s_{\mathfrak p}\log p
                -2\sum_q e_qt_q\log q.
\]
The new parameter on the arc is obtained as in
Theorem~\ref{d4obstruction}. Its period product has logarithm
\(|X_s|\), with \(X_s\ne0\) since \(m\) is irrational.
Before the possible embedding permutation, its two squared
ratios have valuations \(n_{\mathfrak p}(1-2s_{\mathfrak p})
\operatorname{sgn}(X_s)\) at split places. Indeed the quotient
generator differs from \(\beta\) by a unit, and plane
interchange inverts both ratios. At two the new valuation is
\(e(1-2t_2)\operatorname{sgn}(X_s)\).
By Theorem~\ref{thm:dyadic6} it is positive,
since a dihedral conjugate is again dihedral. We obtain
\[
 \operatorname{sgn}(X_s)=(-1)^{t_2},\qquad
 s_{\mathfrak p}=t_2\ \text{ if }\ n_{\mathfrak p}>1.
\]
The second assertion follows from Theorem~\ref{sheardenom}
at the conjugate.

\paragraph{Free choices.}
We claim that the \(r+1\) bits \(j,(b_p)_p\) can be prescribed
arbitrarily, with a unique resulting set of split choices.
A single active valuation must be odd. Otherwise changing just
that place with \(j=0\) leaves \(H=1\) and is admissible,
contradicting the last constraint. At a double prime the
two equations for the two unknown bits are the definition of
\(b_p\) and \eqref{eq:localsplit6}, a linear system over
\(\mathbb F_2\). A nonzero solution to its homogeneous system
alone would give an admissible change with all \(b_p=0,j=0\).
All inert choices then vanish, so it could change only places
of valuation \(1\) or \(-1\). Both places must change by parity.
The second equation would imply that \(m^2\) is a square
locally at \(p\), as its valuation is even. This contradicts
Proposition~\ref{twistCM} since the two absolute valuations
are equal. Hence each system is invertible and the claim follows.
All determined bits are linear in the free choices.

\paragraph{The real comparison.}
Write $\ell=\log\varphi$, $X=\log m$ and use the odd function
$f$ of Proposition~\ref{twistCM}. Denote the element constructed
for a choice $s$ by $\beta_s$ and put
$C_s=\log|\beta_s^\sigma/\beta_s|$. If $\epsilon_s$ is
the sign of the action on $K$ in \eqref{eq:artinsplit6}, then
\begin{equation}\label{eq:weakcomparison}
 \epsilon_s f(X_s)\equiv f(X)+C_s\pmod{2\ell}.
\end{equation}
Indeed the imaginary to real plane ideal quotient is generated
by $\beta_s$. In absolute values, changing the generator by a
unit changes the logarithm of its embedding ratio by an integral
multiple of $2\ell$. Reversing the embeddings changes the sign
of that logarithmic comparison, while interchanging the planes
negates the logarithms of both the period ratio and the product.
The latter sign has already been included by using $X_s$
and the odd extension of $f$. This argument only uses the
absolute values, allowing either sign of the norm of $\beta_s$.

\paragraph{The large split valuation.}
Suppose \(e=2\). For arbitrary \(b_p\) choose \(j\) so that
\(H\equiv1\bmod4\). This forces \(t_2=0\).
At the resulting point of the arc write $m_s$ for the
period product and $m'_s$ for its partner's product.
The dyadic valuation is still two. By
Theorem~\ref{thm:dyadic6} and the second case of
Proposition~\ref{partnerD}, we have
$m_sm'_s=m_s^2/(5c_s^2)$, where $c_s$ is the value of $c$
at this conjugate. The denominator cancels exactly the factor
at five and the factors at the odd inert primes in $m_s^2$.
The valuation at two in $m_s^2$ is four. The split valuations
sum over both places independently of their order. Hence
\begin{equation}\label{eq:splitmargin6}
 20 < m_s m'_s =
   16 \prod_{p\in\mathcal P}
      p^{\sum_{\mathfrak p\mid p} n_{\mathfrak p}
                                  (1-2s_{\mathfrak p})}.
\end{equation}
If all split valuations have absolute value at most one,
choose the bit at each single prime to give exponent \(-1\).
At each double prime choose the parity of the two changes to
give exponent zero. This contradicts \eqref{eq:splitmargin6}.

Let \(P\) have a valuation \(E>1\). It must be double since
a single choice can vary freely at \(t_2=0\).
At most one valuation there exceeds one, since otherwise
neither bit could move. The other is therefore \(1\) or \(-1\).
Take all \(b_p=0\) and \(j=1\). We have \(t_2=1\), so the
large place changes. If \(E\) is odd the other place changes
too. In that case the product of the two unit characters in
\eqref{eq:localsplit6} is \(-1\), by invertibility of the
two equations at \(P\). If \(E\) is even only the large
place changes, and its unit character is \(-1\) for the same
reason. It follows in both cases that \((-1/P)=-1\).
For \(p\in\mathcal P\) different from \(P\), take just \(b_p=1\)
and choose \(j\) to keep \(t_2=0\).
Neither place at \(P\) changes, so \eqref{eq:localsplit6}
gives \((p/P)=(-1/p)\), or \((P/p)=1\) by quadratic reciprocity.
Two such large primes would contradict quadratic reciprocity.
This proves uniqueness, and the congruence of \(P\) follows
from splitting in \(K\). Finally in \eqref{eq:splitmargin6}
use the preceding minimizing choices at all other primes,
and choose the bit at \(P\) giving exponent \(E-1\).
This proves the displayed product bound.

\end{proof}

\subsection{An archimedean bound and a four-point comparison}
\label{sec:fourcm}
There is a further restriction. The point of using both members
of a pair is that a lower bound on their product controls the
distance of \emph{both} period quotients from the ends of the window.

\begin{theorem}\label{thm:fourcm}
The golden-ratio parameter \(t=11\sqrt6/27\) is the unique
CM point on the open real arc \(0<t<1\). In particular no
quartic CM field with dihedral normal closure occurs there.
\end{theorem}
\begin{proof}
Assume a further CM point exists. Keep the bits, \(H,\epsilon_s,X_s,C_s\) of
Section~\ref{sec:binary6}, and let \(\ell=\log\varphi\).
Write \(d(a)=\min_{j\in\Z}|a-2j\ell|\). The comparison there gives
\[
 d(C_s-C_{s'})\le d(f(X_s))+d(f(X_{s'})).
\]
If two valuations resulting from a change at a double prime
of absolute valuations \(1,1\) are equal, reversing both of them
contributes zero to the change in \(C_s\) modulo \(2\ell\).
Indeed one may use conjugate prime generators, and the resulting
factor in \(\beta_{s'}/\beta_s\) is rational. Any unit changes
the logarithm by a multiple of \(2\ell\). We refer to equal
signed valuations as an equal pair, and to opposite valuations
as an opposite pair. Since the parity bit \(b_p\) at such a prime
is the sum of its two bits, either kind of pair can be prescribed
independently at each prime.

Suppose \(e=1\). Choose equal pairs at every double prime, and
change only \(j\) in the free coordinates. At each single prime
nothing changes, and at a double prime both bits change or neither
does. The remaining factors are rational or units. Thus
\(d(C_s-C_{s'})=0\). Equation~\eqref{eq:weakcomparison} implies that the two
values $f(|X_s|), f(|X_{s'}|)$ are equal or sum to $2\ell$,
since both belong to $(0,2\ell)$. Thus the two points either
coincide or are partners by strict monotonicity and
Proposition~\ref{partnerD}.

Write $m_s=\exp|X_s|$. In either alternative the two products
squared have the same valuation at five. Indeed for partners
in the case $e=1$ the formula $m'_s=5c_s^2/m_s$ preserves
that valuation, because $v_5(5c_s^2)=v_5(m_s^2)$.
This common valuation is $e_5\operatorname{sgn}(X_s)$,
where $e_5\ne0$ is the original valuation. Hence the signs of
$X_s$ and $X_{s'}$ coincide. Take a split prime ramified in
$M$ as in Theorem~\ref{cycliccm}. Its valuation sum is odd
and all active valuations are $\pm1$ by
Proposition~\ref{partnerD}. It is therefore single. Its nonzero
valuation in $m_s^2$ stays the same on changing $j$, whereas
passage to the partner reverses it. This excludes distinct partners.

If instead the points coincide, the inert bits must agree at
every active inert prime $q$, including two, by comparing
$2e_q(1-2t_q)\operatorname{sgn}(X_s)$ in their squared products.
But \eqref{eq:artinsplit6} now gives opposite actions on $K$,
since only $j$ changed among the free coordinates. At the single
prime just chosen this interchanges the unique nonzero valuation
with the zero one. The same point cannot have two such divisors
of $\alpha$. This excludes $e=1$.

Now let \(e=2\). We always choose \(j\) to make \(H\equiv1\bmod4\),
so \(t_2=0\). For \(s\) and its partner write \(m_1,m_2\) for
their positive period products on the arc. Define
\[
 V_s=\tfrac12\sum_{p\in\mathcal P}\sum_{\mathfrak p\mid p}
           n_{\mathfrak p}(-1)^{s_{\mathfrak p}}\log p,
 \qquad m_1m_2=16\exp(2V_s).
\]
By \eqref{eq:splitmargin6}, \(V_s>0\).

\paragraph{Two separation estimates.}
For an arbitrary point of the arc define
\[
 A(t)=2\sqrt m\,\sinh\big((2\ell-\log\rho)/2\big)
       =\varphi g_- -\varphi^{-1}g_+ .
\]
This increases strictly by \eqref{analytic}, since
\(\varphi\sin\pi a_-=\varphi^{-1}\sin\pi a_+=1/2\)
and \(F_-<F_+\) by their positive series. By the proof of
Theorem~\ref{infinite}, its limit at one is \((k_--k_+)/(2\pi)\).
The logarithmic derivative of the Euler product for the gamma
function gives
\[
 k_--k_+=
 \sum_{n\ge0}\frac{(2n+1)(0.21-0.09)}
  {(n^2+n+0.09)(n^2+n+0.21)}
 <\frac1{0.09}-\frac1{0.21}+0.12 .
\]
Indeed for \(n\ge1\) the summand is less than
\(0.12(n^{-2}-(n+1)^{-2})\). At the golden-ratio point
\(A(t)=\sqrt{10-4\sqrt5}\).
Thus on the part of the arc with \(m\ge\sqrt{20}\) one has
\[
                  1.027<A(t)<1.031 .
\]
By complementarity the smaller product \(m_*=\min(m_1,m_2)\)
is less than \(\sqrt{20}\), and \(\delta_s=d(f(X_s))\)
is the deficit from \(2\ell\) at the larger product.
Write \(t^*\) for the point of the pair giving that larger product.
Consequently
\begin{equation}\label{eq:archd6}
 \delta_s=f(\log m_*)=
 \frac{A(t^*)}{4}\frac{\delta_s}{2\sinh(\delta_s/2)}
             \sqrt{m_*}\exp(-V_s)<0.55\exp(-V_s).
\end{equation}
Here $\delta_s/(2\sinh(\delta_s/2))<1$ and
$1.031\cdot20^{1/4}/4<0.55$.

Suppose that the change in \(C\) between two choices comes,
modulo \(2\ell\), just from changing one place at each prime of a
nonempty set of distinct split primes, each changed place of
absolute valuation one. Write \(L\) for their product. Then
\begin{equation}\label{eq:separation6}
                   \min(V_s,V_{s'})<\tfrac12\log L .
\end{equation}
Indeed a negative exponent of a generator can be replaced by its
conjugate up to a rational factor. The resulting totally positive
algebraic integer has norm \(L\). Multiply it by the power of
\(\varphi\) minimizing the absolute value of the logarithm of
the absolute embedding ratio. The new integer \(\lambda\) has
absolute norm \(L\). The absolute values of its two embeddings
differ by at least one. For embeddings of the same sign use
\(\lambda-\lambda^\sigma\in\sqrt5\Z\) and squarefreeness of \(L>1\).
For opposite signs use the integral trace, which cannot vanish
since \(5\nmid L\). Consequently
\[
 d(C_s-C_{s'})\ge 2\operatorname{arsinh}(1/(2\sqrt L))
        \ge 1/\sqrt{L+1/4}.
\]
The last step follows by bounding the integrand from below by
its value at the upper endpoint. If both \(V\)'s were at least
\(\tfrac12\log L\), both distances \(d(f(X_s))\) would be
less than \(2/(3\sqrt{11})\), since \(L\ge11\).
Concavity between zero and \(\log\sqrt{20}\) then gives at
each choice
\[
 \log m_* \le \frac{\log\sqrt{20}}{\log\varphi}\,f(\log m_*)
            <\log2.
\]
For instance one may use \(\log\sqrt{20}<1.5\),
\(\log\varphi>0.48\) and \(\log2>0.69\).
Using the sharper bound with \(\sqrt{m_*}\), the sum of the
two distances is now less than \(3\sqrt2/(5\sqrt L)\),
contradicting the lower bound. This proves \eqref{eq:separation6}.

\paragraph{Four choices of signs.}
Put \(J=\prod_{p\ {\rm single}}p\), \(x=\tfrac12\log P\)
and \(y=\tfrac12\log J\). Thus \(y<(E-1)x\) by
Theorem~\ref{thm:splitharden}. At \(P\) the large valuation
stays fixed, and its other valuation can be given either sign.
At all single primes choose their valuations positive, or all
negative. Let \(a,b\in\{1,-1\}\) denote respectively the sign of
the small valuation at \(P\) and the common sign at single primes.
We allow redundant choices if \(J=1\). All valuations here are
taken before any permutation of embeddings.

Apart from \(P\), divide the double primes into sets
\(\mathcal Q_1,\mathcal Q_3\) according as they are \(1,3\bmod4\).
For each such prime \(q\), the unit part of \(m^2\) at \(q\)
is nonsquare by Proposition~\ref{twistCM}, because the two
absolute valuations equal one. Since five is a square at \(q\)
and \((P/q)=1\), this means \((J/q)=-1\).
Keep the kind of pair fixed at each \(q\).
In \eqref{eq:localsplit6} both bits there reverse exactly
when the character of \(H\) changes, since their sum is fixed
and the product of the two local unit characters is \(-1\).
Changing \(a\) multiplies the square class of \(H\) by \(-P\),
so reverses both bits just in \(\mathcal Q_3\).
Changing \(b\) multiplies it by \((-1)^E J\). Indeed
\(P^{E+1}J\equiv D\equiv3\bmod4\), so \(J\equiv(-1)^E\bmod4\).
This reverses both bits throughout \(\mathcal Q_1\), and
throughout \(\mathcal Q_3\) just when \(E\) is even.
In particular, changing \(b\) and also changing \(a\) when
\(E\) is even leaves every bit over \(\mathcal Q_3\) fixed.
Call this last operation \(B\).

First prescribe opposite pairs on \(\mathcal Q_1\) and equal
pairs on \(\mathcal Q_3\). There is a real number \(z\),
the signed sum of \(\log q\) on \(\mathcal Q_3\) at \(a=b=1\),
such that
\[
 V_{a,b}=Ex+ax+by+ab^{E+1}z .
\]
Flipping \(a\) alone changes \(C\), modulo \(2\ell\), just
by the term from the small place at \(P\).
At \(b=1\), \eqref{eq:separation6} gives
\[
 Ex+y-|x+z|<x,\qquad |z|>(E-2)x+y.
\]
Thus \(\mathcal Q_3\) is nonempty, and \((J/q)=-1\) there
implies \(J>1\). At \(b=-1\), choose \(a\) making the last
term negative. Positivity gives \(|z|<(E+1)x-y\).
Combining these two estimates yields
\begin{equation}\label{eq:Jbound6}
                         2y<3x .
\end{equation}

Next prescribe equal pairs on both sets. With a new signed sum
\(z'\) over \(\mathcal Q_3\) and a number \(w\) obtained by
adding the signed sum over \(\mathcal Q_1\) to \(y\), we have
\[
 V_{a,b}=Ex+ax+bw+ab^{E+1}z' .
\]
Compare the two choices of \(a\) at \(b\) giving \(bw=|w|\).
As before \eqref{eq:separation6} gives
\(|z'|>(E-2)x+|w|\).
Now take two vertices related by \(B\) with the \(z'\) term
positive. Both have
\[
 V_{a,b}\ge (E-1)x-|w|+|z'|>(2E-3)x .
\]
The change in \(C\) modulo \(2\ell\) comes from all single
primes, and additionally the small place at \(P\) if \(E\)
is even. Thus \eqref{eq:separation6} gives
\((2E-3)x<x+y\), impossible for \(E\ge3\)
by \eqref{eq:Jbound6}. We have proved \(E=2\).

\paragraph{The final comparison.}
We now have $0<y<x$. Fix $q\in\mathcal Q_3$, whose existence
was proved above. First prescribe an equal pair only at $q$
and opposite pairs at all other double primes apart from $P$.
Set $a=-1$. With $E=2$, reversing $b$ reverses the equal pair
at $q$. Thus for some $\eta\in\{1,-1\}$ the two values are
\[
                    V_{-1,b}=x+b(y+\eta\log q).
\]
Both are positive. It follows that $|y+\eta\log q|<x$, hence
\begin{equation}\label{eq:qbound6}
                    \log q < x+y .
\end{equation}

For the final two choices reset $a=1$. In the first prescription
use equal pairs at every double prime except $P$. In the second
replace just the pair at $q$ by an opposite pair. For each
prescription separately, the average of the two values over
$b=\pm1$ is $3x$. Indeed the contribution of $P$ is $3x$,
the contribution of the single primes is $by$, and every
equal pair reverses on changing $b$ because $E=2$. An opposite
pair contributes zero. Choose a maximizing $b$ independently
in the two prescriptions, giving two choices $s,s'$ with
$V_s,V_{s'}\ge3x$.

At $P$ neither bit changes, since the large place is fixed and
the small sign is prescribed. At $q$ exactly one bit changes,
as the sum of the two bits changes parity. At each other double
prime both bits stay fixed or both reverse. In the latter case
the pair is equal in both prescriptions, so its contribution
to $C_s-C_{s'}$ is zero modulo $2\ell$. The single primes
change precisely if the two maximizing signs differ. The
inert factors are rational, and the unit contributes zero
modulo $2\ell$. Consequently the separation estimate
\eqref{eq:separation6} applies with $L=q$ or $qJ$. It gives
\[
 3x\le \min(V_s,V_{s'})<\tfrac12\log q+y
     <\tfrac12(x+3y)<2x ,
\]
by \eqref{eq:qbound6}. This contradiction excludes $e=2$.
Theorem~\ref{thm:dyadic6} exhausted the possibilities. The
existence of the stated CM fibre follows from
Theorem~\ref{Golden}.
\end{proof}

\subsection{Extension across the centre}
\begin{corollary}\label{cor:centre}
The CM fibres with real $-1<t<1$ are precisely those of
Corollary~\ref{intro:centre}. The Jacobian at zero is isogenous
over $\C$ to the square of an elliptic curve with CM by
$\Q(\sqrt{-5})$.
\end{corollary}
\begin{proof}
The change $(u,v)\mapsto(-u,\ii v)$ with $\ii^2=-1$ identifies
$C_t$ with $C_{-t}$. This deals with nonzero $t$ by
Theorem~\ref{thm:fourcm}. The polynomial at zero is
$u(u^4-5u^2+5)$, with simple roots. The period matrix of
\eqref{period} extends to zero by continuity of the integrals
on the transported cycles. Its real and imaginary blocks are
still invertible, since $F_a(0)=G_a(0)>0$ and the constant
matrices in the two blocks are invertible. The same integral
matrix $V=2U-I$ used before Proposition~\ref{components} thus
defines an endomorphism acting on $\eta_-,\eta_+$ by
$\sqrt5,-\sqrt5$ respectively.

At zero the change of sign is an automorphism $R$. Put
$c=\sqrt5$ and define a second automorphism
\[
              W(u,v)=(c/u,\ c^{3/2}v/u^3).
\]
Indeed for $h(u)=u^5-5u^3+5u$ one has
$h(c/u)=c^3h(u)/u^6$. The substitution is an involution
on the function field and hence on the smooth complete curve.
On differentials $R$ has eigenvalues $-\ii,\ii$ in the above
order, and $W$ sends $\eta_+$ to $-c^{-1/2}\eta_-$ and
$\eta_-$ to $-c^{1/2}\eta_+$. Use the induced maps of the
Jacobian with these pullbacks. Thus $W^2=1$ and $R$ interchanges
the two one-dimensional eigenspaces of $W$. The images of
$1+W$ and $1-W$ are elliptic curves, isomorphic via $R$,
and their addition is an isogeny by the tangent space criterion.
The product $VR$ acts by the scalar $-\ii\sqrt5$ on both
differentials, so it commutes with $W$ and its square is $-5$.
Here we use faithfulness of the differential representation
over $\C$. Its restriction to either elliptic factor generates
$\Q(\sqrt{-5})$ in the rational endomorphism algebra. This is
the full algebra of that factor, since the endomorphisms
up to isogeny of a complex elliptic curve act by scalars
preserving a two-dimensional rational lattice span. The
matrix algebra in Corollary~\ref{intro:centre} follows.
\end{proof}

\section{Limitations and open problems}
\paragraph{Outside the interval with five real branch roots.}
Theorem~\ref{intro:d6} and Corollary~\ref{cor:centre} treat
the smooth fibres on $-1<t<1$. Can one determine the CM parameters on the
remaining smooth real locus $|t|>1$? In that range the real
branch points no longer give the marking used in
Lemma~\ref{lem:F4mark}. Can one obtain a comparable effective
test for the nonreal parameters without the strict real
concavity used in Proposition~\ref{partnerD}?

\paragraph{Relations among periods and their derivatives.}
The period converse concerns linear relations among first-kind periods.
Theorem~\ref{infinite} supplies a particular quadratic identity with
derivatives. Classifying all such identities, or proving optimality
of the three weights at fixed argument, is a different question.
The explicit mixed series has no asserted congruence consequence.
The comparison with other special-value formulas leaves open the
possibility of an equivalent expression after transformation.

\section{Code and reproducibility}
The script \texttt{dihedral6.py} enumerates the dyadic unit
classes modulo eight and checks the marked quadratic form.
This finite check concerns the local alternatives of
Theorem~\ref{thm:dyadic6}. The argument counting real conjugates
is independent of the script.

Appendix~\ref{table} and the finite sums in Section~\ref{red} specify
all finite verifications. The accompanying directory \texttt{checks}
includes \texttt{verify\_r8.py} for exact polynomial reduction over a
quadratic field and \texttt{independent.py} for a separate verification
from the printed coefficients by interpolation and point counting.
The latter also checks the product-two specialization and the
Gauss--Manin exact terms. The optional \texttt{numerical\_check.py}
evaluates a \(48\times48\) rectangle at 210 decimal digits.
This numerical check plays no role in the proof. The original programs in \texttt{checks/golden} reproduce the
old CM and Shimura data. For Theorem~\ref{morethm}, the ten JSON
records in \texttt{checks/marked} are an electronic part of the
certificate. Run \texttt{verify\_more.py} and \texttt{reductions.py}
as specified in the accompanying README. The exact and rigorous
interval checks in Section~\ref{more} are needed for the theorem.
For the denominator bound of Theorem~\ref{boundedCM} run
\texttt{python -B checks/quartic.py}. The input is generated from
the formulas in Section~\ref{quartic}. All lattice comparisons use
integer arithmetic and the numerical enclosures use Arb.

For Theorem~\ref{noCM} run \texttt{python -B checks/cm\_exclusion.py}
with assertions enabled and the Arb bindings in \texttt{python-flint}.
The rational separation tests of Lemma~\ref{cmcertificate} are
part of the proof. The finite calculations use a CPU and no formal proof assistant.
The general search of Section~\ref{effective} is a mathematical
termination argument. The explicit examples use the smaller
certificates of Sections~\ref{eightproof}, \ref{gold} and \ref{more}.

The checks of the three theta tails and the local square classes
at two, including the unit adjustments for the pairing, can be repeated with \texttt{python -B checks/verify\_local.py}.
The computations use rational arithmetic and the basis $1,\varphi$
modulo eight. The passage from local lattices to conjugate curves is
the argument of Lemma~\ref{d4transport}.

\section{Provenance statement}
This research
draft, extensions of the arguments, verification programs and editorial
work were prepared with OpenAI ChatGPT and Codex assistance.

\appendix
\section{Polynomial certificate}\label{table}
Write \([x^j]P=a+bw\) with \(w=\sqrt{105}\). The columns list \(a,b\)
for the \emph{scaled} polynomials indicated. Omitted coefficients vanish.
\begin{center}
\footnotesize
\begin{tabular}{r@{\qquad}rr@{\quad}rr}
\toprule
 &\multicolumn{2}{c}{\(2g\)}&\multicolumn{2}{c}{\(20R\)}\\
 \(j\)&\(a\)&\(b\)&\(a\)&\(b\)\\\midrule
7 & 2 & 0 & 0 & 0 \\
6 & 9 & 1 & 20 & 4 \\
5 & 26 & 2 & 300 & 28 \\
4 & 47 & -5 & 680 & 72 \\
3 & -52 & -4 & -210 & 38 \\
2 & 69 & -7 & -1045 & -73 \\
1 & -457 & 51 & 405 & -55 \\
0 & 552 & -56 & 1145 & -67 \\
\bottomrule
\end{tabular}\qquad
\begin{tabular}{r@{\quad}rr@{\quad}rr}
\toprule
 &\multicolumn{2}{c}{\(8s\)}&\multicolumn{2}{c}{\(8p\)}\\
\(j\)&\(a\)&\(b\)&\(a\)&\(b\)\\\midrule
13 & -84 & -4 & 160 & -32 \\
12 & -568 & -88 & -1183 & -59 \\
11 & -5428 & -4 & -586 & -562 \\
10 & 3544 & -712 & -12539 & 761 \\
9 & -15116 & 3140 & 21146 & -318 \\
8 & 80320 & -5952 & 59642 & -3422 \\
7 & -147932 & 11316 & -250594 & 21718 \\
6 & 367656 & -37944 & 772221 & -78511 \\
5 & -898868 & 92284 & -2831882 & 280078 \\
4 & 2076640 & -203936 & 4963514 & -483998 \\
3 & -1951932 & 187860 & -5869902 & 570426 \\
2 & 2768120 & -266792 & 4542789 & -441287 \\
1 & 19512 & -3560 & 2908686 & -284794 \\
0 & -4345912 & 424424 & 9904769 & -966427 \\
\bottomrule
\end{tabular}
\end{center}
\textbf{Verification.} Work in \(\Q[w]/(w^2-105)\). With \(d=g^2\),
form the degree-seven polynomial \(E=f(x)L_x^2+b^2 f(Z)J(x,Z)^2\)
in \(Z\). At each degree \(j=7,6,\ldots,2\) replace it by
\[
 d E-([Z^j]E)Z^{j-2}L.
\]
The two remaining coefficients are zero. The same reduction on
\(f(Z)\) starting at \(j=5\) gives \(a_0+a_1 Z\) with
\(d a_0^2+s a_0a_1+p a_1^2\ne0\). Also
\(s^2-4dp\ne0\), \(e^2d+exs+x^2p\ne0\). The two sides of
\eqref{primitive} agree in every coefficient through degree 17.
The supplied \texttt{verify\_r8.py} implements these polynomial
checks in exact arithmetic using \texttt{correspondence.json}.
The auxiliary series check is independent of these algebraic equalities.

\subsection{An independent degree bound}
A verifier may instead substitute distinct integers \(x\) with \(d(x)\ne0\)
and work in the quadratic algebra defined by the resulting monic equation
for \(Z\). The initial degree in \(x\) of \(E\) is at most \(31\),
and each of six pseudo-division steps raises it by at most \(14\).
Thus both final coefficients have degree at most \(115\). Vanishing at
\(116\) such integers proves the polynomial identity. The primitive
requires degree at most \(17\) after clearing \(d\) in the product-eight
case, and at most \(7\) after clearing \(d^2\) in the product-two case.
The same set of samples suffices. A single nonzero sample for each required
generic denominator, norm and discriminant suffices for nondegeneracy.

\section{The CM rational functions}\label{goldtable}
Use the notation of Section~\ref{gold}. Write \(S=N_S/D\),
\(P^\ast=N_P/D\). The columns below give coefficients in descending
degree starting at degrees six, seven and eight, respectively.
They reproduce the root functions of \cite[\S11.3, p.~1672]{vanW}
after multiplication of the three polynomial lists by 16 and
substitution of \(\nu^2=-5-\sqrt5,\ \mu=3\nu+\nu^3/2\).
Doubling the monic model's ordinate gives our model and changes
both ordinates in the same proportion.
\begin{center}
\begin{tabular}{rrr}
\toprule
$D$&$N_S$&$N_P$\\
\midrule
$16$&$-112-48s$&$56+24s$\\
$48-16s$&$-96-32s$&$48+16s$\\
$-36-60s$&$648+312s$&$-192-72s$\\
$-48+16s$&$-336-112s$&$144+176s$\\
$166+122s$&$-1208-496s$&$-104+36s$\\
$-160-104s$&$1792+752s$&$-500-468s$\\
$45+25s$&$-874-474s$&$1185+451s$\\
&$140+116s$&$-932-124s$\\
&&$264-8s$\\
\bottomrule
\end{tabular}
\end{center}
Put
\[
 A_0=x^2+2x-(5+s)/4,\qquad B_0=x^2-(1+s)x+(1+3s)/4 .
\]
Then \(D=16A_0^2 B_0\). With \(U_0=X^2-SX+P^\ast\) we obtain
\[
 f(x)(S'X-(P^\ast)')^2
 \equiv (s-5) f(X)(c_0X+x-c_0S)^2 \pmod{U_0}.
\]
Indeed reduce \(X^i\) by \(r_0=1,\ r_1=X,\ r_{i+2}=Sr_{i+1}-P^\ast r_i\)
through \(i+2=7\). The coefficients of \(1,X\) in the difference
both vanish after clearing denominators and replacing \(s^2\) by five.
The discriminant \(S^2-4P^\ast\) and the denominator norm
\(c_0^2P^\ast+x(x-c_0S)\) are nonzero, and at \(x=0\) the specialized
quadratic has constant gcd with \(f(X)\).
For the two primitive identities take
\[
 R_2^\ast=\frac{(-4s-4)x^2+8x-2+2s}{16A_0 B_0},\qquad
 R_3^\ast=\frac{Q_3(x)}{1024 A_0^3 B_0^2},
\]
with \(Q_3\) given by descending coefficients
\begin{gather*}
 1024s+7168/3,\quad -2048(s+1)/3,\quad -(23296s+44800)/3,\\
 (36992s+88192)/3,\quad 6528+12928s/3,\quad -82304-105472s/3,\\
 49664s+342400/3,\quad -(103552s+226112)/3,\quad
 (74048+36736s)/3,\quad -5360s/3-3120 .
\end{gather*}
The polynomials \(q_2=\tfrac32(1+c_0)-x-x^2\) and
\(q_3=-\tfrac52c_0+3(1+c_0)x-c_0 x^3\) satisfy
\[
 h_j-q_j=f(R_j^\ast)'+\tfrac12 f'R_j^\ast\qquad(j=2,3).
\]
For each \(R_j^\ast=A/B\), multiplication by \(D^2B^2\) reduces
this to \(D^2B^2(h_j-q_j)=D^2(f(A'B-AB')+f'AB/2)\),
a polynomial identity over \(\Q(s)\). This exhibits the exact
differential \(\dd(yR_j^\ast)\). The supplied
\texttt{cm\_correspondence\_certificate.py} checks these identities
and the quadratic remainder. The historical coefficient comparison
is checked separately in \texttt{priorwork.py}.

\end{document}